\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,hyperfootnotes=false,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Simultaneous Generic and Full-Measure Simplicity of the Genuine Spectral Divisor --- Discrete Eigenvalues and Scattering Resonances --- on Every Cusped Moduli Space M(g,n), Including the Punctured Torus M(1,1)},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Spectral theory of finite-area hyperbolic surfaces},
  pdfkeywords={hyperbolic surfaces, moduli spaces, discrete spectrum, scattering resonances, Selberg zeta function},
  bookmarksdepth=2
}

\allowdisplaybreaks[1]

\DeclareMathOperator{\sech}{sech}
\newtheorem*{maintheorem}{Main theorem}
\newtheorem*{epointlemma}{Lemma}
\newtheorem*{edgelemma}{Edge lemma}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}
\newtheorem*{definition}{Definition}

\title{Simultaneous Generic and Full-Measure\\
Simplicity of the Genuine Spectral Divisor\\[0.3em]
{\large --- Discrete Eigenvalues and Scattering Resonances ---}\\[0.1em]
{\large on Every Cusped Moduli Space \(\mathcal{M}_{g,n}\),\\
Including the Punctured Torus \(\mathcal{M}_{1,1}\)}}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove that all discrete eigenvalues and scattering resonances of a generic finite-area hyperbolic surface with cusps are
simultaneously simple. In each signature with \(3g-3+n>0\) the exceptional set is meagre and has Weil--Petersson measure zero.
Outside this same set there is no threshold state and there are no accidental cancellations at reflected real parameters. We count
algebraic multiplicities in the outgoing problem. This retains the infinitely many odd embedded eigenvalues of the once-punctured
torus, which are invisible to the scattering determinant, and omits the topological contribution to the Selberg zeta divisor.

By pinching a simple closed geodesic we first obtain simplicity on a nonempty open set for any prescribed bound on the height
of the resonances. The open set may depend on the bound. We argue by contradiction, choosing a signature of least complexity
for which generic simplicity fails. Along suitable pinching rays a persistent multiple factor would then have to escape
to exponentially large height. We continue the length of the geodesic into a complex sector. The shortest returning arcs
separate the two angular signs at the edge of the sector, and a positive trace over the repeated factors rules out escape.
\end{abstract}

\begingroup
\footnotesize
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{2.3em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction and main theorem}\label{sec:1}

Embedded eigenvalues are invisible to the scattering determinant. To state a single simplicity theorem for eigenvalues and resonances
we use the outgoing problem. The underlying connected oriented surface \(S_{g,n}\) has genus \(g\) and \(n\) punctures, where
\[
 n>0,\qquad 2g-2+n>0,\qquad (g,n)\ne(0,3).
\]
Thus \(h=3g-3+n>0\). We denote marked Teichm\"uller space by \(\mathcal{T}_{g,n}\) and its moduli quotient
by \(\mathcal{M}_{g,n}\). Each \(X\in\mathcal{T}_{g,n}\) carries a complete metric of curvature \(-1\)
and finite area, without elliptic points. For the nonnegative Laplacian \(\Delta\) we use the parameter
\(\lambda=s(1-s)\). In cusp coordinates \(x\in\mathbb R/\mathbb Z\) with metric \(y^{-2}(dx^2+dy^2)\), we
call the coefficients of \(y^s\) and \(y^{1-s}\) incoming and outgoing, respectively. The scattering matrix
\(\Phi(s)\) maps the incoming coefficients to the outgoing ones. We write \(\varphi(s)=\det\Phi(s)\).

\begin{definition}[Genuine spectral divisor]
The divisor is the locally finite sum
\[
             \mathfrak D_X=\sum_{s\in\mathbb C}m_X(s)[s].
\]
Here \(m_X(s)\) is the order at \(s\) of the determinant of a local finite reduction of the
outgoing pencil \eqref{eq:2}, with order zero at a regular point. Section~\ref{sec:2} proves
independence of the reduction and of the cut. This convention counts algebraic multiplicity,
retains eigenvalues invisible to scattering and adds no topological terms. A threshold state
means a nonzero outgoing solution at \(s=1/2\), with no logarithmic mean term.
\end{definition}

\begin{maintheorem}
For each of these signatures there is a single exceptional set in \(\mathcal{M}_{g,n}\),
meagre and of measure zero in every Fenchel--Nielsen chart, outside which every nonzero
\(m_X(s)\) equals one. On this complement all discrete \(L^2\) eigenvalues are simple and
there is no threshold state. The scattering determinant has simple genuine poles and zeros.
There are no accidental cancellations on the real interval, in the precise sense that
\[
         m_X(s)m_X(1-s)=0\qquad(1/2<s\le1).
\]
The simplicity assertion covers all nonreal resonances in \(\Re s<1/2\), with no bound on
\(|\Im s|\). The order-one characteristic values on the critical line in type \((1,1)\) are
invisible to the determinant.
\end{maintheorem}

A cuspidal eigenfunction has zero constant Fourier coefficient at every cusp. We call
an eigenvalue embedded if its energy is strictly above \(1/4\). The following assertions
describe the role of cusp forms in the theorem and the passage from bounded to
arbitrary heights.

\begin{enumerate}
\item \label{item:cusp}Outside a meagre, locally null set, \emph{every embedded eigenvalue is
simple} and there is no threshold state. In fact, except in type \((1,1)\), there are no cuspidal
eigenfunctions at any energy on this complement. In type \((1,1)\) the even sector of the elliptic
involution has none, while the odd spectrum is infinite and simple. No metric of type \((1,1)\)
has a small positive eigenvalue. For every one-cusp type and for \((0,4),(1,2)\) the whole point
spectrum is generically simple. In the latter two types every positive eigenvalue at most \(1/4\)
is simple for every metric.
\item \label{item:fixed}For each prescribed countable set \(D\subset\mathbb C\setminus\{1\}\),
generically \(m_X(s)=0\) for all \(s\in D\). Here the exceptional set may depend on \(D\). In
particular, 0 and \(1/2\) are generically regular for the outgoing problem, whereas \(m_X(1)=1\)
for every metric.
\item \label{item:windows}For every finite \(H\), there is a \emph{nonempty open set} on which all
outgoing characteristic values with \(|\Im s|\le H\) are simple. On this set the two problems at
\(s,1-s\) have no common characteristic value for \(1/2<s\le1\). This gives simultaneous control
of the low eigenvalues, the scattering divisor in the window and possible real cancellations.
The open set may depend on \(H\).
\item \label{item:escape}If generic simplicity of the outgoing divisor fails, then at
the first such signature in order of increasing complexity a persistent multiple factor
must leave every bounded window along almost every ray of a specified pinching family.
On a nonempty open subfamily the real parts are uniformly bounded. Along almost every
ray in this subfamily the least absolute height of a root of a persistent multiple
factor therefore tends to infinity (with empty minimum \(+\infty\)). In particular,
multiple nonreal scattering poles would occur on open sets at arbitrarily large heights.
Sections~\ref{sec:13}--\ref{sec:16} rule out this possibility. Assertion~\ref{item:windows} alone
gives no density statement.
\end{enumerate}

There are two distinct regimes in the degeneration. In \S\S~\ref{sec:4}--\ref{sec:11} we ask
what would force a root to remain multiple in a compact spectral set as a geodesic shrinks.
The constant Fourier mode in the collar introduces a phase that depends on both the length
and the spectral parameter. At a persistent multiple root the characteristic equation
and its length derivative give two polynomial equations in this phase. After eliminating
it we continue the length into two complex sectors. Comparison of the two continuations
allows independent variations of finitely many pairs of nonconstant Fourier modes in the
resulting identities.

In the second regime the root leaves every compact spectral set. In \S\S~\ref{sec:13}--\ref{sec:16}
we first find horizontal segments on the reflected physical side that force its height to
grow exponentially in \(X=-\log\ell\). We then continue in a strip of complex \(X\). The
energy form bounds the arguments of the frequencies, and near the extreme angle the shortest
returning arcs separate the two angular signs in a two-dimensional space. The resulting
bound on the arguments allows us to sum inverse powers of the frequencies over the repeated
factors alone. This trace has positive real part and cannot decay at the rate forced by
the lower bound on height. Passing to the trace avoids differentiating individual roots
through crossings.

Throughout, \emph{generically} means outside a set that is both meagre and locally Lebesgue null.
By a pant we mean a hyperbolic pair of pants in which any boundary geodesic may be replaced
by a cusp. For a labelled pants decomposition with fixed seam origins and length twists, we use
the probability measure
\[
 x=(\log\ell_1,\ldots,\log\ell_h,\tau_1,\ldots,\tau_h),\qquad
 d\mu=(2\pi)^{-h}e^{-|x|^2/2}\,dx .
\]
Positivity of the density and second countability give full \(\mu\)-measure for every generic
assertion. The Weil--Petersson volume form has the same null sets, since it is smooth and positive
in the interior. Invariant conclusions descend through countably many local uniformizations with
finite isotropy and hold for the pushforward measure.

With positive order assigned to zeros, the scattering determinant satisfies
\begin{equation}
                \operatorname{ord}_s\varphi=m_X(1-s)-m_X(s).
 \tag{1}\label{eq:1}
\end{equation}
Thus nonreal resonances to the left of the critical line are poles. Interchanging incoming
and outgoing powers inverts the determinant. A residual eigenfunction can itself account
for the associated scattering pole. Our separation assertion excludes only additional
coincidences. Section~\ref{sec:17} computes the contribution at negative integers that
precludes simplicity of the full zero divisor of the uncompleted Selberg zeta function, even
in positive dimension.

Our geometric and analytic inputs are the pants and collar theorems~\cite{Buser}, uniformization,
elliptic regularity, analytic perturbation of forms~\cite[Chapter~VII]{Kato} and the
analytic implicit function theorem, together with the gamma, Bessel and Gauss connection
formulas in~\cite[Chapters~5, 10 and~15]{NIST}. The cofinite trace formula~\cite{Hejhal}
enters only in \S~\ref{sec:17.2}. We also use classical analytic Fredholm theory,
holomorphic division, removability and harmonic analysis. We give the collar, radiation
and escape arguments in full. The proof uses no result from an unrefereed preprint of 2025
or 2026.

The question of simplicity is closely related to the possible absence of cusp forms. Sarnak's
Conjecture~1 in~\cite{Sarnak} distinguishes failure of essential cuspidality from finiteness of
the discrete spectrum and excepts the punctured torus from the finiteness assertion. In the other
positive-dimensional types, absence of cusp forms implies finiteness since only finitely many
eigenvalues lie below \(1/4\).

Our scalar preprints~\cite{ScalarFirst,Scalar} give generic absence in these types. For the punctured
torus they give generic absence in the even sector and an odd count asymptotic to \(T^2/4\) through
energy \(T^2\). The reduction to the four- and five-punctured spheres, prescribed energies, moving
branches and finite abelian covers unramified after filling use cluster tests, pinching, sector
uniqueness and twist harmonics. The count includes multiplicities. Here \S~\ref{sec:10.3} tests nullity
two before eliminating the mean to separate the odd levels.

The cover results~\cite{CoversFirst,PengWu2026Cusped} include simultaneous absence for covers
unramified after filling outside \((0,3),(1,1)\). For \(2g+n\ge5\) they also treat fixed unitary
systems with an ordinary cusp, first for finite image and then in finite dimension. The latter version
treats sums of characters on \(S_{0,4}\) with an ordinary cusp, systems with both cusps ordinary on
\(S_{1,2}\), and, with one ordinary cusp, holonomy without real eigenvalues around another cusp or a
nonseparating simple curve, respectively. Its small-width bounds and joint counts allow coincident
positive-width poles. We use paired frequencies, signed transmission, total radiation and finite
observation below. Two continuations and independent boundary variations also occur in the closed
genus-at-least-three problem~\cite{PengWu2026Compact}.

For the outgoing divisor one must also consider states with nonzero constant terms.
Section~\ref{sec:9} proves generic avoidance of any prescribed countable set of complex
characteristic values omitting \(1\). In particular, the generic threshold problem has no
log-free state, even outside \(L^2\). Section~\ref{sec:12.1} rules out additional real reflected
coincidences. Even together with simplicity in the odd sector, these conclusions allow a repeated
residual state or a defective nonreal pole. The exclusion of a repeated analytic factor escaping
every compact spectral set in \S\S~\ref{sec:11}--\ref{sec:16} yields algebraic simplicity at
all heights.

The restriction to hyperbolic metrics limits the available perturbations. On closed
manifolds, generic simplicity for varying metrics~\cite{Uhlenbeck} and equivariant
simplicity for finite symmetries under changes of potential, invariant metric or conformal
data~\cite{MorozovShelukhin2026} concern larger families. For resonance splitting,
Klopp--Zworski~\cite{KZ} vary potentials in Euclidean space, Borthwick--Perry~\cite{BP}
vary potentials on asymptotically hyperbolic manifolds, and Xiong~\cite{Xiong} studies
obstacle deformations. An exceptional set in an ambient family of metrics could contain
the entire curvature \(-1\) locus. The compact hyperbolic problem is also discussed
by Ji--Zelditch~\cite{JiZ}.

\section{The outgoing pencil and exact local tests}\label{sec:2}

A pole in one scattering channel may cancel a zero in another when we take the determinant.
This is one reason to study eigenvalues and scattering singularities together, as in
Phillips--Sarnak~\cite{PS92}. The singular set in~\cite[\S2]{PRsurvey} includes both parameters
over an embedded energy and a separate contribution at threshold. We compute the outgoing order
at each parameter before forming the quotient \eqref{eq:1}. In particular, a residual state that
gives rise to a pole is counted only once. Levitin--Strohmaier~\cite{LS} give a computational
approach via boundary maps.

We cut each cusp at height \(Y\) and retain only the mean-free part of each exterior
function. The energy space \(\mathcal D\) consists of \(H^1\) functions on the pieces whose
nonconstant traces agree across each cut. The mean trace from the core is free. Our energy
and mass forms \(Q,M\) are linear in the first argument and are given by sums over the
pieces \(U\),
\[
 Q(u,v)=\sum_U\int_U \nabla u\cdot\overline{\nabla v}\,dA,\qquad
 M(u,v)=\sum_U\int_U u\overline v\,dA .
\]
The mean traces enter through the operators
\[
 B_j u=Y^{-1/2}\int_0^1 u_j(x,Y)\,dx,\qquad C=B^*B .
\]
By the trace theorem the form domain is closed in the norm induced by \(Q+M\). Compactness of the
mass embedding follows from local Rellich compactness and the tail estimate
\[
 \int_{y>R}|u|^2\,dx\,dy/y^2\le (2\pi R)^{-2}\int_{y>R}|u_x|^2\,dx\,dy .
\]
It follows that the outgoing pencil
\begin{equation}
 P(s)=Q-s(1-s)M-(1-s)C
 \tag{2}\label{eq:2}
\end{equation}
is invertible modulo compact operators from the form domain to its antidual and coercive
at \(s=2\).

At a singular point we split off the finite-dimensional kernel and cokernel. The complementary
block has a holomorphic inverse given locally by a Neumann series. Elimination leaves a square
holomorphic matrix \(F\). Continuation from 2 through overlapping disks shows that its determinant
has isolated zeros. We denote its order of vanishing by \(m_X(s)\), with order zero at regular
points. Analytically invertible row and column operations and adjunction of an invertible
summand preserve this order. Indeed, over the ring of power series in one variable, successive
pivots of least order identify it with the dimension over \(\mathbb C\) of the cokernel on
analytic germs. This description applies to the original pencil as well, before removal of the
invertible blocks.

Integration by parts recovers the exterior mean \(y^{1/2}(y/Y)^{1/2-s}Bu\). For an incident
coefficient \(a\) normalized at the cut, the equation and outgoing data become
\[
 \begin{aligned}
 P(s)E&=(2s-1)B^*a,\qquad b=BE-a,\\
 S_Y(s)&=-I+(2s-1)BP(s)^{-1}B^*=Y^{1-2s}\Phi(s).
 \end{aligned}
\]
Uniqueness for real \(s>1\) and continuation identify this solution with the usual scattering
solution. Reversal of the two powers gives \(\Phi(1-s)\Phi(s)=I\). Reciprocity follows from the
symmetry of the bilinear pencil obtained by dropping conjugation on the test function. Since the
trace maps are real, \(BP(s)^{-1}B^*\) is symmetric under transposition at regular points. Thus
\(\Phi(s)^{\mathsf{T}}=\Phi(s)\) as a meromorphic identity.

Moving the cut amounts to solving the mean equation on a finite strip with the outgoing condition
at its far end. The outgoing power is nonzero at the near end even at \(1/2\), so its value there
determines the homogeneous solution. This elimination is holomorphically invertible and preserves
order, as does transport of the cut data by a fundamental matrix. Since \(P(1-s)=P(s)-(2s-1)C\),
the finite-rank determinant identity gives
\[
 \det S_Y=(-1)^n\det_{\!F}\big(P(s)^{-1}P(1-s)\big).
\]
The determinant on the right is taken on a finite-dimensional space containing the range of
the difference from the identity. Locally there is a finite-rank perturbation \(L\) for which
\(P(s)+L\) is invertible. The right side is then the signed quotient of the determinants of the two
pencils relative to \(P(s)+L\). Both differences from the identity have finite rank and locally
factor through fixed finite-dimensional spaces. Finite elimination now gives \eqref{eq:1}, even
at a common root.

For \(\Re s>1/2\) every homogeneous solution is \(L^2\), so a characteristic value \(s\) must
be real and lie in \((1/2,1]\). At such a point \(P_s=(2s-1)M+C\) is positive definite on the
kernel. Consequently the order equals the dimension of the kernel, the inverse has a simple
pole and the scattering residue has the same rank as \(B\) restricted to the kernel. The zero
eigenspace consists of the constants. The kernel of \(B\) in a physical eigenspace is precisely
its cuspidal part.

At \(s=1/2+ik\), \(k\ne0\), the imaginary part gives \(Bu=0\) on both the kernel and the adjoint
kernel. The derivative compresses to \(2ik M\), so again the order equals the dimension. The
scattering matrix \(S_Y\) is regular since the residue of the inverse annihilates \(B^*\). Green's
identity gives unitarity on the line away from poles. By meromorphy, regularity and invertibility
extend to the threshold. There an \(L^2\) solution has zero means, since neither \(y^{1/2}\) nor
its logarithmic partner is square integrable. Thus a nonthreshold embedded eigenvalue contributes
two characteristic parameters \(1/2\pm ik\) over a single energy, each of order equal to the
eigenspace dimension.

At threshold set \(a=s-1/2,\ E=\ker P(1/2),\ E_0=E\cap\ker B\). Split the whole form domain along
\(E_0\) using the mass complement. This is a bounded splitting since \(E_0\) is finite dimensional. In
\(P(1/2)+aC+a^2M\) both cross terms vanish identically by self-adjointness at the center and
\(CE_0=0\). The first block is exactly \(a^2M_{00}\). On the mass complement let \(E_1\) be the
remaining kernel at the center. The derivative there compresses to \(C_{11}=B_1^*B_1>0\),
\(B_1=B|_{E_1}\). Elimination of the invertible part changes the kernel block only by \(O(a^2)\). Thus
the inverse has double coefficient of rank \(\dim E_0\) and simple residue of rank \(\dim E_1\).
Between \(B\) and \(B^*\) only \(a^{-1}B_1 C_{11}^{-1}B_1^*=a^{-1}\Pi_{BE}\) survives in the polar
part, with \(\Pi_{BE}\) the orthogonal projection. Hence
\[
 \begin{gathered}
 m_X(1/2)=2\dim E_0+\dim BE,\qquad \Phi(1/2)=-I+2\Pi_{BE},\\
 \dim BE=\tfrac12\operatorname{tr}(I+\Phi(1/2)).
 \end{gathered}
\]
This recovers the threshold multiplicity of Phillips--Sarnak~\cite{PS92} at all metrics, with
empty blocks omitted. They proved generic vanishing of \(\dim BE\) for the punctured torus and the
six-punctured sphere. The generic invertibility of the outgoing problem in \S~\ref{sec:9.1} implies the
Phillips--Sarnak prediction \(\Phi(1/2)=-I\) \cite[p.~28]{PS92}, discussed in~\cite[Remark~4.14]{BMP}.
The matrix identity alone leaves \(E_0\) undetermined.

We next describe how to follow a whole cluster as the metric varies. The metric identifications
of \S~\ref{sec:4} are real-analytic in the parameters and leave the upper parts of the cusps fixed.
Hence the local determinants extend holomorphically in the parameters. For a cluster enclosed
by a circle \(\gamma\) in a small disk, we use a single reduction \(f=\det F\) on the disk. If
the zero count is \(d\), the power sums
\[
 p_b=(2\pi i)^{-1}\int_\gamma s^b f_s/f\,ds,\qquad 1\le b\le d,
\]
determine the monic polynomial \(W\) by Newton's identities. Its discriminant vanishes precisely when
the disk contains a multiple root. For two clusters at reflected real parameters, the resultant of
\(W(s)\) and the other polynomial evaluated at \(1-s\) detects a common root. Neither construction
requires a labelling of the roots.

\begin{lemma}[Common and repeated factors]\label{lem:factors}
Let \(W\) be a monic circle polynomial of positive degree with holomorphic parameter germs and let
\(H_i\) be holomorphic tests near the closed disk. The product \(\prod_{W(s_a)=0}\sum_i v_i H_i(s_a)\),
with orders included, vanishes identically in the parameters and \(v_i\) exactly when a positive-degree
monic factor of \(W\) divides all the tests as germs near the cluster. The discriminant vanishes
identically exactly when \(W\) has a monic factor of positive degree whose square divides \(W\)
holomorphically.
\end{lemma}

\begin{proof}
Divide each test by \(W\). The product of the resulting linear forms is holomorphic by symmetry. Over a
splitting field of the fraction field of the parameter germs it vanishes only if one linear form
vanishes identically. The minimal polynomial of that root divides all the remainders. For the
discriminant, a common irreducible factor of \(W,W_s\) occurs at least twice in \(W\) by separability
in characteristic zero. In either case the coefficients of monic factors are bounded symmetric
functions of subsets of the bounded roots wherever their meromorphic expressions are regular. They
extend by removability, and monic division extends the identities. The converses follow by
specialization.
\end{proof}

In one fiber a collision need not persist. Over the parameter field, removing repetitions gives a
squarefree polynomial. Off its proper discriminant locus the distinct roots are analytic locally, with
constant orders. On a parameter line we factor anew, so the exceptional parameters are locally
isolated. Section~\ref{sec:17.5} gives variations at arbitrary order.

\section{Width, multiplicity and measure}\label{sec:3}

Phillips--Sarnak~\cite{PhillipsSarnak1985,PS92} relate dissolution of a cusp form to coupling with the
continuum. Judge--Phillips~\cite{JP} detect dissolution of at least one vector at a multiple level
under a nonvanishing condition. Petridis--Risager~\cite{PR} compute higher-order mean motion for one
open cusp. At a multiple eigenvalue, positive total radiation is compatible both with an invisible
subspace and with a repeated pole of positive width. We distinguish these possibilities by considering
the trace, the rank of an observation matrix and the discriminant separately.

In this section all statements about adjoints, signs and positivity concern real metric parameters
and clusters continued from strictly positive frequencies. With \(s=1/2+iz\), at any root with
\(\Re z>0\) we obtain from \eqref{eq:2} the identity \(2\Im z\,M(u,u)=\|Bu\|^2\).

To extend this identity to a cluster at a real frequency \(k>0\), we choose a mass-orthonormal
frame \(U_0\) for the kernel. We seek \(U=U_0+V\), with \(V\) in the initial mass complement, and
a matrix \(Z\) with initial value \(kI\), satisfying
\[
 (Q-M/4-C/2)U+iCUZ-MUZ^2=0 .
\]
The differential in the unknowns is \(P(1/2+ik)\delta V-2kMU_0\delta Z\), an isomorphism by
\S~\ref{sec:2}. The analytic implicit function theorem gives \(U,Z\). Factoring
\[
 P(1/2+iz)U=[iCU-MU(zI+Z)](zI-Z)
\]
identifies the cluster polynomial with \(\det(zI-Z)\). Indeed, the columns in brackets together with
the image of the original complement give invertible target coordinates at the center and hence nearby.

For finitely many distinct positive frequencies \(k\) we concatenate the frames and form the block diagonal
matrix \(Z\). With \(G=U^*MU\) and \(D_1=(BU)^*BU\), compression followed by subtraction of the adjoint gives
\[
 LZ+Z^*L=0,\qquad L=GZ-Z^*G-iD_1.
\]
At the center the Sylvester operator on block \(a,b\) is multiplication by \(k_a+k_b>0\). Its
invertibility persists nearby, so
\begin{equation}
 GZ-Z^*G=iD_1,\qquad
 2\Im\operatorname{tr}Z=\|BU G^{-1/2}\|_{\mathrm{HS}}^2 .
 \tag{3a}\label{eq:3a}
\end{equation}
Thus the trace measures total width. For observation, given a matrix \(T\) of size \(d\) and a map
\(B_0\), the common kernel of \(B_0 T^j\), \(0\le j<d\), is the largest \(T\)-invariant subspace in
\(\ker B_0\) by Cayley--Hamilton. It is nonzero precisely when some eigenvector is invisible. For
\(T=Z,\ B_0=BU\), \eqref{eq:3a} identifies these eigenvectors with those at real roots. Equivalently,
for \(W(z)=\det(zI-Z)\),
\[
 \mathcal R=\operatorname{Res}(W,\overline{W(\bar z)})=\prod_{a,b}(z_a-\overline{z_b})
\]
vanishes, since all roots lie in the closed upper half-plane. Two identical independently radiating
channels have positive widths and zero discriminant. Sections~\ref{sec:17.5} and \ref{sec:18} give the
radiation coefficients and examples at defective and quartic orders.

We use a local sublevel estimate to pass from these analytic conditions to assertions about measure.
If a real-analytic function \(f\) on a connected chart does not vanish identically, then for every
compact subset \(K\) of the chart and every locally bounded density \(\nu\) we have
\begin{equation}
                 \nu(K\cap\{|f|\le\epsilon\})\le A\epsilon^\alpha
                      \quad(0<\epsilon\le1).
 \tag{3b}\label{eq:3b}
\end{equation}
For real \(f\), near each zero some directional derivative of order \(j\ge1\) has absolute value bounded below by
\(c>0\). In a small box, on a line parallel to this direction, a sublevel set of length
\(L>0\) contains \(j+1\) points separated by at least \(L/(4j)\). Indeed, after each choice we can
discard an interval of twice this length. Interpolation and repeated application of Rolle's theorem give
\[
 c/j!\le\left|\sum_a f(x_a)/\prod_{b\ne a}(x_a-x_b)\right|
        \le(j+1)\epsilon(4j/L)^j .
\]
Integration over the transverse variables and a finite covering prove the estimate, since the function
is bounded away from zero on the remaining compact set. For complex \(f\) the estimate follows by
applying the real case to \(|f|^2\). On compact cluster charts, \(|\mathcal R|\le C\min\Im z_j\) and
\(|\operatorname{disc}W|\le C\min_{i<j}|z_i-z_j|^2\) whenever there is a pair. Thus \eqref{eq:3b}
gives a power bound in either case as soon as the corresponding analytic function is known to be
nonzero somewhere. In particular, the generic absence of cusp forms proved below gives the width bound
in the relevant sectors. Nonvanishing of the discriminant somewhere requires a separate argument.

Countably many cluster rectangles cover the characteristic set in the product of parameter and spectral
space. A proper analytic zero set is null and nowhere dense in its chart, hence meagre in the ambient
space. This allows us to exhaust the spectral plane by finite windows without a uniform exponent.

\section{Continuation of cuspidal branches under pinching}\label{sec:4}

\subsection{Local charts and persistence}\label{sec:4.1}

To follow cusp forms through crossings we use a self-adjoint problem with compact resolvent.
This is the problem \(Q=\lambda M\) on the domain of \S~\ref{sec:2}, with the mean trace free.
The corresponding compact operator on the form space is \((Q+M)^{-1}M\). We test \(Bu=0\) on its
eigenvectors, leaving the mean trace of the test functions unrestricted. In \S~\ref{sec:10.1} we
will restrict the form domain and observe the flux. For a larger class of one-cusp metrics, Colin
de Verdi\`ere~\cite{CdV} used truncation to prove generic absence.

A zero-trace eigenvector extends by zero exterior means. Conversely, extending arbitrary test traces by
compactly supported means recovers the free-trace equation from a cusp state. Apply the observation
test of \S~\ref{sec:3} to the cluster matrix of \((Q+M)^{-1}M\) and its trace. Polynomial spectral
projection splits the common kernel into the invisible parts of the eigenspaces, so a rank defect
detects a cusp state at any energy.

The analytic dependence of the forms on the metric follows from the distance formula for a
right-angled pants hexagon,
\[
 \cosh d_{ij}=
 \frac{\cosh(\ell_k/2)+\cosh(\ell_i/2)\cosh(\ell_j/2)}
      {\sinh(\ell_i/2)\sinh(\ell_j/2)} .
\]
At a short boundary, cutting at circumference \(a\) subtracts \(\operatorname{arcosh}(a/\ell_i)\)
from adjacent distances. The logarithms cancel, leaving analytic dependence in the squared small
lengths, also when two ends shrink. The cut curvature is \(\sqrt{1-\ell_i^2/a^2}\). The remaining
polygons develop from a fixed frame by constant-curvature arcs with analytic data. We identify
corner quadrants by the two boundary coordinates and collars by arclength fractions and normal
coordinates. Fixed smooth cutoffs interpolate the small coordinate displacements. Using the same
maps on paired edges makes the identifications agree across the seams. The extension to the interior
by cutoffs is a diffeomorphism for small changes by \(C^1\) closeness. Thus the coefficients on
compact pieces are smooth in space and analytic in the parameters, while the old standard ends
remain fixed. Twists along ordinary cuffs act by translation. On the shrinking cuff we fix the
twist \(\theta\) in \emph{turns}. In the interior the passage to length twists is an analytic
change of coordinates.

The forms on the fixed domain and their mass norms are locally equivalent. Neumann inversion of
\(Q+M\), followed by a separating resolvent contour, gives analytic finite cluster projections into
the form domain. Projection of a fixed frame and mass orthonormalization give analytic matrices.
Along a real-analytic arc these matrices admit local analytic eigenframes. Indeed, after separating
distinct groups, at a scalar value we subtract the scalar part given by the trace and divide by
the first nonzero power of the arc parameter. We can then separate smaller groups. An identically
scalar family needs no division. On compact interior subarcs, differentiation of the form equation
yields \(|\lambda'|\le C(1+\lambda)\), which gives continuation in finite clusters. At crossings,
analytic uniqueness continues a rank defect on a group of identically equal branches. For a
reducing involution defined throughout a marked family the same argument applies in equivariant
charts or after analytic projection onto the two signs. The symmetric pants charts below give
such identifications for the torus.

It follows that if every metric in an open set admitted a cusp state, the same would hold at
every point, by continuation along straight segments in global coordinates. Indeed, along an
arc there are at most countably many crossings of distinct eigenvalue germs. Away from these,
the trace on each group has maximal rank except at isolated points. To cover an interval of
parameters admitting cusp states, one group must therefore have a persistent rank defect. Here
persistence means that the defect holds on a nontrivial open interval and continues through
all interior crossings.

Consequently a single arc without a persistent defect proves generic absence by the cluster rank
test and \eqref{eq:3b}. For an entire discrete reducing sector, the cluster discriminant gives
the same criterion for excluding multiplicity at least two.

\subsection{A bound at the endpoint}\label{sec:4.2}

The continuation argument leaves open what happens at the pinching endpoint. Wolpert~\cite{Wolpert1990}
describes the geometry of the degeneration. Earlier spectral limit results include those
of Wolpert~\cite{WolpertI,WolpertII}, in particular \cite[Theorem~3.4]{WolpertII}, and
Judge~\cite{JudgeI,JudgeII}. Judge~\cite[Theorem~1.2 and following remarks]{JudgeII} proves convergence
of branches under hypotheses on the degenerating metric and discusses pseudo-Laplacians with cusps.
Here we need only boundedness of a persistent cuspidal group for the free-trace problem. Related
results concern degenerating resolvents and approximate scattering in Schulze~\cite{Schulze} and
small cuspidal eigenpairs in Mondal~\cite{Mondal}.

Wolpert's disappearance argument in special families~\cite{Wolpert1994} uses reflection-even states
and arithmetic multiplicity hypotheses allowing forced oldform multiplicities. Judge~\cite{JudgeCone}
treats cone deformations under spectral hypotheses. Hillairet--Judge~\cite{HJ} prove generic absence
of embedded eigenvalues for one-cusp Neumann triangles.

In the following estimate we retain every member of a cluster through crossings, without
assuming simplicity. The argument uses self-adjointness, which is unavailable for a moving
complex pole.

\begin{epointlemma}
A persistent cusp eigenvalue remains bounded when one length \(\ell\) tends to zero with the
other coordinates and the gluing fraction fixed.
\end{epointlemma}

\begin{proof}
We first estimate the variation of the eigenvalue along the collar. In this proof \(X=-\log\ell\)
is the pinching parameter and a dot denotes differentiation with respect to \(X\). The collar
metric is \(dr^2+h^2dx^2\), where \(h=\ell\cosh r\) and \(x\) has period one. The transport
\(\dot r=\tanh r\) has radial and tangential logarithmic rates \(\sech^2r,-\sech^2r\). At the cut
of fixed circumference the required velocity is \(\coth r\). Interpolation on a fixed-width band
changes the rates by \(O(\ell^2)\), and the compact core has rates \(O(\ell^2)\) by \S~\ref{sec:4.1}.
For a normalized cuspidal vector in the group, differentiation of the Rayleigh quotient gives
\begin{equation}
 \dot\lambda=2\int_{\mathrm{collar}}\sech^2 r
            (|h^{-1}u_x|^2-|u_r|^2)\,dA+O(\ell^2\lambda).
 \tag{4}\label{eq:4}
\end{equation}
On a group of identically equal branches the compressed derivative is scalar. The formula
therefore holds for its cuspidal vectors, and the inequalities extend through crossings. For
\(\mu_0=\ell^2\lambda\) we obtain \(\dot\mu_0\le C\ell^2\mu_0\). An integrating factor gives a
limit \(b\ge0\) and the lower bound \(\mu_0\ge b-O(\ell^2)\).

If \(b>0\), \eqref{eq:4} implies for fixed small \(\delta>0\)
\[
 \dot\mu_0\le-c_\delta\ell^2\int_{|r|\ge\delta\ \text{or off collar}}
                     |\nabla u|^2\,dA+O(\ell^2\mu_0).
\]
A contradiction will follow if enough mass lies outside the \(2\delta\) band. A Fourier mode of
absolute frequency \(k\in2\pi\mathbb Z_{\ge0}\), after multiplication by \(\sqrt h\), has mass
\(|v|^2dr\) and satisfies
\[
 v''+Jv=0,\quad J=\lambda-\tfrac14-(k^2/\ell^2+\tfrac14)\sech^2 r .
\]
For \(k^2>b\), discreteness permits a common \(\delta\) with \(J<0\) on \([-4\delta,4\delta]\)
for large \(X\). Convexity of \(|v|^2\) bounds the central mass by the two outer bands. For the
finitely many \(k^2<b\), \(J\asymp\ell^{-2}\) on this interval.

For the borderline mode \(k^2=b\) we write \(D=(\mu_0-b)_+\). On \(r_0=M_0\sqrt\ell\le r\le4\delta\),
for fixed sufficiently large \(M_0\),
\[
 J\asymp(D+r^2)/\ell^2,\qquad |J'|\le Cr/\ell^2,\quad |J''|\le C/\ell^2 .
\]
The change \(dz=\sqrt J\,dr,\ w=J^{1/4}v\) gives \(w_{zz}+w=e w\) with
\[
 \begin{aligned}
 \int |e|\,dz
 &\le C\int (|J''|J^{-3/2}+|J'|^2J^{-5/2})\,dr\\
 &\le C\int_{r_0}^{4\delta}\ell r^{-3}\,dr\le C'.
 \end{aligned}
\]
Differentiation now shows that \(|w|^2+|w_z|^2\) stays comparable to its initial value \(A_0\). On
\([2\delta,4\delta]\) we have \(e=O(\ell^2)\). On each full interval of length \(2\pi\) in \(z\),
the integral equation bounds the difference from the sine and cosine solution with the same initial
data by \(O(\ell^2\sqrt{A_0})\). The mass of this band is therefore at least \(c\ell A_0\), since
\(|v|^2dr=|w|^2dz/J\). The mass down to \(r_0\) is at most \(C\ell A_0(1+X)\), by integration of
\(J^{-1/2}\). For \(D\ge\ell\) the argument extends to zero with integrated error \(O(\ell/D)\). Otherwise
\(|v(r_0)|^2+\ell|v'(r_0)|^2\le C\sqrt\ell A_0\), and in the variable \(r/\sqrt\ell\) the remaining
equation has bounded coefficients. The additional mass is thus \(O(\ell A_0)\). Reflection treats the
other half. For \(k^2<b\) the same oscillatory estimate starting at zero has integrated error \(O(\ell)\)
and gives a constant comparison. Summing over the modes gives exterior mass at least \(c/(1+X)\).

For a cutoff \(\chi\) equal to zero on the \(\delta\) band and to one outside the \(2\delta\) band,
with uniformly bounded gradient, the weak equation gives
\[
 c\lambda/(1+X)\le\lambda\|\chi u\|^2\le
                 2\int_{\operatorname{supp}\chi}|\nabla u|^2+C_\delta .
\]
Consequently \(\dot\mu_0\le-c'/(1+X)+O(\ell^2)\), in contradiction with the existence of a finite
limit. Hence \(b=0\).

To pass from this limit to boundedness of the eigenvalue, we integrate the Bochner formula in
curvature \(-1\) to obtain \(\|\nabla^2u\|^2=\lambda^2+\lambda\). Boundary terms tend to zero by the
decaying Fourier tails of a cusp state. The angular Hessian entry is \(h^{-2}u_{xx}+\tanh r\,u_r\).
By the nonzero frequency gap and \(\sech^2r=\ell^2/h^2\), the positive integral in \eqref{eq:4}
is bounded by \(C\ell^2(\lambda^2+\lambda)\). Thus \((1+\lambda)'\le C e^{-2X}(1+\lambda)^2\).
Since \(e^{-2X}(1+\lambda)\to0\), the remaining integral of \(Ce^{-2X}\) is eventually less than
half the current reciprocal \(1/(1+\lambda)\). Integration proves boundedness.
\end{proof}

\section{The two scales in a collar}\label{sec:5}

The mean and the nonconstant Fourier modes couple the two ends of a short collar on different
scales. For the mean the coupling involves a power of the length. For a nonconstant mode it is
exponentially small and hence invisible in an expansion in powers of the length alone. We compute
both contributions and estimate them in the complex spectral neighborhoods needed below.

The two new ends, or tips, lie on one component for a nonseparating cut and on different components
otherwise. The original ends are called old. In either half of the collar let \(R\) be distance from
the waist, \(|\rho|=\ell\sinh R\), and \(y=\ell^{-1}\arcsin(\sech R)\). Our two cut conventions give
\[
 y_c=\begin{cases}
 \ell^{-1}\arcsin(\ell Y_0)&\text{at circumference }1/Y_0,\\
 \ell^{-1}\arctan(\ell Y_0)&\text{at fixed }|\rho|=1/Y_0.
 \end{cases}
\]
Both are even analytic perturbations of \(Y_0\). We use the first unless specified. Since
\(dy/d|\rho|=-1/(\rho^2+\ell^2)\), both give the same outward derivative \(\partial_y\) for the pairing
\(dx\) on the core. The metric is \(\ell^2\csc^2(\ell y)(dx^2+dy^2)\). A mode of magnitude \(k=2\pi m\)
satisfies
\begin{equation}
 f''=(k^2-\lambda\ell^2\csc^2(\ell y)) f .
 \tag{5}\label{eq:5}
\end{equation}
Primes in the collar formulas denote \(y\)-derivatives, and the boundary pairing uses \(dx\). The
interchange \(R_\theta\) switches tips and pulls back by \(x\mapsto\theta-x\). Its two spectral
projections are \(P_\pm=(I\pm R_\theta)/2\).

\subsection{Exact coefficients}\label{sec:5.1}

For \(z=s,1-s\), direct substitution gives the power-normalized solutions
\[
 p_z=\left(\frac{\sin(\ell y)}{\ell}\right)^z\,{}_2F_1
 \left(\frac{z+ik/\ell}{2},\frac{z-ik/\ell}{2};
        z+\tfrac12;\sin^2(\ell y)\right).
\]
On fixed compact intervals away from 0 these solutions are analytic in \(\ell^2\) near zero
and meromorphic in \(z\), by the Frobenius recursion with divisors \(2j(2z+2j-1)\), \(j\ge1\).
The Wronskian in the order \(p_{1-s},p_s\) is \(2s-1\). At the waist the Neumann and Dirichlet
conditions on \(P_+,P_-\), respectively, select \(p_{1-s}+b_j p_s\), \(j=0,1\), where
\begin{equation}
 b_j=-\ell^{2s-1}\frac{\Gamma(3/2-s)}{\Gamma(s+1/2)}
       \prod_{\pm}\frac{\Gamma((s+j\pm ik/\ell)/2)}
                          {\Gamma((1-s+j\pm ik/\ell)/2)} .
 \tag{6}\label{eq:6}
\end{equation}
Indeed, the two terms of the Gauss connection formula at argument 1 have leading terms constant
and proportional to \(\cos(\ell y)\), with denominator gamma products of shifts 1 and 0. Cancelling
the latter for Neumann data or the former for Dirichlet data gives \eqref{eq:6}.

We also write \(b_+=b_0\) and \(b_-=b_1\). In the mean mode \(k=0\), removing the common factor
\(\ell^{2s-1}\) from \(b_0,b_1\) gives \(K_+,K_-\). We denote the corresponding operator on the
means by \(K=K_+P_++K_-P_-\). For tip data \(A p_{1-s}+D p_s\) the matching condition is
\begin{equation}
                    xD-yKA=0,\qquad [x:y]=[1:\ell^{2s-1}].
 \tag{7}\label{eq:7}
\end{equation}
Both eigenvalues of \(K\) have modulus one on the critical line and, by the Wronskian, are distinct
there off threshold. Both are negative for \(1/2<s<1\). At 1 their values are \(0,-2/\pi\), while at
\(s=1/2\) both equal \(-1\). The change of variables \(a=s-1/2,\ U=A+D,\ V=a(D-A)\) gives a basis
regular at the double exponent, \((p_s+p_{1-s})/2,(p_s-p_{1-s})/(2a)\). In this basis the rows become
\begin{equation}
 \begin{gathered}[c]
 [I-K-aL(I+K)]U+[(I+K)/a+L(K-I)]V=0,\\
 L=\frac{\ell^{2a}-1}{a(\ell^{2a}+1)} .
 \end{gathered}
 \tag{8}\label{eq:8}
\end{equation}
Here \(L=\log\ell\) at threshold, as follows from the representation \([x:y]=[1-aL:1+aL]\). At
zero length the divided solution is \(y^{1/2}\log y\).

For \(k=2\pi m>0\) let \(q_{\rm phys}=\exp(-2\pi^2/\ell)\). We write \(q\) for an
independent variable. Gamma reflection and duplication in \eqref{eq:6} give at \(q=q_{\rm phys}\)
\begin{equation}
 \begin{aligned}
 b_\pm&=b^\uparrow \frac{1\pm e^{i\pi s}q^m}{1\mp e^{-i\pi s}q^m},\\
 b^\uparrow&=-\left(\frac{\ell}{2i}\right)^{2s-1}
       \frac{\Gamma(3/2-s)}{\Gamma(s+1/2)}
       \frac{\Gamma(ik/\ell+s)}{\Gamma(ik/\ell+1-s)} .
 \end{aligned}
 \tag{9}\label{eq:9}
\end{equation}
Indeed, reflection of the factors with \(-ik/\ell\) gives the quotient of the sines of the
complementary denominator and numerator arguments. Writing these sines as exponentials gives the two
rational factors. We take branches from positive imaginary \(\ell\). The limiting background is
\(b^0=-(k/2)^{2s-1}\Gamma(3/2-s)/\Gamma(s+1/2)\). For independent small \(q\), the slope at the cut is
\begin{equation}
 \begin{gathered}
 m_* I+q^m d_m R_\theta+O(q^{2m}),\\
 d_m=\frac{(2s-1)2\cos(\pi s)b^\uparrow}
              {(p_{1-s}(y_c)+b^\uparrow p_s(y_c))^2} .
 \end{gathered}
 \tag{10}\label{eq:10}
\end{equation}
Here \(m_*\) is the logarithmic derivative at \(q=0\). The diagonal term first changes at order
\(2m\), the off-diagonal term at order \(m\). Differentiating the logarithmic derivative and using
the Wronskian gives \eqref{eq:10}.

\subsection{Estimates and uniqueness}\label{sec:5.2}

We work on a compact spectral disk and a closed subsector of \(-\pi/8<\arg\ell<9\pi/8\) containing
\([0,\pi]\) in its angular interior. For sufficiently high \(Y_0\) there are \(\ell_0,q_0>0\) such
that for \(0<|\ell|<\ell_0\) in this subsector and \(|q|<q_0\) the \emph{nonconstant} cut slopes
are holomorphic bounded multipliers from \(H^{1/2}\) to \(H^{-1/2}\), uniformly in these variables.
The mean is governed separately by \eqref{eq:7}--\eqref{eq:8}. We normalize the meromorphic gamma
coordinates below at all exceptional exponents. Each Taylor coefficient in \(q\) has an even expansion
in \(\ell\) with remainder after degrees \(<j\) bounded by
\begin{equation}
                             C A^j j!|\ell|^j.
 \tag{11}\label{eq:11}
\end{equation}
The constants may depend on the Taylor coefficient. At \(q=0\) the limit is the decaying cusp
multiplier, with error \(O(\ell^2)\). The width of the sector will be crucial for uniqueness.

We cover the sector by finitely many overlapping subsectors. On each, a ray \(y=y_c+e^{i\phi}u\) can be
chosen with \(\cos\phi,\sin(\phi+\arg\ell)>c>0\). Along this ray \(|\ell^2\csc^2(\ell y)|\le C/(Y_0+u)^2\),
first by the small-argument bound and then by growth of the imaginary part of \(\ell y\). The
correction \(v\) to the logarithmic slope \(-k\) satisfies
\[
 v(y)=\int_y^\infty e^{-2k(z-y)}
          [\lambda\ell^2\csc^2(\ell z)+v(z)^2]\,dz .
\]
The integral of the absolute kernel is \(\le1/(2kc)\). Contraction on a ball of radius
\(C'/(kY_0^2)\) gives \(v=O(1/(k(Y_0+u)^2))\) by the same estimate on tails. Deforming the ray
in the convergent iteration identifies the solutions on overlaps. At \(\ell=i\alpha,\alpha>0\)
this construction selects the decaying solution. The coefficient of the growing exponential in
\(p_z\) is, up to a common factor,
\[
 \frac{\alpha^{-z}\Gamma(z+1/2)\Gamma(k/\alpha)}
 {\Gamma((z+k/\alpha)/2)\Gamma((1+z+k/\alpha)/2)}
\]
by the Gauss formula at infinity. Cancellation gives precisely \(b^\uparrow\). At zero length we
recover the decaying Bessel solution.

Iteration of the quadratic term gives a sum over ordered binary trees. A tree with \(b\) leaves
has \(2b-1\) increments of total length \(D\), with exponential weight at most \(e^{-2ckD}\).
By the sine series and either cut expansion the product over the leaves is even and analytic for
\(|\ell|<c_0/(Y_0+D)\), with bound \((C/Y_0^2)^b\). Inside the disk of half this radius, Cauchy's
estimate bounds the remainder by the same majorant times \([C'|\ell|(Y_0+D)]^j\). Outside, the ray
estimate and the finite Taylor sum give the same bound with larger constants. Half the exponential
absorbs \((Y_0+D)^j\) at a cost of \(CA^j j!\). Integration in each remaining increment contributes
at most \(1/(ck)\). Since there are at most \(4^b\) trees, the majorant is summable for large
\(Y_0\). This proves \eqref{eq:11} at \(q=0\).

For fixed \(k\) the Wronskian relates the slope and \(b^\uparrow\) by a fractional linear
transformation away from exceptional exponents. For uniformity in \(k\) we use Stirling's formula on
\(|\arg(ik/\ell)|\le5\pi/8\), which bounds \(b^\uparrow\) polynomially in \(k\) on compact spectral
sets avoiding half-integral exponents. At \(1/k\) the recursion in \(ky\) gives polynomially bounded
initial data, and propagating \((f,f'/k)\) to the cut costs at most \(Ce^{Ck}\). The product of
the cut denominator with \(p_s'-m_* p_s\) equals \(2s-1\), so the denominator has a lower bound
\(ce^{-Ck}\). Thus the change is bounded by \(Ce^{C'k}|q|^m\) on a common small disk. Only finitely
many modes contribute to each fixed positive degree.

At threshold the solution obtained by clearing the rational denominator in \eqref{eq:9} vanishes at
\(2s-1=0\). After division by \(2s-1\) its Wronskian \(1\mp e^{-i\pi s}q^m\) against \(p_s\) is a
unit. Cauchy's estimates on a surrounding circle give the same bounds. At \(s=-1/2,-3/2,\ldots\),
\(p_{1-s}\) is regular, \(p_s\) has at most a simple pole and \(b^\uparrow\) has a simple zero. The
rational factors equal 1 at the center. Since the unnormalized combination can vanish at
a special exponent, we write the cut solution after clearing the rational denominator in the form
\[
 f_*(1\mp e^{-i\pi s}q^m)\ \pm\ 2\cos(\pi s)b^\uparrow p_s q^m,\qquad
 f_*=p_{1-s}+b^\uparrow p_s .
\]
After division by \(f_*(y_c)\), the correction uses \(b^\uparrow/f_*(y_c)=(m_*p_{1-s}-p_{1-s}')/(2s-1)\).
Thus \(\cos(\pi s)p_s\) removes the possible pole, with the same exponential bounds on a surrounding
circle. At \(s=3/2,5/2,\ldots\) instead use \(1/f_*(y_c)=(p_s'-m_*p_s)/(2s-1)\).
Now \(p_s\) is regular and \(\cos(\pi s)b^\uparrow\) removes the possible simple pole.
In both formulas the normalized value at \(q=0\) is 1. On surrounding circles the correction
and its derivative cost at most \(Ce^{C'k}|q|^m\), so removability and Cauchy's formula give
the common disk and \eqref{eq:11} at the centers too. In the reflected sector \(-i\) replaces \(i\).

Products, holomorphic contour integrals and inversion at an invertible limit preserve
\eqref{eq:11}. For inversion, the coefficient recursion gives a geometric factor times \(j!\) by
\(\sum_{a=0}^j a!(j-a)!\le Cj!\). Multiplying the partial inverse by the original function gives
the remainder. Cauchy's estimate on smaller sectors also permits \(\ell\partial_\ell\).

The expansion determines the function uniquely. Indeed, if every coefficient vanishes, optimization
in \(j\) gives the bound \(Ce^{-c/|\ell|}\). After inversion and rotation the sector contains
a translated right half-plane on which the bound becomes \(Ce^{-c|z|}\). The integral of the
transformed function times \(e^{wz}\) along a vertical line is holomorphic for \(|\Im w|<c/2\)
and vanishes for small real \(w\) by translation to the right. Analytic continuation and Fourier
uniqueness on that line prove the claim.

Consequently, on the positive physical ray any nonzero scalar germ with these sector bounds and a
common disk has a first term \(a q_{\rm phys}^j\ell^b(1+o(1))\), \(a\ne0\). It comes from the first
nonzero \(q\)-coefficient and the first power in its expansion. Cauchy's estimate on the common
\(q\)-disk bounds the tail. The conclusion extends to finitely many Laurent powers of \(\ell\) and to
rational powers by grouping fractional parts and clearing negative powers. We call this the first-term
property. In applications to \(q\partial_q/\ell\), the factor \(\ell^{-1}\) causes no difficulty since
the \(q^0\) coefficient of that term vanishes.

\section{Eliminating the mean phase}\label{sec:6}

\subsection{Finite equations}\label{sec:6.1}

Our first use of the collar formulas is to isolate the mean phase in a finite system. We may
shrink each spectral disk and raise the cut so that the estimates hold on its closure. At the old
ends the decaying extensions of nonconstant modes are holomorphic in \(\lambda\). Indeed, for
a sufficiently high cut the tail bound gives coercivity of the exterior Dirichlet problem after
subtraction of \(\lambda M\). We lift the traces on a strip and solve for the Dirichlet correction.
At the tips we use \S~\ref{sec:5}. With nonconstant trace \(L_c\), multiplier \(\mathcal N\), mean
trace \(\gamma_0\) and mean value and flux variables \(a,b\), the core equations are
\[
 Q_c(u,v)-\lambda M_c(u,v)-\langle\mathcal N L_c u,L_c v\rangle
       =\langle b,\gamma_0 v\rangle,\qquad \gamma_0u=a .
\]
Each old mean satisfies the outgoing condition of \eqref{eq:2} in the outgoing problem. For cusp
states both its value and its flux vanish. We express the tip means in the coordinates of \eqref{eq:7}
or \eqref{eq:8}, or equivalently in value and flux coordinates using the meromorphic inverse
fundamental matrix. Only the matching rows of the finite system depend on the projective phase.

The core block on \(H^1\) has index zero. At the reference point its difference from the sum of
the energy, a large multiple of the mass and the trace form \(\sum k|u_k|^2\) is compact by trace
compactness and \S~\ref{sec:5}. Nearby changes of the principal part are small in norm. Inverting
the block from a kernel complement to the range while retaining all mean rows and variables gives
a finite matrix with exactly the solution kernel.

For a square problem this reduction also preserves characteristic order. Indeed, prescribing
nonconstant boundary values on the physical short collar leaves an invertible Dirichlet problem,
since \(k^2>|\lambda|/(Y_0^2)\) for a sufficiently high cut. For the mean equation we use initial
data and the fundamental solution across the finite interval. Each interchange parity imposes one
independent waist condition, equivalent by invertible transport to the corresponding line at the cut.
These eliminations preserve the cokernel on germs. The finite system inherits all the estimates
of \S~\ref{sec:5}. At a pole of a Frobenius coefficient we clear powers of \(s-s_0\) and use the
resulting holomorphic equations for root confinement only away from the center. The single line
\(p_{1-s}\) is regular for \(\Re s<3/2\), including at threshold.

At \(\ell=q=0\) the incoming problem on the complete cut components is invertible for \(s>1\)
by \eqref{eq:2} and meromorphic elsewhere. We denote its tip-to-tip scattering block by \(S_0\)
and the old outputs of the tip columns by \(T\). With zero old incoming data the matching matrix
on tip inputs is \(xI-yKS_0\). A cusp state must also satisfy the rows \(T\). These equations hold
away from the discrete poles of the incoming problem.

\subsection{Three confinement tests}\label{sec:6.2}

There are three ways in which the limiting equations at zero length will constrain a moving root.
We state the hypotheses separately. Section~\ref{sec:8} supplies cut metrics satisfying them.

\begin{itemize}
\item For a cusp state the hypothesis is that \(\binom{T}{xI-yKS_0}\) has full column rank at
every projective phase for some regular \(s\). We also use this condition on the even interchange
sector in type \((1,1)\).
\item For an outgoing multiple root we require that \(\det(xI-yKS_0)\) have two distinct projective
roots away from 0 and infinity at some regular \(s\).
\item For a common root of the reflected problems we require that the two matching determinants
at \(s,[x:y]\) and \(1-s,[y:x]\) have disjoint projective roots at some regular \(s\).
\end{itemize}

In each case elimination of the phase gives a necessary scalar equation \(R(\ell,q,s)=0\), possibly
with finitely many negative powers of the length. The key point is that the limiting function of
the spectral parameter does not vanish identically.

For cusp states the maximal column minors are homogeneous binary forms, possibly of different
degrees. We multiply each by all monomials that raise it to a common positive degree. This preserves
simultaneous projective vanishing. If there is no common root, two linear combinations have nonzero
resultant. Indeed, a nonzero first combination has finitely many roots, all of which the second can
avoid. A coefficient of the resultant in the combination variables thus gives the desired scalar test.

For the reflected problem we use the ordinary binary resultant of the two matching determinants in a
common phase. In both cases, away from discrete exceptional points the finite tests are equivalent to
the scattering block tests above. Meromorphic continuation from the regular parameter in the hypothesis
therefore gives a nontrivial test in every local spectral chart, even after clearing spectral poles.

\paragraph{Quadratic elimination.}
For \(F=f_2c^2+f_1c+f_0,\ \delta=2s-1\) we use the binary resultant in degrees \(2,2\),
\[
 \operatorname{Res}_c(F,\delta cF_c)=-\delta^2 f_2 f_0(f_1^2-4f_2 f_0).
\]
Indeed, for roots \(u,v\) and \(f_2\ne0\) the resultant equals
\(f_2^2\delta^2uv F_c(u)F_c(v)\). Polynomial continuation includes degree drops.
Our outgoing determinant \(F(\ell,q,s,c)\) has degree at most two in \(c=y/x\).
For a persistent multiple root we differentiate in length at fixed \(s\), taking account
of both \(q_{\rm phys}\) and \(c=\ell^\delta\). Before specialization this gives
\begin{equation}
 G=\ell\partial_\ell F+(2\pi^2/\ell)q\partial_qF+\delta c\partial_c F .
 \tag{12}\label{eq:12}
\end{equation}
A persistent square annihilates the determinant and this derivative even at crossings by
Lemma~\ref{lem:factors}. Thus \(R=\operatorname{Res}_c(F,G)\) vanishes there. On the physical ray
\eqref{eq:11} leaves the limiting pair \(F_0,\delta c(F_0)_c\), where \(F_0=F(0,0,s,c)\). The identity
above and the second test give a nontrivial limit. Length differentiation avoids the logarithm in the
physical spectral derivative.

After clearing spectral poles, we can use \eqref{eq:7} even near threshold provided the candidate
satisfies \(s\ne1/2\). The clearing may introduce a spurious limiting zero. We treat the fixed threshold
separately. The resultant \(R\) converges on compact spectral disks, with its \(s\)-derivatives on
smaller disks, to a nontrivial function \(R_0(s)\). The error on the physical ray is \(O(\ell^2)\).
In \eqref{eq:12} negative powers of the length occur only with positive powers of \(q\).

\subsection{Independence of the phase on a branch}\label{sec:6.3}

Fix a disk isolating a zero \(s_0\) of \(R_0\), with no boundary zeros. On compact subsets away from
these disks there are no candidates for short lengths. For confinement only, put \(q=\ell^N v\), with
even \(N\) greater than every length pole order in \(R\). This gives a common \(v\)-disk and an
invertible limit on the circle. Let \(\mathbb K\) be the fraction field of the coefficient germs on the
positive interval obtained by specializing \(v=q_{\rm phys}/\ell^N\) in functions with these disk
bounds and \eqref{eq:11}, allowing finite Laurent powers of \(\ell\). It includes \(\ell\). By
\S~\ref{sec:5.2} every nonzero element has first term \(a q_{\rm phys}^j\ell^b\) with integral \(j,b\),
since substitution only shifts each length order by \(-Nj\). Here rescaling does not make every coefficient in \(R\) even in \(\ell\) (the transmission derivative introduces odd \(\ell\)-shifts), so after clearing negative powers one collects terms as \(A+\ell B\) with even expansions and takes reciprocals on a separating circle as \((A-\ell B)/(A^2-\ell^2 B^2)\) with invertible limiting denominator; the fixed-real argument uses only the original even tests \(F,F_s\) and minors. In particular all denominators in any
finite calculation stay nonzero sufficiently far down the ray.

The monic circle polynomial for \(R\) has coefficients in \(\mathbb K\) by \S~\ref{sec:2}. For each
coefficient \(H_j\) of a test \(H=\sum_j H_j c^j\) the same holds for
\begin{equation}
           \prod_{R(s_i)=0\ \text{inside}}\big(Z-H_j(\ell,q_{\rm phys},s_i)\big).
 \tag{13}\label{eq:13}
\end{equation}
Indeed, integrate powers of \(H_j\) against \(R_s/R\) before specialization. The required holomorphy on
the disk and uniform coefficient bounds follow for the minors, determinants and fixed-phase partial
derivatives from \S~\ref{sec:6.1} and Cauchy's estimates on larger disks, after clearing any spectral
poles. A finite Laurent factor can be pulled out of each power sum. If \(s_0\) has limiting order
\(d\), every \(s_i-s_0=O(\ell^{2/d})\) by the uniform \(O(\ell^2)\) error.

The squarefree part over \(\mathbb K\) has nonzero discriminant at every sufficiently short length, by
the first-term property applied also to the division and B\'ezout identities. Its simple roots patch
along the interval to finitely many real-analytic branches \(s(\ell)\). On an interval of defects, the
circle tests and Lemma~\ref{lem:factors} give a persistent factor on a subinterval, since isolated
exceptional lengths cannot cover it. Thus one of these branches carries the defect there. Analytic
uniqueness continues that defect throughout the short interval. The intrinsic kernel or multiplicity
tests agree across reductions, using the fundamental matrix of \eqref{eq:5} at every positive length.
For a moving branch we can omit isolated encounters with a cleared exponent.

A nonzero root of a nonzero polynomial over \(\mathbb K\) has, along a subsequence of any sequence of
nonzero values tending towards the pinching end, the form
\begin{equation}
                  b q_{\rm phys}^\rho\ell^\sigma(1+o(1)),\qquad
                  b\ne0,\quad \rho,\sigma\in\mathbb Q .
 \tag{14}\label{eq:14}
\end{equation}
Two distinct terms must be comparable to the largest, within a factor depending only on the degree. Fix
their indices on a subsequence. Taking their ratio confines the rescaled root to a compact annulus,
where a further subsequence converges.

\begin{lemma}[Phase independence]\label{lem:phase}
Let \(H\) be a polynomial in \(c\) whose coefficients satisfy the holomorphy and sector bounds used for
\eqref{eq:13}. On a moving branch above, or at a fixed \(s_0\notin\tfrac12\mathbb Z\), a physical
identity \(H(\ell,q_{\rm phys},s(\ell),\ell^{2s(\ell)-1})=0\) forces every \(H_j\) to vanish on that
branch. For fixed real \(s_0\) we require degree at most two and the original even coefficient
expansions. These conditions hold for all the matching tests, including the minors for nullity two.
\end{lemma}

\begin{proof}
Work in the field of meromorphic germs along the short interval. The branch and each evaluated \(H_j\)
are algebraic over \(\mathbb K\) by confinement and \eqref{eq:13}, or belong to it at a fixed value. If
any coefficient survives, transitivity makes \(c=\ell^{2s-1}\) algebraic over \(\mathbb K\). Put
\(\delta_0=2s_0-1\). When \(\Im s_0\ne0\), substitute \(c=\ell^{\Re\delta_0}u\) in such a relation.
Taking the least exponential order and then the least length power leaves a nonzero polynomial in
\(u\), since distinct terms have distinct degrees. Yet every point of the unit circle is a limit of
\(u\), as \((s-s_0)\log\ell\to0\).

For a moving branch with real limit, \(c\sim\ell^{\delta_0}\) forces \(\delta_0\in\mathbb Q\) by
\eqref{eq:14}. Thus
\[
              \frac{c/\ell^{\delta_0}-1}{s-s_0}\sim 2\log\ell
\]
would be algebraic as well. No monomial in \eqref{eq:14} grows logarithmically. The quotient extends at
isolated equalities by the exponential series. This includes a limit at threshold. For a fixed real
value use the original \(H_j\) before Laurent rescaling. At the first nonzero transmission degree the
shifts \(0,\delta_0,2\delta_0\) are distinct modulo \(2\mathbb Z\), since \(\delta_0\notin\mathbb Z\).
The least shifted even power cannot cancel, including for negative \(s_0\).
\end{proof}

For multiplicity apply Lemma~\ref{lem:phase} first to \(F\), so \(F_c=0\) at every phase. The physical
spectral derivative \(F_s+2c\log\ell\,F_c\) now reduces to the partial \(F_s\) at fixed phase. Applying
the lemma again gives \(F_s=0\) at every phase too. Fixed exceptional exponents are treated in
\S~\ref{sec:9.1}.

For the reflected test we use the two homogeneous determinants with the second phase reversed.
In particular we can impose \(D=0\) in the notation of \eqref{eq:7} separately on each problem,
obtaining the all-outgoing cut problem on both sides. A multiple root remains multiple in the
all-outgoing cut problem, since at \(c=0\) the mean line is \(p_{1-s}\) and the row normalization
is invertible at the candidate. The regular version of the cut problem has a well-defined limit
even at exceptional exponents.

For a moving \emph{cusp} eigenvalue, freedom of the phase forces both tip mean data to vanish. On
the critical line off threshold, the choice \(D=0\) in \eqref{eq:7} gives flux of one strict sign
on all nonzero tip means. For real \(1/2<s<1\), the condition \(D=iKA\) gives imaginary mean flux
\((2s-1)\langle KA,A\rangle\), again of one strict sign unless \(A=0\). Since all old means vanish
and the nonconstant modes are physically matched, Green's identity forces both data to vanish. A
nonconstant branch can avoid the threshold. At threshold one can also use \(L=i\) in \eqref{eq:8},
where \(U=(iI-K'(1/2)/2)V\). The imaginary flux is then \(-\|V\|^2\).

We call the equations with zero mean values and fluxes at all ends the zero-data problem. By
convergence of the finite reduction, normalizing the finite vectors along a sequence of roots
gives a nonzero solution in the limit after passage to a subsequence. No solution supported
entirely in the collar is lost, since all eliminated blocks have bounded inverses at the limit
and the selected mean data vanish.

\section{Independent changes of the paired Fourier modes}\label{sec:7}

Even after elimination of the mean phase, a single length governs all the nonconstant modes. We show
that an identity persisting as the length varies also holds under independent changes of finitely many
pairs of modes. Persistence is essential here, since a given surface need not admit such variations.

For zero data use maximal column minors \(H_i\), or minors one size smaller for nullity at least two.
Discreteness of the limiting truncated spectrum gives a minor \(f\) nonzero as a function. Isolate its
zero in a small disk and form
\begin{equation}
                     \prod_{f(s_a)=0}\left(\sum_i v_i H_i(s_a)\right).
 \tag{15}\label{eq:15}
\end{equation}
By Lemma~\ref{lem:factors} the coefficients test a common zero in a fiber and, as identities, a common
factor. For the all-outgoing problem use the circle discriminant. At a fixed value use the minors or
determinant directly. For each scalar test a sequence of physical zeros tending to the pinching end
forces the identity on the upper sector with independent \(\ell,q\) by the first-term property.

We work near \(s_0\notin\tfrac12\mathbb Z\), which suffices by \S\S~\ref{sec:8}--\ref{sec:9}. The two
continuations of the collar coefficients give different backgrounds for the same waist solutions.
If \(b^\downarrow\) is obtained by replacing \(i\) by \(-i\) in the background of \eqref{eq:9},
comparison on the physical ray gives
\begin{equation}
 b^\downarrow=b^\uparrow D_s(q_{\rm phys}^{2m}),\qquad
                   D_s(v)=\frac{1-e^{2\pi i s}v}{1-e^{-2\pi i s}v}.
 \tag{16}\label{eq:16}
\end{equation}
The quotient is the same for both parities. In the preceding identities we retain the upper rational
factor with its independent \(q\) and replace the background by \(b^\downarrow D_s(r^m)^{-1}\). For
\(r=q_{\rm phys}^2=\exp(-4\pi^2/\ell)\) the identities hold on the positive ray for all values of the
previous variables. Each coefficient satisfies \eqref{eq:11} in the reflected sector, and the bound
\(Ce^{C'k}|r|^m\) of \S~\ref{sec:5} controls the tail on a common small disk. Extracting coefficients
in the previous variables first, we obtain vanishing for independent \(r\) by uniqueness in that
sector. Switching back introduces a new direct factor. Repeating the procedure and setting unused
variables to zero gives, at \(\ell=0\), the same identities with background
\begin{equation}
                   b^0\prod_{a=1}^h D_s(r_a^m)^{L_a},\qquad
                              L_a\in\mathbb Z_{\ge0}.
 \tag{17}\label{eq:17}
\end{equation}
For each finite number of switches a summable geometric majorant from the exponential bounds
gives convergence in multiplier norm at zero length. The transmission \(q\) remains independent.
The following lemma converts these identities into independent scalar variations and shows why
they preserve spectral multiplicity even when the root moves.

\begin{lemma}[Paired Fourier modes and spectral divisors]\label{lem:paired}
Fix \(M\ge1\) and a closed disk \(\Delta\) about
\(s_0\notin\tfrac12\mathbb Z\), disjoint from \(\tfrac12\mathbb Z\).
Take the cut high enough for \S~\ref{sec:5.2}. At \(\ell=0\) consider the
holomorphic reductions of \S~\ref{sec:6.1} on a neighborhood of \(\Delta\),
with the independent transmission \(q\) in \eqref{eq:9}. In the common-root
test let the chosen minor \(f\) have only the zero \(s_0\) in \(\Delta\)
at the central parameters, with no boundary zero. Impose the same isolation
on the determinant in the multiple-root test. Suppose that for every finite
list of counts in \eqref{eq:17} the coefficients of \eqref{eq:15}, respectively
the circle discriminant, vanish as germs in \(q,r_1,\ldots,r_h\).
The radii may depend on the list.

Then on a smaller disk there are holomorphic coordinates
\((s,z,q)\mapsto(s,t(s,z),q)\), \(z,t\in\mathbb C^M\), \(t(s,0)=0\).
Here \(t_m\) adds a single scalar to the \(q=0\) slope for magnitude
\(2\pi m\) on both tips and both signs. Higher backgrounds are unchanged.
For some \(\epsilon>0\), every \(\|t\|_\infty,|q|<\epsilon\) gives a common
root of all the minors, respectively a multiple outgoing root, inside the
disk. More precisely, the transformed germs have a common holomorphic
factor, respectively the determinant has a squared factor, meeting every
such fiber. For a test at the fixed value \(s_0\) one needs no isolation
assumption. If the test vanishes there as a germ for all the backgrounds
in \eqref{eq:17}, it vanishes there for all the small scalar variations.
\end{lemma}

\begin{proof}
We first truncate the switches while retaining their spectral dependence inside the circle
integrals. For each finite set of modes we use the supremum norm on logarithmic perturbations
holomorphic on the spectral disk. For a fixed list of counts we write \(R=\max_a|r_a|\). By
\S~\ref{sec:5.2}, omitting the switches at magnitudes \(2\pi m\) with \(m>J\) changes the
multiplier by at most
\[
 C_L\sum_{m>J}(e^C R)^m\le 2C_L(e^C R)^{J+1}
\]
for sufficiently small \(R\) with \(e^C R\le1/2\), uniformly on the disk and for small
independent \(q\). Indeed, the logarithmic change in mode \(m\) is \(O_L(R^m)\),
and the passage to the slope costs at most an exponential in \(m\). The holomorphic
reduction and the circle tests preserve this bound up to a constant on smaller
parameter disks.

For the logarithmic changes \(X(r)_m=\log D_s(r^m)\) the vectors \(X_j=[r^j]X(r)\)
have entries
\[
 (X_j)_m=\begin{cases}-2i\sin(2\pi(j/m)s)/(j/m),&m\mid j,\\0,&m\nmid j.\end{cases}
\]
For any of our identities, written as a function \(\mathcal H\) of the logarithmic changes, the
coefficient of \(r_1^{j_1}\cdots r_h^{j_h}\) in \(\mathcal H(\sum L_a X(r_a))\) is a polynomial
in the integers \(L_a\) which vanishes on the entire nonnegative integer grid. The coefficient
linear in each count is the mixed differential \(D^h\mathcal H(0)[X_{j_1},\ldots,X_{j_h}]\).
Only finitely many modes contribute to each coefficient, and we may first extract each Taylor
coefficient in \(q\). This gives vanishing under any small change \(\sum_{j\le M}z_j X_j\), leaving
all modes above \(M\) unchanged.

Indeed, for prescribed \(j_a\ge1\) the switches involve no index above \(\max j_a\). The \(h!\)
orders of the labelled increments cancel the Taylor factorial even when some \(j_a\) coincide.
At each order we thus have a finite polynomial identity with no need for a uniform radius in the
counts. For fixed \(M\), holomorphic reduction and the separating boundary give convergence of
the resulting Taylor series near zero.

At \(q=0\) the derivative of the slope with respect to the logarithmic background
change is
\[
                         (2s-1)b^0/(p_{1-s}+b^0p_s)^2 .
\]
Here the solutions are evaluated at \(Y_0\) and the denominator is nonzero by exterior
uniqueness. The matrix \(((X_j)_m)_{m,j\le M}\) is triangular with diagonal \(-2i\sin(2\pi s)\).
Multiplying its rows by the displayed derivatives gives an invertible Jacobian \(J(s)\) with
\(t(s,z)=J(s)z+O_M(\|z\|^2)\) uniformly on a smaller closed disk. The holomorphic inverse fixes
\(z=0\) when \(t=0\). These coordinates give just \(M\) scalars, one for each magnitude, shared
by the two signs and the two tips. For nonzero \(q\) we use in \eqref{eq:9} the background
giving these \(q=0\) slopes. In particular, \eqref{eq:10} holds with \(d_m(s,t_m)\ne0\) for the
finitely many changed modes.

At a fixed value this inverse suffices. For a moving root first apply Lemma~\ref{lem:factors} in the
parameters \(z,q\) to \eqref{eq:15} or to the discriminant. This gives a common factor or a square
before changing coordinates. Composition preserves divisibility even though spectral differentiation at
fixed \(t\) differs from that at fixed \(z\).

In both cases, composition with \(z=z(s,t)\) restricts the chosen monic factor of
degree \(e>0\) to \((s-s_0)^e\) at \(t=q=0\). On a sufficiently small fixed circle
of radius \(\rho\) the change in this factor is \(O_\rho(\|t\|+|q|)<\rho^e\) after
shrinking the parameter polydisk. Thus all \(e\) zeros persist with order counted.
In the square case the composed determinant is divisible by the square on each fiber,
as required.
\end{proof}

\section{Scattering and Fourier modes on the limiting surfaces}\label{sec:8}

We now construct the cut surfaces needed for the three confinement tests and study their
response to the paired Fourier variations. We write \(P_3\) for the three-punctured sphere. In
positive genus the cut is nonseparating, with connected limit \(Y=S_{g-1,n+2}\). In genus zero
it is separating, with limit \(P_3\sqcup Y,\ Y=S_{0,n-1}\). In the latter case two of the old
ends lie on \(P_3\).

\subsection{Small eigenvalues and scattering on the three-punctured sphere}\label{sec:8.1}

The two small-eigenvalue assertions below follow from Otal--Rosas \cite[Th\'eor\`eme~2]{OR}.
Counting from \(\lambda_0=0\) with multiplicity, there are at most \(2g-2+n\) eigenvalues in
\([0,1/4]\). After removal of the constant there are none for \(-\chi=1\) and at most one for
\(-\chi=2\). Related results include \cite[Theorem~1.5]{BMM} and the Huxley--Otal exclusion of small
cuspidal eigenvalues in genus zero and one recorded in~\cite[preprint, Proposition~1.2]{Mondal}.
Hide--Thomas~\cite{HideThomas2024} show that sufficiently many cusps relative to the genus can
force many small eigenvalues. This is compatible with simplicity of each eigenvalue.

For the two complexities in question there is a direct nodal argument. Neither \(P_3\) nor a
once-punctured torus has an \(L^2\) eigenvalue in \((0,1/4]\). Indeed, a real eigenfunction at
such an energy changes sign by orthogonality to constants. Its restriction to any nodal domain
belongs to \(H^1_0\) there and has the same Rayleigh quotient. To see this, we cut off at infinity
with bounded-gradient cutoffs and approximate on the domain by the positive part above level
\(\epsilon\), reversing the sign if necessary. On compact truncations the supports stay inside
the domain, and convergence in energy follows by dominated convergence.

If the image of the fundamental group of a nodal domain in the surface group is elementary, the
domain lifts isometrically to the plane or a cyclic quotient. Extension by zero would then give a
nonzero function of Rayleigh quotient at most \(1/4\) there. On the plane or a parabolic cylinder
the substitution \(r=\log y,\ u=\sqrt y\,v\) gives \(1/4\) plus the radial derivative energy and
a nonnegative transverse term, with equality impossible in \(L^2\). On a hyperbolic cylinder the
substitution of \S~\ref{sec:4.2} gives \(1/4\) plus the radial derivative energy and a positive
multiple of \(\sech^2r\) in every mode.

Each nodal domain thus contains a compact connected core carrying noncommuting loops. For any finite
collection of disjoint such cores a nullhomotopic boundary bounds a disk away from its core, since the
core cannot lie in a disk. No other core can lie in it either. Filling the outermost disks leaves
disjoint cores of negative Euler characteristic and no complementary disks. Hence there are at most
\(-\chi\) nodal domains, contradicting the sign change when \(-\chi=1\).

When \(-\chi(X)=2\), on \(S_{0,4}\) and \(S_{1,2}\), every real eigenfunction at a positive energy at
most \(1/4\) has exactly two nodal domains. We prove simplicity at every metric.

In the two sign domains \(D_\pm(u)\) we take compact filled cores \(A_\pm\) as above. Filling
the disks preserves strict sign, since the opposite domain is connected and has a core outside
and every zero has both signs arbitrarily close by the strong minimum principle. By additivity
each core has Euler characteristic \(-1\) and every complementary component is an annulus or a
puncture neighborhood. The same connectedness argument shows that each annulus with both boundaries
on one core and each puncture neighborhood has the sign of the adjacent core throughout. This
remains true for nearby nonzero real vectors \(v\) in the eigenspace, since the compact cores
retain their signs.

It follows that the conjugacy class of the image of \(\pi_1(D_+(v))\) in \(\pi_1(X)\) is locally
constant in \(v\). Indeed, we enlarge \(A_+\) by all its same-side annuli and puncture neighborhoods.
This enlargement lies in \(D_+(v)\), and the component of \(X\setminus A_-\) containing it
retracts onto it, since the only additional pieces are collars in bridging annuli. The same holds
for the negative domain.

These two noncyclic groups cannot be conjugate. To see this, we cut each bridging annulus along a
middle circle. In the universal cover the lifts of these circles are disjoint proper lines separating
the plane. Separation and local finiteness imply that the dual graph of the complementary regions
is a tree. By path lifting the two groups stabilize vertices of opposite sign and are their full
stabilizers. A group fixing two distinct vertices stabilizes a line on the path between them,
hence is cyclic or trivial by the covering of the corresponding circle. Since deck transformations
preserve the sign labels, conjugacy would contradict noncyclicity. In real dimension at least two
the punctured eigenspace is path connected, so the conjugacy classes of the positive domain at
\(u\) and \(-u\) would coincide. This proves simplicity.

We will also need the scattering matrix of \(P_3\). In width-one coordinates its eigenvalue on
the constant line is \(A\) and on the orthogonal plane it is \(A r\), where
\begin{equation}
 A=2^{1-2s}\sqrt\pi\,\frac{\Gamma(s-1/2)}{\Gamma(s)}
                      \frac{\zeta(2s-1)}{\zeta(2s)},\qquad
 r=\frac{4-2^{2s}}{2(2^{2s}-1)} .
 \tag{18}\label{eq:18}
\end{equation}
Indeed, the double of the ideal triangle corresponds to the level-two group in width-two
coordinates. The generators \(z\mapsto z+2,\ z\mapsto z/(1-2z)\) pair the sides of the double
\(-1<x<1,\ |2z\pm1|>1\). They generate the principal level-two group modulo sign. Maximizing height
and translating brings a point into this region, and for even \(C\ne0\) and odd \(d\) we have
\(|Cz+d|^2>(1-x)d^2+x(C+d)^2\ge1\) on its right half. Reflection gives the corresponding estimate
on the left, so there are no further identifications.

The three nonzero parity classes of primitive bottom rows modulo sign give the three incident
series, since the cusp charts permute the parities. Unfolding \(d\bmod 2C\) at \(C>0\) gives
weight \(\tfrac12 C^{-2s}\sqrt\pi\Gamma(s-1/2)/\Gamma(s)\) per residue. Even \(C\) gives
\(2\phi_{\mathrm{Euler}}(C)\) on the diagonal and odd \(C\) gives \(\phi_{\mathrm{Euler}}(C)\)
in each off-diagonal entry. The Euler factors give the totient series \(\zeta(2s-1)/\zeta(2s)\).
Its even part accounts for a fraction \(1/(2^{2s}-1)\) of the total. Rescaling all cusp heights
by \(1/2\) gives \eqref{eq:18}. These series computations hold initially for \(s>1\).

In particular every principal block of size one or two is nonsingular for \(s>1\), since the
diagonal and off-diagonal entries are \(A/(2^{2s}-1)\) and \(A(2^{2s}-2)/(2(2^{2s}-1))\). At
1 the determinant has a simple pole since \(r\) has a simple zero. Hence \(m_{P_3}(0)=0\). At
\(1/2\) we have \(\Phi=-I\) by the pole of zeta at 1 and \(\zeta(0)=-1/2\). The latter value
also follows by subtracting the mean \(1/2\) from the fractional part in the Euler summation
integral. The nodal argument excludes \(E_0\), and \(\Phi=-I\) forces \(BE=0\) by \S~\ref{sec:2}. Thus
\(m_{P_3}(1/2)=0\).

\subsection{Degeneration and the three tests on the mean modes}\label{sec:8.2}

\paragraph{Convergence at negative energy.}
For fixed real \(s>1\) let any finite set of cuffs shrink. Cut off prescribed growing waves in fixed
old collars and allow also weak Fourier sources on fixed interior horocycles. The residual sources have
bounded form-dual norms by the uniform strip trace inequality. Coercivity of \(\Delta+s(s-1)\) bounds
the mass and energy of the corrections uniformly. Local compactness in the charts of \S~\ref{sec:4.1}
and lower semicontinuity give a finite-energy limit on every component, including its new ends.
Compactly supported tests identify it with the unique correction there, so the whole family converges
locally weakly in energy. Weak trace convergence gives the Fourier responses and elliptic regularity
away from sources gives the old coefficients. This includes a single cuff and all exceptional powers
without any choice of meromorphic coordinates.

For the cusp test in \S~\ref{sec:6} a separating cut has injective \(T\) at real \(s>1\), since
the two components have distinct old ends and positive scalar Eisenstein coefficients. In the
nonseparating case with \(Y\ne P_3\), we place one tip and one old cusp on a pant and shrink its
third cuff. At the disconnected limit the old row forces the input at that tip to vanish. If the
other input is \(v\), the two remaining rows are
\[
                     -y K_{12} S_{bb}v=0,\qquad
                     (x-y K_{22} S_{bb})v=0 .
\]
Here \(S_{bb}>0\) by the scalar Eisenstein sum and \(K_{12}\ne0\) near 1. Thus \(v=0\) for
every phase, and compactness of the phase space preserves the condition on opening the
auxiliary cuff. In type \((1,1)\) the even sector has one input and nonzero transmission to
the old end.

For the second test, if the cut separates, the limiting \(S_0\) is positive diagonal at \(s>1\). The
product \(KS_0\) is similar to a real symmetric matrix with nonzero off-diagonal and is nonsingular
just above 1. For a nonseparating cut we place \emph{both} tips on a pant and shrink its remaining
cuff when \(Y\ne P_3\). On the pant \(S_0\) is the two-by-two principal block in \eqref{eq:18}.
The two eigenvalues of \(KS_0\) are \(K_+(S_{aa}+S_{ab}),K_-(S_{aa}-S_{ab})\). The first tends to
zero at \(1+\) because \(K_+\) has a quadratic zero, while the second has a nonzero limit. Both
are nonzero just above 1. This proves the test also for \(Y=P_3\).

For the third test we work on the upper critical line, where \(K\) is unitary and \(S_0\) is
contractive. A projective root of modulus one would give \(Tv=0\) by unitarity of the full scattering
matrix, contrary to the first test outside a discrete set of \(s\). Thus all roots lie strictly
outside the unit circle, possibly at infinity. The roots of the reflected problem with reversed
phase lie strictly inside. This argument applies where the first test holds on the full space.
In type \((1,1)\) we will use the absence of small positive eigenvalues.

The required nonvanishing conditions hold generically in the cut metric. At fixed negative energy
they are analytic rank or discriminant conditions on a connected space, and continuation in \(s\)
gives the critical-line test. We may therefore impose the conditions simultaneously.

Both the scalar positivity above and the Fourier calculations below follow from periodization. For
real \(s>1\) the sum of \(s\)-th powers of heights over parabolic cosets converges by comparison
with an integral. We use disjoint small balls about orbit representatives in a period strip of
bounded height and integrate \(y^s dA\) over the strip. Integration along a high horocycle gives
\(\sum_\gamma |c_\gamma|^{-2s}<\infty\) over nonperipheral parabolic double cosets,
where \(c_\gamma\) is the lower-left entry in the cusp charts. The positive labels
\(|c_\gamma|\) thus have finite multiplicities and no finite accumulation.

\subsection{Fourier responses}\label{sec:8.3}

At each tip \(L_m\) records the two traces at signed frequencies \(\pm k=\pm2\pi m\) at a common
large height \(Y_0\). For two tips the same symbol records all four traces. On a complete
component we write
\[
 \begin{aligned}
 A_m&=L_m G(s)L_m^*,\\
 T_m&=\text{old outgoing mean coefficients of }G(s)L_m^* ,
 \end{aligned}
\]
where \(G\) solves the outgoing equation with weak source and the Fourier pairing uses \(dx\).
The matrices are meromorphic by \S~\ref{sec:2} with a higher exterior cut. We normalize real sine
and cosine modes in \(L^2(dx)\). For each fixed \(m\), the following distinctions and nonvanishing
assertions hold as statements about meromorphic functions.

\begin{itemize}
\item For \(P_3\) with one tip the cosine and sine return eigenvalues are distinct. The cosine
gives a nonzero old mean, whereas the sine gives none. For \(P_3\) with two tips all four
return eigenvalues are distinct. The symmetric cosine gives a nonzero mean at the remaining
old end.
\item For the sphere \(Y\) with at least four ends and one tip, the two return eigenvalues are
generically distinct and disjoint from those of the one-tip \(P_3\). The old output matrix
is nonzero.
\end{itemize}

To prove these assertions we compute the Fourier coefficients of the outgoing Green function. At
zero length the regular solution of \eqref{eq:5} is \(p_s\). We denote by \(d_k(y)\) the decaying
solution with lower-power coefficient 1, so that \(d_0=y^{1-s}\). For real \(s>1\) away from
exceptional powers, the cylinder Green function is \(p_s(k,\min(y,Y_0))d_k(\max(y,Y_0))/(2s-1)\)
times the signed harmonic. Periodization gives the outgoing solution. High in a cusp a nonidentity
term has height at most \(1/(c_\gamma^2 y)\), so convergence and the tail condition follow from the
positive majorant. For signed output \(\eta\) and input \(\kappa\), subtract the periodic term
\(g_k=p_s(k,Y_0)d_k(Y_0)/(2s-1)\) when \(\eta=\kappa\), \(k=|\kappa|\), on the same tip. With
\(J(s)=\sqrt\pi\Gamma(s-1/2)/\Gamma(s)\), the remaining cut trace, including zero frequencies, is
\begin{equation}
 \begin{gathered}
 \frac{J(s)d_{|\eta|}(Y_0)d_{|\kappa|}(Y_0)}{2s-1}
 \sum_{\gamma}|c_\gamma|^{-2s} e^{i\phi_\gamma}\Psi_s(-\kappa\eta/c_\gamma^2),\\
 \phi_\gamma=(\kappa a_\gamma+\eta d_\gamma)/c_\gamma,\qquad
 \Psi_s(z)=\sum_{j\ge0}\frac{z^j}{j!(2s)_j}.
 \end{gathered}
 \tag{19}\label{eq:19}
\end{equation}
Here \(\gamma=\left(\begin{smallmatrix}a_\gamma&b_\gamma\\ c_\gamma&d_\gamma\end{smallmatrix}\right)\)
runs over nonperipheral double cosets from the output chart to the input chart. For distinct tips the
periodic term is absent. For an old mean coefficient set \(\eta=0\) and divide the trace by
\(d_0(Y_0)\).

Unfold the right translations and put \(u=x+d_\gamma/c_\gamma,\ \Delta=c_\gamma^{-2}\). Removing the
label and the constant input phase leaves
\[
 \begin{aligned}
 &\frac{y^s}{(u^2+y^2)^s} e^{-i\kappa\Delta u/(u^2+y^2)}
  \sum_{j\ge0}\frac{(\kappa\Delta y/(2(u^2+y^2)))^{2j}}{j!(s+1/2)_j}\\
 &\hspace{3em}=\sum_{j\ge0}\frac{(i\kappa\Delta)^j}{j!(2s)_j}
      \partial_u^j\frac{y^s}{(u^2+y^2)^s}.
 \end{aligned}
\]
The first expression follows from \eqref{eq:5}. To obtain the equality we average
\(\exp[-i\kappa\Delta(u+iyt)/(u^2+y^2)]\) against normalized \((1-t^2)^{s-1}dt\) on \([-1,1]\).
The even moments are \((1/2)_j/(s+1/2)_j\), and the mixed moments of \((1+t)/2,(1-t)/2\) are
\((s)_a(s)_b/(2s)_{a+b}\). The latter expansion is the differentiated product \((u-iy)^{-s}(u+iy)^{-s}\).
Integration by parts against \(e^{-i\eta u}\) yields \eqref{eq:19}, since the base transform is
\(J(s)d_{|\eta|}(y)\) by the radial equation, decay, and scaling at zero. Absolute majorants follow
from the factorial denominators, the bounded inverse labels and the convergent label sum. For fixed
frequencies the tail after the shortest label is exponentially smaller as \(s\to+\infty\), while
\(\Psi_s(z)=1+z/(2s)+O(s^{-2})\) uniformly on bounded sets.

In width-one coordinates on \(P_3\) the two parabolics are \(U:z\mapsto z+1\) and
\(V=\left(\begin{smallmatrix}1&0\\-4&1\end{smallmatrix}\right)\). At infinity the shortest
returning classes have label 4 and are \(V^{\pm1}\). Indeed the diagonal entries in word lifts
are \(1\bmod4\), and for \(|c_\gamma|=4\) translations reduce them to either both 1 or both \(-1\).
The determinant determines the remaining entry. The scaling for transmission to zero is
\(\left(\begin{smallmatrix}0&-1/2\\2&0\end{smallmatrix}\right)\). The label is \(2|d|\). For \(|d|=1\)
right powers of \(V\) and left powers of \(U\) reduce the representative to the identity before
scaling. Thus the shortest transmission is unique and has zero phase. Reflection \(x\mapsto-x\)
acts at both ends, and the scaling interchanges them by an involution.

After removal of \(g_k\) and the common factor, the shortest returns to the same tip have cosine
and sine coefficients
\[
                2\big(\cos(k/2)\Psi_s(-k^2/16)\ \pm\ \Psi_s(k^2/16)\big).
\]
These coefficients are distinct, and both are nonzero at leading order or at order \(1/s\). The
corresponding coefficients between the two tips are \(\Psi_s(-k^2/4)\pm\Psi_s(k^2/4)\). They are
asymptotic to 2 and to a nonzero multiple of \(1/s\), respectively. Since the label 2 precedes
4, the two exchange signs combined with the two reflection signs give four distinct eigenvalues.
Reflection and exchange applied to the unique shortest transmission give the assertions about the
old means, including that for the symmetric cosine with two tips.

On \(Y\) we place the tip and one other end on a pant whose third cuff has small length \(l>0\).
Its subgroup has generators \(U,V\) with 4 replaced by \(C_l=2+2\cosh(l/2)>4\), as follows from
the trace of their product. For small \(l\) the only shortest returns are the continuations
of \(V^{\pm1}\).

The following compactness argument justifies this assertion and will also be used for bounded
labels below. Sending the first of two lifted height-\(Y_0\) horocycles to infinity shows that
their common perpendicular has length \(2\log(|c_\gamma|Y_0)\). A bounded label thus gives an arc of
bounded length from the fixed cut. Such an arc can neither cross a collar of diverging width nor
penetrate arbitrarily far into an end. With endpoint lifts fixed modulo the period, it stays in a
uniformly compact part of the converging component. Only finitely many relative homotopy classes
occur. Indeed, we cover this compact part by finitely many small convex balls of uniform radius
and subdivide each arc into pieces shorter than a Lebesgue number. The labels of these finitely
many classes converge, so the claim follows from the strict gap on \(P_3\).

In \eqref{eq:19} the two off-diagonal shortest coefficients on \(Y\) are both \(2\Psi_s(k^2/C_l^2)\).
The two diagonal entries in the signed basis are equal by inversion of the returning classes.
Thus the eigenvalues are distinct. After normalization their differences from \(g_k\) are
\(O(C_l^{-2s})\), too small to equal either difference on the pant, of size at least \(c4^{-2s}/s\)
for large real \(s\). Convergence to the pant at a fixed \(s>1\) shows that the old output
does not vanish identically. Analyticity in the marked metric gives the assertions for generic
\(Y\), simultaneously for countably many \(m\). We may take the cut heights from an increasing
sequence of integers.

The assertions remain valid as joint meromorphic nonidentities in the presence of interactions
\(-t_j L_j^*L_j\) at other frequencies, since these can be set to zero. Adding the interaction
at \(m\) replaces the responses by
\begin{equation}
              (I-t_m A_m)^{-1}A_m,\qquad T_m(I-t_m A_m)^{-1},
 \tag{20}\label{eq:20}
\end{equation}
as follows by solving for the trace of the source.

\section{Fixed spectral parameters and splitting on a pair of pants}\label{sec:9}

\subsection{Exceptional exponents for the slope coordinates}\label{sec:9.1}

We first show that \(P(1/2)\) is generically invertible in every signature. As a cuff shrinks, the
divided row \eqref{eq:8} normalized by \(L\) tends to \(V=0\), precisely the outgoing threshold condition
on the cut components. The nonconstant mode estimates give convergence of the core reduction. Starting
from \S~\ref{sec:8.1}, repeated pinching thus gives an invertible example by induction on \(3g-3+n\).

At a fixed spectral parameter one invertible example suffices on a connected marked space. Indeed,
singularity on an open set would propagate by analytic uniqueness of the local determinants.
Otherwise \eqref{eq:3b} applies in each chart.

At \(s=0\) we prove a stronger assertion by allowing any nonempty set of active cusps. At an active cusp
the mean is a multiple of \(y\), and at every other cusp it is constant. With one active cusp, integration
of the harmonic equation forces the slope there to vanish. A harmonic function with constant means and
decaying nonconstant modes at all ends is constant by integration by parts, and hence zero here. On
\(P_3\) with two active cusps the slopes are opposite. The symmetric part under their exchange is zero
by the same argument. The antisymmetric part has zero mean at the third cusp and hence solves the full
\(P(0)\) equation, already excluded in \S~\ref{sec:8.1}. Three active cusps were treated there as well.

At a nonseparating pinch the limiting tips are inactive. For a sphere with at least two active cusps
we cut off a pant so that each side has an active cusp. In either degeneration the mean in the collar
is linear in \(y\) by \eqref{eq:5}. The outward derivatives at the two cuts are opposite, with
magnitude given by the absolute difference of the values divided by \(\pi/\ell-2y_c\). Both tend to
zero for bounded data. The limiting problem on each component thus has the new ends inactive. By
induction it is invertible for suitable cut metrics, and invertibility persists on opening the cuff.

For fixed real \(s<0\), invertibility of \(P(s)\) follows from that of \(\Phi(1-s)\) by \eqref{eq:1}.
We shrink all cuffs of a pants decomposition. In positive complexity each pant meeting the old ends
contains one or two of them. At \(1-s>1\) the old scattering blocks converge to the principal blocks
of \eqref{eq:18} by \S~\ref{sec:8.2}. These are invertible, which proves the claim separately for
each negative real parameter, in particular for each negative half-integer. On \(P_3\) the result
follows directly from \eqref{eq:18}.

\subsection{A finite set of trace parameters on a pant}\label{sec:9.2}

We next study a root \(s_0\notin\tfrac12\mathbb Z\) of the outgoing problem on \(P_3\) with one
or two distinguished tips. At \(q=0\) the slope changes of \S~\ref{sec:7} are precisely the trace
interactions \(-t_m L_m^*L_m\) at the cut with the decaying nonconstant exteriors reattached. They
act identically at the tips. We claim that no root at \(s_0\) survives \emph{all} small changes
and that finitely many such parameters suffice to give generic simplicity of the single-pant roots
near \(s_0\). Both assertions allow complex \(s_0\).

We record the trace argument for both boundary conditions used below.

\begin{lemma}[Finite trace separation]\label{lem:trace}
Fix a nonzero energy and sufficiently high cuts on components each meeting a tip. The nonconstant tip
traces separate the complete outgoing kernel and, separately, the eigenspace with zero mean trace at
every cut and mean-free exteriors. A finite initial segment suffices and remains injective on nearby
kernels for small interactions.
\end{lemma}

\begin{proof}
If all traces vanish, exterior Dirichlet coercivity kills the nonconstant tails. For a complete
solution only the mean remains near the tip. In the truncated problem the matching normal derivatives
also vanish in nonconstant modes, so uniqueness for each Fourier equation leaves only a mean just
inside the core. Its lifted interior is connected since the core surjects on the fundamental group. On
this lift, or on the whole plane in the complete case, the translation derivative vanishes by analytic
continuation. Automorphy gives a conjugate translation field with different fixed point. Moving the two
points to infinity and zero gives the two unipotent generators of \(\mathrm{PSL}_2(\mathbb R)\). Their
Lie algebra spans the tangent space at every point, so the function is constant and hence zero. Finite
dimensionality gives a finite segment, and compactness of normalized kernel coordinates in a local
reduction gives persistence of injectivity.
\end{proof}

In each reflection sector, with the exchange sign also fixed for two tips, each \(L_m\) takes values
in the complexification of a real line. Omitting conjugation on the test vector gives symmetric
bilinear forms even for complex \(s,t\). If a sector at \(s_0\) were singular for all \(t\),
elimination would give a holomorphic kernel frame on an open set of minimal nullity. Differentiating
the kernel equation in \(t_m\) and pairing with the same kernel vector without conjugation gives
\((L_m u)^t L_m u=0\). On this line the identity forces \(L_m u=0\) for every selected \(m\),
contradicting injectivity. There are only finitely many sectors, which proves the first assertion.

If simplicity fails persistently, Lemma~\ref{lem:factors} gives a squared irreducible factor. It must
move by the fixed-value argument. Off the branching locus some local root \(s(t)\) has a nonzero
derivative in some \(t_m\), since otherwise all branches would be constant. Its graph thus projects
onto an open set of \((s,\widehat t)\), where \(\widehat t\) omits \(t_m\).

The background outgoing operator with \(t_m\) omitted is generically invertible in \((s,\widehat t)\), as
we see by setting \(\widehat t=0\). On this set the determinant as a function of \(t_m\) is, up to a unit,
\[
                            \det(I-t_m A_m(s,\widehat t)).
\]
Its finite roots are generically simple by \S~\ref{sec:8.3}. Since the graph projects onto an open
set, it cannot lie over the meromorphic exceptional set. This contradicts divisibility by a square and
proves simplicity, including the cases of a defective pole and a kernel of dimension greater than one.

\subsection{Fixed outgoing values in the full space}\label{sec:9.3}

Suppose a fixed \(s_0\notin\tfrac12\mathbb Z\) were singular for every metric. We may assume \(\Re
s_0\le1\). By Lemma~\ref{lem:phase} the determinant vanishes at every phase on every pinching ray.

In particular the all-outgoing cut determinant vanishes at \(s_0\) under independent slope changes by
Lemma~\ref{lem:paired}. We argue by induction on complexity. For a connected cut of positive complexity,
induction gives a metric avoiding \(s_0\). For a pant we use \S~\ref{sec:9.2}. In the separating case
the second component either avoids \(s_0\) at zero interaction or is another pant. A common small \(t\)
works for both components since neither determinant vanishes identically. This is a contradiction.

Together with \S~\ref{sec:9.1} and \S~\ref{sec:2} this proves assertion~\ref{item:fixed} of
\S~\ref{sec:1}. For any prescribed finite or countable list of forbidden values we can therefore
choose generic rays along which no listed value occurs on an interval. Indeed, this follows by
Fubini in the cut metric, gluing fraction and length. For each fixed value, one-variable analytic
uniqueness then gives locally isolated occurrences on the ray.

\section{The entire cuspidal spectrum}\label{sec:10}

We first prove generic absence of cusp forms in genus zero and in the even sector of type \((1,1)\).
When the limiting surface has two components, we use transmission from a tip of one component to
an old cusp of the other. In the scalar problem one passage through the collar suffices to detect
the receiving mean, since no peripheral fixed vector is missing.

\subsection{Real interactions at a moving root}\label{sec:10.1}

Along a ray satisfying the first test on the mean modes a persistent cusp branch has bounded energy
by \S~\ref{sec:4.2}. A fixed value on this branch could depend on the ray, so the exclusion of a
prescribed countable set does not settle this case.

Fubini and \S~\ref{sec:9.1} exclude persistence at threshold on almost every ray, and energy zero has
no cusp state. At a value fixed only on our ray, take \(1/2<s<1\) or \(s=1/2+ik,\ k>0\).
Lemma~\ref{lem:phase} applied to each minor permits \(c=0\). Lemma~\ref{lem:paired} then permits
arbitrary small changes of finitely many slopes at zero length, still at this value.

The old data vanish and the only allowed tip means are outgoing. We take all changed slopes to have
strictly negative imaginary parts. Taking the imaginary part in Green's identity gives the sum
of the tip mean fluxes and the squared trace norms weighted by these imaginary parts. The fluxes
vanish for real \(s\) and are nonpositive for \(s=1/2+ik,\ k>0\), since the exponent is \(1-s\).
Hence every changed trace vanishes and the state solves the unperturbed limiting problem. Changing an
injective initial segment from Lemma~\ref{lem:trace} gives a contradiction, also for the nullity-two
test below.

For a moving energy take \(s\) continuously on \([1/2,1]\) or the upper critical half-line.
Away from isolated threshold encounters this gives analytic local parameters. By \S~\ref{sec:6}
the bounded connected cluster set is contained in the discrete limiting resultant zeros,
hence is a singleton \(s_0\). The zero-data conclusion gives a cusp state on the cut surface.
Thus \(s_0\ne1\) by
constancy and the tip conditions. We choose cut components without threshold kernels by \S~\ref{sec:9.1}
and \S~\ref{sec:8.1}. In particular \(s_0\notin\tfrac12\mathbb Z\). Lemma~\ref{lem:paired} applied
to \eqref{eq:15} gives a zero-data solution near \(s_0\) for all small \(t,q\).

To exploit this freedom at \(q=0\), we impose \emph{zero mean trace} at all cuts and retain the
mean-free exteriors. The self-adjoint problem with compact resolvent is now defined by the form
\begin{equation}
                          Q-\sum_{j\le M}t_j L_j^* L_j
 \tag{21}\label{eq:21}
\end{equation}
for real \(t_j\). The strip trace inequality makes the trace terms infinitesimally bounded. It
remains to test vanishing of the mean fluxes.

Choose \(M\) by Lemma~\ref{lem:trace} for the \emph{whole} truncated eigenspace, including all
components, and shrink the isolating neighborhood to retain injectivity.

Outside a proper analytic set the number of distinct eigenvalues in this cluster is locally maximal,
and the groups have analytic projections and constant multiplicities. Indeed, by Vandermonde
factorization the rank of the Hankel matrix \((\operatorname{tr}T^{a+b})_{0\le a,b<d}\) counts
the distinct real eigenvalues. Differentiation on a group gives
\begin{equation}
             \langle L_m u,L_m v\rangle
                    =-\partial_{t_m}\lambda\,\langle u,v\rangle.
 \tag{22}\label{eq:22}
\end{equation}
Thus at the first active index \(m\le M\) the trace is injective on the group and \((\lambda,\widehat t)\)
are local coordinates. We can exclude \(t_m=0\) and the exceptional sets of \S~\ref{sec:8.3},
including singularities of the background with \(t_m\) omitted. Indeed, the corresponding tests
are joint meromorphic nonidentities in \((s,\widehat t)\) and remain nontrivial in the open real
coordinates by successive one-variable uniqueness. Countably many local charts suffice. Only
\emph{after} this choice do we impose the zero mean flux conditions.

For a zero-data solution in that group, on any component where \(x=L_m u\ne0\) we can remove the
interaction at \(m\) to obtain
\begin{equation}
               u=t_m G L_m^*x,\qquad x=t_m A_m x,\qquad T_m x=0 .
 \tag{23}\label{eq:23}
\end{equation}
On a pant with one tip only a sine trace is possible. By \eqref{eq:23} the whole state is reflection-odd,
since the cosine gives a nonzero old mean and the two returns are distinct. In the two-tip even
sector only the symmetric sine is possible. For \(P_3\sqcup Y\) with \(Y\ne P_3\) the disjoint return
spectra allow a state on only one component at this root. Its trace space is a line by simplicity
of the return spectrum. On the other component the full outgoing problem with the \(m\)-interaction
is invertible by \eqref{eq:20}, and the output matrix at \(m\) is nonzero. For two identical pants,
\eqref{eq:20} and distinctness give an invertible receiving problem in the reflection-even sector
on either pant, with nonzero cosine response. The same holds in the two-tip exchange-even sector.

\subsection{The crossing calculation}\label{sec:10.2}

\paragraph{The first active magnitude.}
Here and in \S~\ref{sec:11.1}, let \(m\) be the first nonzero trace index on the kernel. The change of
the pencil on the kernel is \(O(q^m)\) by \eqref{eq:10} since all lower traces vanish there. At order
\(m\) only \(d_m R_\theta L_m u\) enters as a boundary source. Indeed the diagonal change starts at
\(2m\), higher modes cost \(O(q^{m+1})\) by the common disk, and a correction \(O(q^m)\) in the trace
multiplied by any change costs \(O(q^{m+1})\). Invertible elimination preserves the order bound by
applying the complementary inverse to the residual.

Fix \(t\) as above. For normalized solutions with \(q\to0,\ s\to s_1\), pass to a nonzero limit \(u_0\)
in retained coordinates. If \(E\) is the zero-data kernel at \(s_1,q=0\), then
\begin{equation}
                      s-s_1=O(q^m),\qquad u=u_E+O(q^m),\quad u_E\in E .
 \tag{24}\label{eq:24}
\end{equation}
All order estimates here use the modulus. For the reduced rectangular matrix \(\mathcal M\), its
restriction to a complement of \(E\) together with \(\mathcal M_s E\) is injective on the direct
sum. Otherwise the eliminated equations would lift a relation to a first-order correction for
\eqref{eq:21} with right side \((1-2s_1)M u_e\) for \(0\ne e\in E\). Pairing with \(u_e\) contradicts
self-adjointness. The lifted derivative includes all decaying tails and hence the full mass.

All lower traces vanish on \(E\) by \eqref{eq:22}. The preceding order bound and Taylor expansion thus
bound \(\|u-u_E\|+|s-s_1|\|u_E\|\) by \(C|q|^m\|u_E\|\) plus a term of smaller order than the left
side. This proves \eqref{eq:24}, also for core traces. On an invertible receiving component subtract
the weak equations and apply the \(q=0\) outgoing inverse at \(s\). After division by \(q^m\) only the
stated boundary source from the sending side survives.

The resulting output must vanish. For transmission from \(P_3\), the two signed amplitudes of the sine
are nonzero. The receiving output on \(Y\) is a nonzero matrix, so interchange and multiplication
by opposite phases give at least one nonzero Laurent polynomial in \(e^{ik\theta}\). For transmission
from \(Y\) to \(P_3\), the cosine observation has nonzero coefficients on \emph{both} signed modes.
At least one entry of the fixed sending line is nonzero, so again we obtain a nonzero Laurent
polynomial. In either direction only finitely many twists per period are possible.

When the two pants are identical the limiting state on each is odd under reflection. On the side
opposite a nonzero sending component we project the receiving equation onto the even sector.
The diagonal multiplier preserves reflection and the inverse in this sector is regular. The
leading even source is the cosine component of a reflected sine, with coefficient proportional
to \(\sin(k\theta)\). Its old output is nonzero except at the zeros of this sine. No spectral
derivative of the odd state appears in this equation. The same projection works in the symmetric
two-tip sector, since the amplitudes agree, interchange acts by \(x\mapsto\theta-x\) on the common
function and the symmetric cosine reaches the old mean.

It remains to choose a single twist \(\theta\) for all possible limiting cusp roots. These are
countable by compact truncation. For each we fix an isolating disk, a sufficiently high cut and
a finite initial segment of traces. At \(q=0\) the tests are independent of \(\theta\). For each
disk we take a sequence of admissible real vectors \(t\) tending to zero. The exceptional twists at
every nearby zero-data root for these vectors form a countable union of finite sets modulo periods.

Outside this union, a persistence identity from \S~\ref{sec:7} would hold in one disk, possibly smaller,
for all sufficiently small interactions. Some vector of the chosen sequence lies within that radius.
Convergence of normalized solutions as \(q\to0\) would contradict the crossing calculation at one of its
finitely many roots. A smaller disk still lies inside the chosen isolating contour. By \S~\ref{sec:4.1}
this proves the generic absence on spheres and in the even torus sector. Fubini allows us to impose
the fixed-value exclusions of \S~\ref{sec:9} at the same time when choosing the cut data and twist.

\subsection{Handles and the odd torus spectrum}\label{sec:10.3}

For \(g>0\) outside type \((1,1)\), the nonseparating cut has a connected limit of positive dimension. The
new type still satisfies \(2g+n\ge4\). Starting with the sphere result, we restore one handle at a time.
At each step choose a cusp-free cut metric satisfying the first mean test and a ray
with the fixed-parameter exclusions. Section~\ref{sec:10.1} excludes a persistent
value fixed only on that ray by the negative imaginary slopes. A moving branch is
bounded by \S~\ref{sec:4.2} and gives a nonzero zero-data state on the limit by
\S~\ref{sec:6.3}. This proves generic absence in the remaining types.

On the once-punctured torus, negation on the filled conformal torus with the puncture as origin preserves
the complete metric by uniformization. In the one-pant description this is the orientation-preserving
involution exchanging the equal cuffs, with origins chosen so that their circle coordinates correspond.
It descends through the gluing \(x\mapsto\theta-x\) because this identification squares to the
identity. Indeed, the descended involution is nontrivial and fixes the filled puncture, so its linear
part in complex torus coordinates is \(-1\). On the old cusp it acts by translation through half
a period, since the identity translation would fix a neighborhood. The odd subspace has zero means
and compact resolvent. Antisymmetrizing functions supported in a disk shows that it is infinite
dimensional. It therefore has infinitely many distinct embedded eigenvalues by \S~\ref{sec:8.1}.

A persistent multiple odd eigenvalue would remain bounded on the pinching ray by \S~\ref{sec:4.2}.
The difficulty is to retain its multiplicity when eliminating the mean. After physical matching
the odd interchange sector has \emph{one} mean amplitude on the pair of tips, even at a zero of a
particular cut value, since the waist condition leaves one solution line. Thus dimension at least two
gives a nonzero odd state with both tip data zero, but this argument alone may lose one dimension.

We therefore apply the rectangular test of \S~\ref{sec:6} to \emph{nullity at least two in the odd
sector}, using minors of size one less than the number of columns. At regular \(s>1\) the free incoming
problem has only one tip input in this sector and parity forbids an old mean. The nullity is at most
one for every phase, which gives the nontrivial test required in \S~\ref{sec:6}. At a moving root
the sign of the flux forces the means to vanish on the \emph{entire} matching kernel at the chosen
phase. Thus the zero-data problem has nullity at least two, and Lemma~\ref{lem:paired} transfers this
nullity to all small \(t\) at \(q=0\). As before the limiting root is neither 1 nor the threshold.

By \eqref{eq:22} the first active trace is injective on the whole group. But \eqref{eq:23} puts its
image in a \emph{simple} return eigenspace in the antisymmetric two-tip sector by \S~\ref{sec:8.3},
a contradiction. For a fixed value on the ray the argument of \S~\ref{sec:10.1} applies to the
smaller minors. The odd spectrum is therefore generically simple, although radiation of the odd
states vanishes to every order.

Finally, in every other one-cusp signature absence of cusp states makes the mean map on each small
eigenspace injective into a single line. This proves the assertion for the full one-cusp point spectrum.

\section{Open sets of simplicity in arbitrary finite windows}\label{sec:11}

\subsection{Two copies of a pant}\label{sec:11.1}

Cutting \(S_{0,4}\) presents a special difficulty. At \(q=0\) the two outgoing problems on the
pants are identical for every common \(t\), so the product determinant has a squared factor even
when each copy has only simple roots. For a generic fixed twist, transmission in \eqref{eq:10}
splits the two copies.

We work in a disk about a pant root \(s_0\notin\tfrac12\mathbb Z\) with the parameters and cuts
of \S~\ref{sec:9.2}. There are arbitrarily small \(t\) giving simple roots on \emph{one} copy.
Since reflection commutes with the interaction problem, each root has definite reflection parity.
By finite trace injectivity its kernel has a first nonzero trace at some \(m\le M\). We identify
the two copies by an orientation-preserving isometry respecting the seam origins. The coupled
problem at zero length with independent \(q\) commutes with exchange. In the two exchange sectors
it reduces to a single pant with opposite signs of the off-diagonal transmission.

In real harmonic bases the pencil defines a symmetric bilinear form. For a kernel generator \(u\)
at \(s_*\) we set \(a=u^{\mathsf{T}}(\partial_s\mathcal P_t)(s_*)u\), where \(\mathcal P_t\)
is the single-pant outgoing pencil with interactions \(t\) fixed. When the exterior variables
have been eliminated, this expression includes the derivatives of the exterior terms. Simplicity
and symmetry make the pairing nonzero. The transmission slope is symmetric in these bases since
interchange and reflection are real orthogonal involutions.

At \(s_*\) the normalized complementary equation gives two analytic roots
\begin{equation}
 s_\pm(q)=s_*\ \pm\
     q^m\,d_m(s_*,t_m)\,
       \frac{(L_m u)^t\,\mathcal J_\theta L_m u}{a}
           +O(q^{m+1}),
 \tag{25}\label{eq:25}
\end{equation}
up to exchange of the signs, where \(\mathcal J_\theta f(x)=f(\theta-x)\) on the one-tip pair
of modes. The first active magnitude estimate of \S~\ref{sec:10.2} and invertibility of the simple-root
linearization bound both the displacement and the normalized correction by \(O(q^m)\). Pairing at
degree \(m\) kills the correction, leaving the two opposite transmission terms in \eqref{eq:25}.

The trace is a nonzero complex multiple \(b\) of a real normalized cosine or sine, so the numerator
is \(b^2\cos(k\theta)\) or its negative. Outside the countable set of zeros of these cosines,
all the simple pant roots in the disk therefore split for sufficiently small nonzero \(q\). This
contradicts a discriminant identity holding for all \(t,q\).

\subsection{Induction for compact spectral sets}\label{sec:11.2}

Let \(K\Subset K^+\) be closed spectral rectangles invariant under \(s\mapsto1-s\), with \([0,1]\) in
the interior of \(K\). We always cut as in \S~\ref{sec:8}. Call the following data admissible for
\(K^+\).
\begin{itemize}
\item If \(Y\) has positive complexity, its outgoing roots are simple on \(K^+\) and it has no
reflected pair on \([0,1]\). On such \(Y\) exclude \(0,1/2\), all negative elements of
\(\tfrac12\mathbb Z\), and all pant roots and their reflections except 1. Impose the applicable mean
and Fourier tests of \S~\ref{sec:8} on the cut data. No pant simplicity is assumed.
\item Avoid the exact cosine zeros in \S~\ref{sec:11.1} and choose a ray on which no member of
\(\tfrac12\mathbb Z\setminus\{1\}\) occurs on an interval. This last condition holds for almost every
cut metric and then almost every twist by \S~\ref{sec:9.3}.
\end{itemize}

\begin{lemma}[Short lengths in nested rectangles]\label{lem:rect}
For each such pair and admissible data there is a length bound below which neither multiple outgoing
roots in \(K\) nor common real reflected roots in \([1/2,1]\) occur on an interval. The exceptional
lengths for either defect below this bound form at most a countable set.
\end{lemma}

\begin{proof}
First exclude intervals in an intermediate rectangle \(K\Subset K'\Subset K^+\). If intervals of
multiple roots accumulate at zero, finitely many limiting disks in \(K^+\) suffice by compactness and
isolation of the limiting resultant zeros. Section~\ref{sec:6.3} gives finitely many branches on a
common short interval. One carries the defect to zero length. A constant exceptional exponent is
excluded by the choice of ray and simplicity at 1. For every other branch, even a constant negative
real value depending on this ray, Lemma~\ref{lem:phase} applied to \(F,F_s\) gives a multiple root in
the all-outgoing cut problem along lengths tending to zero. Use the regular outgoing line there, never
a zero from clearing a pole. By the circle count its limit must be multiple.

\begin{itemize}
\item A root supplied solely by a positive-complexity \(Y\) is simple by admissibility.
In a disconnected limit with such \(Y\), the pant and \(Y\) can coincide only at 1.
\item At 0 and at threshold all components are invertible. At negative elements of \(\tfrac12\mathbb Z\) this
follows from admissibility and \eqref{eq:18}. At \(s_0=1\) the only possible limiting
multiplicity comes from the two constants on a disconnected cut. The all-outgoing problem with
\(c=0\) at the actual short length has exactly these two independent constant solutions at \(s=1\).
Indeed, the tip line for the mean is \(p_0=1\) and all nonconstant traces vanish. The limiting
circle count is two, leaving no other nearby root. The constant root of the original connected
surface is simple, which excludes this case.
\item At any remaining multiple limit involving a pant, the discriminant identity of Lemma~\ref{lem:paired}
applies. If only one pant contributes, \S~\ref{sec:9.2} gives arbitrarily small \(t\) for which
its nearby roots are simple at \(q=0\), while any noncontributing component stays invertible on
the smaller disk. This also covers the connected pant in type \((1,1)\). For two identical pants,
\S~\ref{sec:11.1} contradicts the conclusion of \S~\ref{sec:7}.
\end{itemize}

For an interval of real common roots use the third test of \S~\ref{sec:6.2} off the torus. The same
confinement and Lemma~\ref{lem:phase} on the two determinants with reversed phases give simultaneous
outgoing cut roots at \(s,1-s\) along one sequence. A fixed endpoint would require persistence at 0 or
\(1/2\). At a limiting endpoint one cut parameter is \(0\) or \(1/2\), both regular. An interior
coincidence is excluded on \(Y\) by hypothesis, on \(P_3\) by \S~\ref{sec:8.1}, and between components
by the countable exclusions. On the torus the endpoints are treated as above and \S~\ref{sec:8.1}
excludes any interior physical root.

A discriminant identity near a multiple root in \(K\) would give an interval in \(K'\), even at the
boundary of \(K\). Thus only isolated zeros in countably many charts remain. A reflected resultant
could vanish identically through a nonreal branch. By Lemma~\ref{lem:factors}, off locally isolated
crossings the distinct common roots on a real interval are analytic. Each is real identically or only
at isolated lengths. An interior real value of an identically real branch would give a forbidden
interval, and the fixed endpoints occur at most countably often by the choice of ray.
\end{proof}

Apply the lemma inductively to one rectangle at a time. If \(Y\) has positive complexity, its required
open set for the larger rectangle comes from induction, with all previously chosen cuffs arbitrarily
short. The additional generic conditions hold together there by \S\S~\ref{sec:8}--\ref{sec:9} and
Fubini. For one or two pants the direct arguments start the induction. Choose the last cuff arbitrarily
short outside the countable exceptional set. The circle tests and compactness of the closed rectangle
and interval give a nonempty open set with both properties.

\subsection{Horizontal windows}\label{sec:11.3}

To pass from a rectangle to a horizontal window we need a strip containing all the outgoing
roots uniformly throughout a pinching family. Bonthonneau~\cite{BonStrip,BonCount}
gives strip and counting results for a fixed surface. We will also need a count
for complex lengths in \S~\ref{sec:13.1} and lower bounds on selected segments
in \S~\ref{sec:13.2}.

The uniformity required for assertion~\ref{item:windows} comes from the leading terms
of the scattering determinant. In width-one coordinates, unfolding in the half-plane
\(\Re w>1\) gives
\[
                   \Phi_{ij}(w)=J(w)\sum_{\gamma:i\to j}|c_\gamma|^{-2w}.
\]
We claim that there are \(B>1\) and a neighborhood of the fully pinched pants limit, with
all cuffs sufficiently short, in which the determinant has no zeros for \(\Re w\ge B\) at
\emph{any} height.

On a pant with two old cusps the shortest cross labels are 2 and the shortest self
labels are 4. On a pant with one old cusp the shortest self label is 4, of multiplicity
two. Labels of arcs between different pants tend to infinity. By the bounded-label
argument of \S~\ref{sec:8.3} only finitely many terms in the determinant have product
of labels near the minimum \(b_*\). At the limit all minimizing terms come from one
permutation. It transposes the two old cusps on each pant with two such cusps and fixes
each singleton. For a transposed pair the minimizing cross class in each direction
is unique.

At a singleton the two minimizing classes are inverses by \S~\ref{sec:8.3}. They remain
inverse double cosets when the cuffs open. Indeed, the same two inverse words in the pant
subgroup represent them, and the bounded-arc argument excludes additional short classes. They
are distinct since the surface group is torsion free and an element reversing the directed
perpendicular modulo the cusp stabilizer would interchange its ideal endpoints. The crucial
equality is \(|c_{\gamma^{-1}}|=|c_\gamma|\) for every self-return. Thus the leading products
remain exactly equal and have a common sign. The gap to all other products is uniform for
short cuffs, since the disjoint fixed horocycles give a common positive lower bound for the
individual labels.

The sum of absolute weights at a fixed real \(w_0>1\) is uniformly bounded by convergence
of the old entries in \S~\ref{sec:8.2} and positivity. After division by the modulus
of a shortest weight, the sum of the remaining terms outside the leading group is
\(O(\rho^{2(\Re w-w_0)})\) for some \(\rho<1\). With \(b_0\) the current leading
product, \(N_0\) the number of leading terms and \(\varepsilon\) their permutation sign,
we obtain
\[
 \det\Phi(w)=J(w)^n b_0^{-2w}
       \left(\varepsilon N_0+O\big(\rho^{2(\Re w-w_0)}\big)\right).
\]
Indeed, for every other product \(b\) we have \(b_0/b\le\rho\). Factoring \((b_0/b)^{2w_0}\)
out of its relative modulus gives the geometric bound above. Since all leading terms
have the same phase and the gamma factor is nonzero, this proves the claim. For the
unmarked arc counts the argument is uniform in the gluing fractions modulo a turn.
It applies to the original old ends regardless of how many cut ends become tips at
intermediate stages.

By \eqref{eq:1} there are no outgoing roots in the reflected left region, and positivity excludes
them on the right. Thus uniformly
\[
           m_X(s)>0\quad\Longrightarrow\quad 1-B<\Re s\le1 .
\]
The same \(B\) works at every height for all sufficiently short cuffs of this decomposition.
Applying \S~\ref{sec:11.2} to the intervening rectangle with the cuffs sufficiently short
proves assertion~\ref{item:windows}. By taking the other cuffs sufficiently short first, we
also obtain an open family of cut metrics for which the same permutation dominates as the final
cuff alone tends to zero.

\section{Global consequences and reduction to escape}\label{sec:12}

We use a single projection argument for two kinds of persistence. In full complexified metric
coordinates write \(\mathcal D_2\) for the reduced union of the irreducible factors of \(P(s)\)
occurring at least twice, and \(\mathcal D_{\rm com}\) for the reduced union of factors common to
\(P(s)\) and \(P(1-s)\). Here we factor their local determinants. Lemma~\ref{lem:factors} makes each
support a closed analytic set locally. The factors agree on overlaps since invertible elimination
changes determinants only by units. We keep a single small complex parameter ball about each real
center for all finite spectral parameters. Indeed the fixed-domain forms keep \(Q+M\) and \(P(2)\)
invertible there, so Fredholm reduction works at every \(s\).

\begin{lemma}[Projection of persistent factors]\label{lem:projection}
For either support the projection onto connected real marked space is empty or open, dense and conull.
In the empty case the corresponding coincidences occur only on a countable union of proper analytic
zero sets in local charts.
\end{lemma}

\begin{proof}
Write \(\mathcal D\) for the chosen support. Its projection is open by persistence of the roots of a
monic factor on a separating disk. The first pencil is regular at 2 for both tests. To allow escape to
infinity, put on a complex parameter ball
\[
 u(x)=\sup_{(x,s)\in\mathcal D}-\log|s-2|,\qquad \sup\varnothing=-\infty .
\]
This is locally bounded above. For each \(N\) a circle about 2 of radius \(>e^N\) avoiding the central
roots of both pencils reduces \(\max(u,-N)\) locally to the maximum of \(-N\) and \(-\log|s-2|\) over
finitely many monic root sets. It is continuous and
subharmonic on complex lines. In fact, on a line we pass to the squarefree part over one-variable
germs. On ordinary branches \(-\log|s(x)-2|\) is harmonic, and the isolated branch points are
removable by continuity. Thus \(u\) is upper semicontinuous and subharmonic on lines, possibly
identically minus infinity, by passage to the decreasing limit as \(N\to\infty\).

If the function equals \(-\infty\) on a real set of positive measure, it is locally identically
\(-\infty\). In one variable we may work in a half disk on whose diameter this set has positive
length. Harmonic measure has strictly positive density in the interior of the diameter. Comparison
with the harmonic extensions of the boundary values of the continuous truncations therefore forces
the limit to be \(-\infty\) at every interior point of the half disk. The submean inequality gives
the same conclusion throughout the disk. In several variables Fubini's theorem on a real box gives a
family of slices of positive measure, parallel to the first axis, to which this argument applies.
For each fixed complex first coordinate, induction in the remaining variables gives the assertion on
a polydisk. The identity with \(-\infty\) propagates from this open set to the whole ball along
complex lines.

Thus in a real ball either the projection is empty or its complement is null. Overlaps propagate the
alternative throughout marked space. In the empty case an identity of the local discriminant or
resultant would supply a factor by Lemma~\ref{lem:factors}. Apply \eqref{eq:3b} on countably many
charts.
\end{proof}

\subsection{Accidental real coincidences are generically absent}\label{sec:12.1}

Outside type \((1,1)\), almost surely every common root lies in \([0,1]\). Off the critical line one of
\(s,1-s\) is physical, and on it every nonthreshold root is cuspidal by \S~\ref{sec:2}, excluded
generically by \S~\ref{sec:10}. Thus the open set of \S~\ref{sec:11} contains a positive-measure set
with no common root, after excluding threshold by \S~\ref{sec:9.1}. Lemma~\ref{lem:projection} forces
the common projection to be empty and gives generic separation. On the torus odd embedded states do
give common roots off the interval. Here \S~\ref{sec:8.1} excludes interior small positive energies and
\S~\ref{sec:9} treats \(0,1/2\).

Consequently generic small eigenvalues away from the torus are purely residual, with pole and reflected
zero orders equal to the eigenspace dimension by \eqref{eq:1}. At 1 the generic pole is simple. The odd
embedded factors cancel and the scattering matrix is regular there. This proves separation
independently of small-level simplicity.

\subsection{Propagation of a multiple divisor without a height bound}\label{sec:12.2}

Call a point of \(\mathcal D_2\) a \emph{mark}. By Lemma~\ref{lem:projection}, generic simultaneous
simplicity is equivalent to emptiness of the full-parameter projection of \(\mathcal D_2\). A single
persistent square gives an open set of failures and hence the conull alternative, even though the
spectral disk may vary. In view of \S\S~\ref{sec:10} and \ref{sec:12.1}, at generic parameters any
repetitions must be small eigenvalues or left scattering poles without additional reflected
coincidences.

\subsection{Escape at a first failure}\label{sec:12.3}

If the marked projection is nonempty for some positive-dimensional type, we choose such a type with
\(3g-3+n\) minimal. Whenever the connected cut surface or the complementary component has positive
complexity, \emph{all} its outgoing roots are generically simple by minimality and
\S~\ref{sec:12.2}. We also have the reflected separation of \S~\ref{sec:12.1} and the fixed-value
exclusions relative to \(P_3\). At complexity one the direct arguments for pants apply. Take the
countable intersection of the admissible choices for nested integer rectangles. By minimality and
Fubini this includes almost every cut metric and then almost every twist. Lemma~\ref{lem:rect} applies
on each such ray to every rectangle, with a bound depending on the rectangle. For every compact \(K\)
there is therefore an \(\ell_K>0\) such that
\begin{equation}
             0<\ell<\ell_K\quad\Longrightarrow\quad
             (\ell,\theta,Y,s)\notin\mathcal D_2\quad(s\in K).
 \tag{26}\label{eq:26}
\end{equation}
A marked point in a closed rectangle would give an interval of repeated values in a slightly larger
rectangle. Yet on almost every such ray the fiber is nonempty at almost every length, by Fubini's
theorem and \S~\ref{sec:12.2}. On the nonempty open family where the other cuffs are sufficiently
short, \S~\ref{sec:11.3} confines all roots to \(1-B<\Re s\le1\) uniformly. On almost every ray in
this short-cuff open family it follows from \eqref{eq:26} that the \emph{least absolute imaginary part} of a marked
root tends to infinity (giving escape from every horizontal strip \(|\Im s|\le H\) on this family), with empty minimum \(+\infty\).

In particular, on almost every such ray and at almost every sufficiently short length, there is a
nonreal marked root of large height. It lies strictly to the left of the critical line by
\S~\ref{sec:2} and \S~\ref{sec:10}, and gives a genuine pole of full multiplicity by \eqref{eq:1}.
This property persists locally in a disk disjoint from the real axis and the critical line.

\paragraph{Why a bound in each window leaves an escape problem.}
In the finite pencil \(A-z^2 I+iz B^*B\), take \(B=\sqrt{2\eta}\,I_2\), \(A=(\ell^{-2}+\eta^2)I_2\)
with fixed \(\eta>0\) and variable \(\ell>0\). Its two frequencies \(\pm\ell^{-1}+i\eta\) are both
double. The real parts of \(s=1/2+iz\) stay fixed while both roots leave every bounded window. This is
a finite model only. The self-adjoint estimate \eqref{eq:4} has no counterpart here. At a simple root
of a symmetric reduction differentiation gives \(s'=-v^tF_xv/(v^tF_sv)\) for a kernel generator \(v\)
along a direction \(x\). The bilinear denominator may vanish at a higher-order pole. Neither radiation,
observation after twisting nor \eqref{eq:3b} bounds it away from zero. We continue the length alone and
use the sign of a trace over repeated factors.

\section{A family of barriers at large height}\label{sec:13}

From now through \S~\ref{sec:16}, \(X\) denotes the pinching parameter, no longer the surface. Write
\(\xi=X+iy,\ \ell=e^{-\xi},\ r=|\ell|=e^{-X}\), \(z=(s-1/2)/i,\ \lambda=1/4+z^2\). Positive height
means \(\Re z>0\).

A \emph{mark} now belongs to \(\mathcal D_{2,\xi}\), formed by restricting the pencil to the complex
length ray, factoring and then reducing the repeated support. The circle polynomials agree with those
of any fixed-domain realization on the ray by equality of orders at real lengths and analytic
uniqueness. A monic square persists on restriction, but another may appear, as for \(s^2-u\) on
\(u=0\). Even these extra marks satisfy \eqref{eq:26} at real lengths. Each would otherwise give an
interval of multiple roots in a larger rectangle, excluded by Lemma~\ref{lem:rect}.

To prescribe the shortest arcs in the splitting at complex length, we impose a few open conditions
on the cut metric in addition to those of \S~\ref{sec:12.3}. With all remaining cuffs short, the
product of old labels on the final surface is uniformly dominant as in \S~\ref{sec:11.3}. For a
connected cut of positive complexity we place \emph{both} new tips on a pant with a short third
cuff. The shortest transmission between them is unique and has strictly smaller label than either
self-return by \S~\ref{sec:8.3}. The same holds for a connected cut \(P_3\). For a separating cut
with unequal components the new tip of the second component lies on a pant with one other cusp and a
short third cuff. Its shortest self-return has label strictly greater than 4. The two shortest
returns on the other pant are those of \S~\ref{sec:8.3}. All conditions hold simultaneously on
completing the indicated pants decompositions with short cuffs, since the dominant product argument
works for any full decomposition.

For two identical pants we also require the twist to satisfy
\begin{equation}
        |\cos(2\pi m\theta)|\ge c_\theta (1+m)^{-2} \quad(m\ge1).
 \tag{27}\label{eq:27}
\end{equation}
For each \(m\) the excluded intervals have total length \(O(m^{-2})\) in one turn. The tail sums
tend to zero. Away from exact zeros a smaller constant accommodates the finitely many remaining
indices. By \S~\ref{sec:12.3} we can therefore fix a ray satisfying these conditions with marks at
almost every real length. All exponents below may depend on this ray. A polynomial bound means a
bound by \(C T^C\) with constants independent of the height \(T\), possibly different at each
occurrence.

\begin{lemma}[Barriers on the real ray]\label{lem:barriers}
On the chosen ray there exist \(D_1,b>0\) and \(j_0\) such that for each integer
\(j\ge j_0\) one can choose \(T_j\in[j,j+1]\) with both horizontal lines
\(\Im s=\pm T_j\) free of marks for every \(X\ge D_1\log T_j\).
Consequently all marks satisfy \eqref{eq:33} for sufficiently large real \(X\).
\end{lemma}

We prove this in four steps. The count in \eqref{eq:29} will also control the trace
on the complex strip. Avoiding neighborhoods of cut roots controls the inverse,
while a half-disk estimate gives simultaneous lower bounds for three scalar tests
right up to the critical line.

\subsection{Counts and a large-height estimate on a fixed surface}\label{sec:13.1}

The same finite reduction will give a count uniform under pinching and an inverse bound on the fixed
cut surface at selected heights. For \(|s|\le 5T,\ T\ge2\), on a fixed complete cut surface,
\eqref{eq:2} admits an analytic scalar reduction \(d_T(s)\) with the same zero orders and
\begin{equation}
 \begin{gathered}
 \log |d_T(s)|\le C T^C,\qquad \log |d_T(2)|\ge-C T^C,\\
 \det S_Y(s)=(-1)^n d_T(1-s)/d_T(s)
 \end{gathered}
 \tag{28}\label{eq:28}
\end{equation}
whenever both arguments are in range. On the varying surfaces, for \(|y|\) sufficiently small, the
same construction gives
\begin{equation}
                  N(|s|\le T)\le C(1+X)T^2\log(2T).
 \tag{29}\label{eq:29}
\end{equation}
All counts include characteristic orders.

On the central collar we use \(\rho=r\sinh R\), where \(R\) is signed distance for the real metric.
For fixed small \(|\rho|\le\rho_0\) the metric at complex length is
\begin{equation}
              d\rho^2/H+H dx^2,\qquad H=\rho^2+e^{-2\xi}.
 \tag{30}\label{eq:30}
\end{equation}
The area element is unchanged. The rest of the metric, up to the fixed ends, is analytic in
\(\ell^2\) by \S~\ref{sec:4.1}, with cuts now at circumference \(\sqrt{\rho_0^2+\ell^2}\). We keep
the turn coordinates at both ends fixed and analytically continue the coefficients of the forms with
the test function conjugated. The resulting operators are holomorphic. For a narrow strip the
complex forms are uniformly small perturbations of the real forms in relative norm, separately for
energy and mass. On the exterior core the differences are \(O(r^2|y|)\). This gives a fixed domain
locally and on every finite substrip. At 2 the inverse of \eqref{eq:2} is uniformly bounded in the
corresponding real energy-plus-mass norm.

In this norm the inclusion into the mass space admits an approximation of rank at most \(C(1+X)T^2\)
with error \(\epsilon/T\) for any fixed small \(\epsilon>0\), with \(C\) depending on the accuracy.
On the compact pieces we truncate the Neumann cosine expansions on fixed bounded rectangles in a
finite smooth atlas at frequencies \(C_\epsilon T\). This upper bound allows free cuts and
rectangles at the boundary. In the central collar we partition the two halves as necessary into
intervals of length between \(1/2\) and 1 in real \(R\). Each piece is uniformly comparable to a
flat cylinder of bounded circumference and length at most 1, hence requires at most
\(C_\epsilon T^2\) modes. On the old mean-free ends the same argument in \(\log y_{\mathrm{cusp}}\)
applies up to height \(C_\epsilon T\), beyond which we have the tail bound of \S~\ref{sec:2}. Here
the count is \(O_\epsilon(T^2+T\log(2T))\), since a strip at height \(e^j\) requires at most
\(C_\epsilon T(1+T e^{-j})\) modes. The squared errors add. On a fixed cut surface the same argument
applies with \(X\) omitted.

We write the inclusion as \(J_0+E\) with \(J_0\) the finite-rank approximation. If \(W\) represents
complex mass in real mass coordinates, the part \(J_0^*W(J_0+E)+E^*WJ_0\) has bounded norm and at
most twice the rank just estimated. The remainder \(M_e\) involves the error in both entries. The
operator \(Q+M-(1+\lambda)M_e\) has bounded inverse for small \(\epsilon\), also for complex
parameters, since complex mass is pointwise bounded relative to real mass.

For fixed \(\xi\) we take the determinant of \eqref{eq:2} relative to this operator, including \(C\)
from \eqref{eq:2} in the finite-rank perturbation. Placing the perturbation on the left reduces the
determinant to a fixed subspace of the target of dimension at most the rank bound plus \(n\). The
resulting matrix has norm \(O(T^2)\) and its inverse at 2 has bounded norm. The reference operator
is the same at \(s,1-s\), which gives \eqref{eq:28}. Jensen's formula on disks centered at 2 gives
\eqref{eq:29}, after enlargement of the initial radius by a fixed factor if necessary.

We now return to the fixed cut surface. From any interval of fixed positive length about \(T_0\gg1\)
we remove neighborhoods of size \(T_0^{-D}\) of the absolute heights of the cut roots of modulus
\(\le 3T_0\). For \(D\) large the total length removed is \(o(1)\). At the remaining heights \(T\),
uniformly for \(w=\sigma-iT,\ 1/2\le\sigma\le A\) with \(A\) fixed, the cut inverse \(P(w)^{-1}\)
has polynomial norm from the form dual to the form domain. To the right of the critical line the
imaginary part controls
\[
            T\big((2\sigma-1)M+C\big)
\]
and the real part then bounds the energy. The resulting estimate is polynomial in
\(T,(\sigma-1/2)^{-1}\).

We work first on a disk of radius \(T^{-D}/4\) about the point on the critical line, decreasing the
constant if necessary. Both determinants in \eqref{eq:28} have polynomially bounded logarithmic
derivatives on this disk. To prove this we remove their zeros by Blaschke factors in a larger disk
centered at 2 of radius between \(3T\) and \(4T\). The logarithm of the modulus of the zero-free
factor is harmonic, bounded above by the maximum in \eqref{eq:28} and bounded below at 2 by
\eqref{eq:28}. The interior gradient estimate gives a polynomial bound on its derivative for
\(|w|\le2T\). In the small disk each Blaschke factor contributes at most \(O(T^D+1)\) to the
logarithmic derivative, as required.

By unitarity the scattering determinant consequently has modulus comparable to one on a smaller disk
of radius \(T^{-D'}\). On the left half of this disk we recover the inverse from the one at \(1-w\)
by the finite-rank inverse formula for the perturbation \((2w-1)C\). The only additional inverse is
that of the scattering matrix, which we bound by cofactors and the determinant estimate. The bound
on either side is now polynomial in \(T,|\sigma-1/2|^{-1}\). On the concentric disk of half the
radius the submean inequality for \(\log\|P^{-1}\|\) removes the dependence on distance to the line,
since the disk average of \(\log^+(1/|\sigma-1/2|)\) is \(O(\log T)\). The estimates apply to each
component separately.

\subsection{A horizontal segment with a lower bound}\label{sec:13.2}

The matching equation requires simultaneous lower bounds all the way to the critical line. We obtain
them by varying the height over a unit interval.

We work with finitely many functions holomorphic on a fixed large closed half disk with diameter on
\(\Re w=1/2\), translated to height \(-T_0\). We assume a polynomial upper bound for their suprema
and a lower bound \(T_0^{-C}\) for each modulus at the same fixed interior point in translated
coordinates. Then for a set of heights \(T\) in \([T_0,T_0+1]\) of length at least \(1/2\), all the
functions have modulus \(\ge T_0^{-C'}\) on the entire segment \(1/2\le\Re w\le A,\ \Im w=-T\). The
half disk is large enough that the indicated rectangle stays away from the curved boundary. The
conclusion also holds for bounded holomorphic functions continuous on the relevant part of the
straight boundary.

The point is to allow zeros arbitrarily close to the diameter. After division by a common polynomial
bound we map the half disk conformally to the disk, sending the fixed interior point to zero. A
fractional linear transformation sending the corners to zero and infinity, followed by squaring the
quadrant and mapping the half-plane to the disk, gives such a map. It is bi-Lipschitz with bounded
smooth derivatives near the compact rectangle. For each normalized function, \(-\log|f|\) is the sum
of a nonnegative harmonic function and the disk Green functions of the zeros, with
\[
            h(0)+\sum_b\log(1/|b|)\le C\log T_0 .
\]
This follows from Green's formula in the disk or by removing finitely many Blaschke factors and
letting the radii increase. The quotient remains bounded by 1 by the maximum principle. Weak limits
on concentric circles represent the harmonic term as the Poisson integral of a positive measure of
mass \(h(0)\). The images of the horizontal segments approach the boundary uniformly
nontangentially. Summing the Poisson kernel over dyadic annuli bounds the supremum along each
segment by a constant times the centered interval maximal function of the measure at the boundary
endpoint. The set on which this maximal function exceeds \(L\) has length at most \(C\|\nu\|/L\), by
selecting disjoint intervals and tripling their lengths.

For a zero at distance \(d=1-|b|\) from the boundary and a point at distance \(v=1-|u|\), the Green
function is
\[
               \tfrac12\log(1+(1-|b|^2)(1-|u|^2)/|u-b|^2).
\]
Outside \(|u-b|<d/2\) it is bounded by \(C d v/(v^2+|\arg u-\arg b|^2)\) near the boundary, with
circular distances, and by \(C d\) on fixed interior compacta away from the small ball. The sum of
these contributions satisfies the same maximal estimate, now for point masses \(d\) at the boundary
projections of the zeros. Inside the balls the maxima along the segments have total integral
\(O(\sum d)\). The coordinate bounds give the majorant \(C+\log^+(C d/|T-T_b|)\) on an interval of
length \(O(d)\) in the original coordinates, where \(T_b=-\Im w_b\). For zeros in a fixed interior
compactum the same integrable logarithm with distance scale 1 suffices, by the local coordinate
bounds near the rectangle. Markov's inequality and the union bound over the finitely many functions
now give the assertion, including the boundary by continuity.

\subsection{The reflected polynomial}\label{sec:13.3}

Reflection puts the matching problem on the side where we have estimates for the cut inverse. In the
incoming coordinate \(w=1-s\) we write \(S=\Phi_{\mathrm{cut}}(w)\) in period-one coordinates,
including both new tips. At the old ends the outgoing condition at \(s\) prescribes \emph{zero
output} at \(w\). At the tips the output must equal \(cK(s)\) times the input, where
\(c=\ell^{2s-1}\). The limiting polynomial is thus
\begin{equation}
              F_0(c)=\det\left(S-c\begin{pmatrix}0&0\\0&K(s)\end{pmatrix}\right).
 \tag{31}\label{eq:31}
\end{equation}
We retain the full two-tip polynomial even for two identical pants. On suitably chosen segments we
claim polynomial lower bounds for its constant coefficient, leading coefficient and discriminant.
Here \(A>B+2\) with \(B\) as in \S~\ref{sec:11.3}. The upper bounds on the half disk follow from
\eqref{eq:2}. With incident data the imaginary part gives \(\|BE\|\le C\|a\|\) for \(\sigma\ge1/2\)
at these heights, with the bound extending across embedded roots by removability. The factors
converting to period one are bounded on the fixed half disk. By \eqref{eq:6} and the gamma
reflection formula,
\[
               K_+/K_-=\cot^2(\pi s/2).
\]
The relevant pairing is between \(\Gamma(s/2)\) and \(\Gamma(1-s/2)\). Thus
\(K_+/K_-= -1+O(e^{-\pi T})\) at these heights. Both factors and their inverses are polynomially
bounded by Stirling's formula. In particular the normalized matrix in \eqref{eq:31}, namely
\(K/K_+\), approaches the \emph{exchange} matrix.

For the lower bounds we take a point of large fixed real part in the half disk and write
\(S=J(w)D(w)\) using the absolutely convergent double-coset series of \S~\ref{sec:11.3}. The
determinants of \(D\) and of its old block are nonzero Dirichlet series. For the full determinant
this follows from the functional equation. For the old block it follows from the dominant product
argument at the cut metric, or from the principal blocks of \eqref{eq:18} and convergence when the
other cuffs are sufficiently short. By local finiteness any such series or polynomial combination
that does not vanish identically has a first nonzero product label. At sufficiently large fixed real
part this term dominates uniformly in height. Both \(J(w)\) and its inverse are polynomially bounded
there.

For the discriminant factor out \(J(w)\) from each row and rescale the phase to
\(u=cK_+/J(w)\). Both operations and their inverses cost at most polynomial factors.
Replace \(K/K_+\) by the exchange \(J_2\). After division by \(\det D\), the determinant
lemma gives, for the symmetric tip block of \(D^{-1}\) with entries \(a,b,b,d\),
\[
 \det\left(I-u\begin{pmatrix}a&b\\ b&d\end{pmatrix}J_2\right)
     =1-2bu+(b^2-ad)u^2 .
\]
Its discriminant is \(4ad\). Neither diagonal entry vanishes identically, since \(S^{-1}=\Phi_{\mathrm{cut}}(1-w)\) has positive
diagonal entries for real \(1-w>1\). Clearing denominators therefore gives a nonzero Dirichlet
series. The exponentially small error in replacing the normalized matrix by exchange preserves the
lower bound. The claim now follows from \S~\ref{sec:13.2}, even after we discard the exceptional
heights of \S~\ref{sec:13.1}.

\subsection{Opening the cuff at selected heights}\label{sec:13.4}

To transfer the lower bounds to the surface with a short cuff, we need control of the response and
its length derivative. At a selected height we replace \(S\) by the actual core response \(S_\ell\).
The nonconstant modes are matched across the new collar, while the incident and outgoing mean powers
\(p_w,p_{1-w}\) at the two tips are still unmatched. Uniformly along the selected segment, for
\(0<\ell\le T^{-D_0}\) with a sufficiently large fixed exponent, we have
\begin{equation}
       \|S_\ell-S\|+\|\ell\partial_\ell S_\ell\|\le C\ell^2 T^C .
 \tag{32}\label{eq:32}
\end{equation}
Here the length is real. The dependence on \(T\) is crucial since the spectral window grows as the
cuff shrinks.

At a fixed limiting tip circumference \(1/Y_0\), the values and outward derivatives of the mean
powers differ from their limits by \(O(\ell^2 T^C)\), also after application of
\(\ell\partial_\ell\). Indeed, the Frobenius expansion \(y^v\sum a_j y^{2j}\) for the zero mode of
\eqref{eq:5} near zero has \(v=w,1-w\). The divisors have modulus at least \(c j(T+j)\) since
\(\Re v\) is bounded. By the sine expansion the coefficients of the regular part of the potential at
order \(2j-2\) are bounded by \(C^j T^2|\ell|^{2j}\). The recursion gives
\(|a_j|\le(C'T|\ell|^2)^j\), and \(y_c=Y_0+O(\ell^2)\). This proves the assertion including
derivatives. The outgoing power is nonzero at the cut with polynomial inverse. Consequently the mean
Robin coefficients, source and output maps have the same perturbation bound, by the Wronskian. On
the compact core all coefficients have the even analytic dependence of \S~\ref{sec:4.1}.

For the nonconstant modes we retain the two half strips up to \(L=C_0T\) in \(y\), with \(C_0\)
large. A translation interpolated to zero over a fixed unit interval carries the initial point
\(Y_0\) to \(y_c\). The energy there is Euclidean and outside the interpolation the mass coefficient
is \(y^{-2}(1+O(\ell^2 y^2))\). On the retained domain the perturbation of the forms in the
energy-plus-mass norm is \(O(\ell^2 T^C)\), also for the length derivative. Beyond \(L\) the
limiting and actual exterior Dirichlet problems on the nonconstant modes are uniformly coercive in
Euclidean \(H^1\), since \(|\lambda|\ell^2\csc^2(\ell y)\le C T^2/L^2\) up to the waist, and
similarly on the other half. The frequency gap bounds the corresponding trace norms in \(dx\) at
\(L\) by the retained energy on the unit strip.

To compare the two Dirichlet problems, we work one mode at a time. On either half, with
\(k=2\pi m\), solutions with unit boundary values at the two cuts \(L\) are bounded by
\[
           C(e^{-c k (y-L)}+e^{-c k(\pi/\ell-L-y)}).
\]
Indeed the second derivative of \(|f|^2\) is at least \(k^2 |f|^2\), so comparison with exponentials
on the interval gives the bound. The comparison holds also on the limiting half-line. Interior
derivatives satisfy this bound with an additional factor \(Ck\), by the equation on intervals of
length \(1/k\). On \(L\le y\le \pi/(2\ell)\) the two potentials differ by at most \(CT^2\ell^2\),
which also bounds \(\ell\partial_\ell\) of the actual potential. Integration of the Wronskian
against a limiting decaying solution up to the waist compares the boundary slopes. The waist term is
exponentially small and the integral is bounded by \(CT^2\ell^2/k\).

For the length derivative we differentiate the Dirichlet energy-minus-mass pairing of two solutions
without conjugation. The derivatives of the solutions cancel by the equation and the fixed cut
values. To identify the intervals we interpolate between the two translations from the halves in a
unit band about the waist, with velocity and its derivative \(O(1/\ell)\). The additional terms are
bounded by a polynomial in \(k,T,1/\ell\) times \(e^{-ck/\ell}\) and hence satisfy the same bound
after decreasing \(c\). The estimates hold at either end and are preserved by the fixed twist, which
acts unitarily. This gives the required bound on the trace operator.

The limiting operator on the retained domain has polynomially bounded inverse by \S~\ref{sec:13.1}.
It is the Schur complement obtained by eliminating the coercive tails. Its inverse acts by composing
a functional with restriction, applying the full inverse and restricting the solution. Restriction
has bounded norm. The outgoing means at the fixed tips have already been eliminated as in
\eqref{eq:2}. A Neumann series and differentiation of the inverse now give \eqref{eq:32}, after
increasing \(D_0\) and the polynomial exponents if necessary.

We can now impose the mean conditions. The matching determinant is \eqref{eq:31} with \(S_\ell\) in
place of the cut response, and we denote it by \(F_\ell\). The incident vector at all \(n+2\) ends
parametrizes the solutions before mean matching, since the homogeneous outgoing problem at \(w\) is
invertible. The outputs are \(S_\ell\) times this vector. The old rows set the output to zero and
the new rows subtract \(cK(s)\) times the input from the output. Since the Wronskians are nonzero
and \(K(s)\) has no pole here, this elimination is invertible. The order calculation of
\S~\ref{sec:2} therefore applies.

At a mark \(F_\ell\) and \(\ell\partial_\ell F_\ell+(2s-1)c\,\partial_cF_\ell\) vanish at the physical
phase by divisibility by a square. Here \(S_\ell\) already includes physical transmission, so the
length derivative includes the \(q\)-variation of \eqref{eq:12}. By quadratic elimination in
\S~\ref{sec:6.2} the limiting resultant is \(-(2s-1)^2 f_2 f_0\operatorname{disc} F_0\), with
\(f_j=[c^j]F_0\). Its modulus is bounded below by \(T^{-C}\) by \S~\ref{sec:13.3}. All entries are
polynomially bounded, so \eqref{eq:32} changes the resultant by at most \(C\ell^2 T^C\). Taking \(D_1\)
large enough rules out marks on each selected segment for \(X\ge D_1\log T_j\). Conjugation gives the
opposite height. Section~\ref{sec:11.3} and positivity exclude the rest of both lines.

These two barriers exclude every real-ray mark between \(-T_j\) and \(+T_j\) for \(X>D_1\log T_j\).
The projection of these marks onto the half-line is open by the circle argument and closed by the
barriers and the uniform bound on real parts. It is eventually empty by \eqref{eq:26}, hence empty
throughout. Taking \(j\) of size \(\exp(X/(2D_1))\) gives, for some \(b>0\),
\begin{equation}
                  |\Im s|\ge e^{bX} \qquad\text{at every real-ray mark}.
 \tag{33}\label{eq:33}
\end{equation}
\noindent This proves Lemma~\ref{lem:barriers}.

\section{The complex strip and the angular estimate}\label{sec:14}

The real barriers control the moduli of the marked frequencies. To estimate the real and imaginary
parts of their inverse powers, we need bounds on the arguments at complex length. We first locate
the large roots in two sectors and then sharpen the estimate at the lower edge of the strip.

\subsection{Spectral sectors}\label{sec:14.1}

Along the chosen ray, for \(X\) large and \(|y|\le y_0\) small, every root with \(\Re z>0\) and
large modulus satisfies
\begin{equation}
                 |\arg z|\le C |y|+C/|z| .
 \tag{34}\label{eq:34}
\end{equation}
Conjugation in both variables gives the corresponding sectors at negative height. No large real
value of \(s\) is a root in the strip. On the right the estimate follows from coercivity. After
division of \(P(s)\) by \(s-1\) the coefficients of \(Q,M,C\) are \(1/(s-1),s,1\). Taking real parts
proves invertibility for \(\Re s>2+C|y||s|\) by the relative bounds of \eqref{eq:30}.

On the left we must continue the dominant product estimate to complex lengths. We need an estimate
for the change in the logarithm of a label that grows only linearly with the length of the arc. For
each old double coset we choose a lift whose lower-left entry is positive on the real ray. If the
real label is \(c_{\gamma,0}\) and \(L=2\log(c_{\gamma,0}Y)\) for a common high cut in the old cusps,
then
\begin{equation}
                 |\log c_\gamma(\xi)-\log c_{\gamma,0}|\le C |y| L .
 \tag{35}\label{eq:35}
\end{equation}
The logarithm is continued from the real ray. In real orthonormal frames the metric and its first
covariant derivative relative to the real metric differ from their undeformed values by \(O(|y|)\)
uniformly, by \eqref{eq:30}. For example, the logarithmic derivative of \(H/(\rho^2+r^2)\) in the
unit radial direction is \(O(|y|)\), and the frame connection is bounded. On the complementary
pieces the estimate follows from \S~\ref{sec:4.1}. Along the real directed perpendicular we start
with a parallel frame whose forward vector is tangent to the arc. The square root near the identity
gives an orthonormalization for the deformed bilinear metric. In this frame the velocity components
change by \(O(|y|)\) and the connection form along the arc is \(O(|y|)\).

For real deformations the moving frame develops into the hyperbolic plane. Relative to the initial
frame the matrix of the development satisfies
\[
 \begin{gathered}
 G'=G\big(\operatorname{diag}(1/2,-1/2)+E(t)\big),\\
 G(0)=I,\qquad \|E(t)\|\le C|y|
 \end{gathered}
\]
at the complex parameter by analytic continuation. In the oriented frame group the two velocity
components and the angular velocity of the connection give the three coefficients in the
left-invariant frame, normalized so that forward motion is \(z\mapsto e^t z\). This follows by
evaluation at the upward frame at \(i\). All three coefficients depend analytically on the metric
and its first derivatives along the fixed arc.

The endpoint charts are unchanged. With \(N(x)\) denoting translation,
\(D(Y)=\operatorname{diag}(\sqrt Y,1/\sqrt Y)\) and
\(W=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\), the relative cusp-chart
holonomy is \(N(x_0)D(Y)W G(L)D(Y)^{-1}N(-x_1)\). Its lower-left entry is \(c_\gamma=G_{11}(L)/Y\). For
nearby real metrics this identity uses only the path class, even when the arc ceases to be
perpendicular in the deformed metric. In the first row the quotient \(G_{12}/G_{11}\) satisfies
\(v'=-v+O(|y|)(1+|v|+|v|^2)\) in the sense of an absolute error bound. Integration from zero keeps
it \(O(|y|)\), and \((\log G_{11})'=1/2+O(|y|)\). This proves \eqref{eq:35} with no factor
exponential in the length. The construction also gives holomorphic branches on a small complex
neighborhood of each real \(X\) of uniform size, using the same proof with the full complex
displacement.

For \(w=1-s\) with \(\Re w>B'+C'|y||w|\) and \(B',C'\) sufficiently large, the unfolded series
continues to the deformed metric. For a product label \(d\) the ratio of the absolute weight to its
real-metric value lies between \(\exp(\pm C|y||w|\log(dY^n))\). The leading labels of
\S~\ref{sec:11.3} remain equal as analytic functions by the exact inverse identity. Their logarithms
are bounded and there is a uniform gap to the remaining logarithmic product labels. Relative to the
leading weight the tail is therefore bounded by a constant times the sum of
\((d/d_{\min})^{-\Re w}\) over the remaining terms. This tends to zero uniformly by the absolute sum
bound of \S~\ref{sec:11.3}. The same estimates give normal convergence of the entries after
shrinking the strip if necessary. Analytic uniqueness identifies the series, first for real
parameters and then along the vertical segment. The physical inverse at \(w\) is regular throughout
by the estimate on the right. The finite determinant identity \eqref{eq:1} continues to complex
lengths and excludes a root at \(s\). This proves \eqref{eq:34}.

\paragraph{Escape on each fixed disk.}
For every bounded disk there is an \(X\)-bound depending on that disk beyond which it contains no mark
anywhere in the strip. To see this, use the fixed-\(|\rho|\) cuts of \S~\ref{sec:5}. At a sufficiently
high cut the real parts of the nonconstant Dirichlet forms remain coercive by \eqref{eq:30} and the
frequency gap. Continuation of the interval equation thus identifies the reduced and physical problems
at complex length. Section~\ref{sec:5.2} includes the positive exceptional powers, so the strip width
need not shrink with the disk.

A square forces the resultant of \S~\ref{sec:6.2} to vanish. Clear meromorphic mean rows and include an
extra vanishing factor at a fixed exceptional center for confinement only. On our strip \(|q_{\rm
phys}|\le e^{-c/r}\), and the sector estimates, also for \(\ell\partial_\ell\) on smaller sectors, give
the same uniform convergence to the nontrivial limiting tests. A finite cover suffices by compactness.
Outside disks isolating limiting zeros the tests stay nonzero, including on the separating boundaries.
In each such disk the projection of marks is open by monicity and closed by compactness and boundary
exclusion in the connected far half-strip. It misses the real ray by \eqref{eq:26}, hence is empty.

\subsection{The lower edge}\label{sec:14.2}

For large positive-height roots in \eqref{eq:34} set \(\sqrt\lambda=z(1+1/(4z^2))^{1/2}\) with the
factor near 1 and \(\beta=\arg\sqrt\lambda\) near zero. We need three bounds at \(y=-a\), \(0<a<y_0\).
The first controls the sign of the rescaled trace, the second applies after lowering the frequency
cutoff, and the third permits elimination of high modes in the collar.

\paragraph{The sign bound.} We claim
\begin{equation}
                  \beta\ge -a-Cr^2 a .
 \tag{36}\label{eq:36}
\end{equation}
The area form in \eqref{eq:30} is \(d\rho\,dx\), so the collar contributes
\[
 \begin{aligned}
 Q_{\mathrm{col}}(u,u)
    &=\int\left(H|u_\rho|^2+H^{-1}|u_x|^2\right)\,d\rho\,dx,\\
 M_{\mathrm{col}}(u,u)&=\int |u|^2\,d\rho\,dx,\qquad
 H=\rho^2+r^2e^{2ia}.
 \end{aligned}
\]
Thus \(0\le\arg H\le2a\) and \(-2a\le\arg H^{-1}\le0\). The form \(Q\) takes its values in the
sector of angles \([-2a,2a]\) by \eqref{eq:30} and the core estimate. The mass sector is
\([-Cr^2a,Cr^2a]\). In \(Q+(iz-1/2)C=\lambda M\) evaluated on the solution, the coefficient of
\(C\) has positive imaginary part after rotation by \(2a\), by \eqref{eq:34}. In detail,
\[
 \begin{aligned}
  &\Im\!\left(e^{2ia}\lambda M(u,u)\right)\\
  &\quad=\Im\!\left(e^{2ia}Q(u,u)\right)
     +\bigl(\Re z\cos(2a)-(\Im z+1/2)\sin(2a)\bigr)\|Bu\|^2\\
  &\quad\ge0 .
 \end{aligned}
\]
The angle of \(\lambda\) is small. Hence \(2a+2\beta+\arg M(u,u)\ge0\), which proves
\eqref{eq:36}. The same proof holds throughout \(-a\le y\le0\) with \(a\) replaced by \(-y\).

\paragraph{Below the reciprocal length.}
For fixed \(a>0\), if \(|z|\to\infty\) and \(r|z|\to0\) at this edge, then
\begin{equation}
                              \liminf\beta\ge0 .
 \tag{37}\label{eq:37}
\end{equation}
The proof will also give coercivity for the high Fourier modes. If \(\beta\le-\eta<0\), we may
assume \(0<\eta<a\). In the exterior \(|\rho|\ge K r\) we choose \(K=K(a,\eta)\) large enough that
\(|\arg H|\le\eta/2\). The imaginary part after rotation by \(\eta\) controls the energy and
\(|z|^2\) times the mass there, with a favorable sign for the old \(C\)-term. In the interior the
radial coefficient has nonnegative argument, so the same rotation suffices for the mean mode.

For the nonconstant modes we increase the angle of rotation smoothly to \(3a\) on \(|\rho|\le K r\),
interpolating out to \(2K r\). The angular energy then dominates any adverse contribution from the
rotated mass since \(k^2/(\rho^2+r^2)\gg |z|^2\) there. The gradient of the rotation in real unit
coordinates is bounded independently of \(r\), so the cross term is \(O(\|u\|\|\nabla u\|)\) and can
be absorbed at high frequency. The rotations agree outside the band, and Fourier orthogonality in
\eqref{eq:30} justifies a separate rotation on each mode.

More precisely, if \(\alpha_k(\rho)\) is the angle for the mode \(u_k\), testing with
\(e^{-i\alpha_k}u_k\) gives the collar integral
\[
 \int e^{i\alpha_k}\left(
 H|u_k'|^2+(k^2/H-\lambda)|u_k|^2
       +i\alpha_k' H u_k'\overline{u_k}\right)d\rho .
\]
Here \(|\alpha_k'|(\rho^2+r^2)^{1/2}\) is bounded, and the derivative error is supported in the
transition band. There the unrotated metric satisfies \(|\arg H|\le\eta/2\), so the gradient terms
in the rotated imaginary part dominate a fixed positive multiple of the real energy. Wherever the
mass term has adverse sign, the angular term absorbs it with a fixed fraction to spare.
Cauchy--Schwarz now absorbs the derivative error into the energy and the \(|z|^2\)-weighted mass.
The tests agree at the cuts. The resulting bound on the weighted norm forces every kernel vector to
vanish.

\paragraph{High modes with Dirichlet data.}
For \(\beta\le-0.98a\) the same rotation gives a coercive estimate on the modes
\begin{equation}
                            k>C_a r|z|
 \tag{38}\label{eq:38}
\end{equation}
of a collar with zero Dirichlet data at its cuts. The coercivity constant depends only on \(a\) once
\(C_a\) is sufficiently large. The test map is invertible on this space. Multiplication by a
constant converts the imaginary part to a real part, so the coercive form theorem gives an inverse
estimate. It remains valid in a fixed-radius spectral neighborhood of such a large value if the
lower cutoff in \eqref{eq:38} is doubled. Throughout these estimates we use the energy norm with
mass weighted by \(|z|^2\).

\section{Splitting at the edge of the sector}\label{sec:15}

Near the extreme angle allowed by the energy estimate, two angular modes of the same magnitude
remain to be separated. We keep both signs and compute the contribution of the shortest geodesic
arcs returning to the cuts. Simplicity at complex length will then sharpen the angular bound for the
repeated factors entering the trace.

\begin{edgelemma}
There is an absolute \(\epsilon_0>0\), for example \(1/100\), such that for each sufficiently
small fixed \(a>0\), at \(\xi=X-ia\), all roots of positive height in
\begin{equation}
             T=|z|\longrightarrow\infty,\qquad
             T\le r^{-1-\epsilon_0},\qquad \beta\le-0.99a
 \tag{39}\label{eq:39}
\end{equation}
are simple for sufficiently large \(X,T\). More precisely there is no sequence of multiple
roots in this regime.
\end{edgelemma}

\subsection{The exterior inverse and cylinder subtraction}\label{sec:15.1}

For \(\epsilon_0=1/100\) the frequency ceiling is \(r^{-1.01}\). We subtract the
periodic cylinder with the same deformed metric to isolate returns with exponentially
small error even after normalization of the incoming and outgoing powers.

\begin{lemma}[Exponential accuracy of periodic cylinder subtraction]\label{lem:cylinder}
Fix the cut geometry of \S~\ref{sec:13}, a sufficiently small \(a>0\),
\(\ell=r e^{ia}\), \(r=e^{-X}\), and a positive-height center
\(s^\circ=1/2+iz^\circ\) satisfying \eqref{eq:34} and \eqref{eq:39} with
\(T=|z^\circ|\) and \(\epsilon_0=1/100\). On the whole closed disk
\(|s-s^\circ|\le1/5\) we have \(\Re s\ge c_a T,\ \Im s\asymp T\) for
large \(T\). Keep \(T\) fixed at the central magnitude for all cutoffs.
Cut at the two new tips at fixed \(|\rho|=1/Y\) for
large \(Y\) (limiting circumference \(1/Y\)), and keep \emph{all} angular frequencies of
magnitudes
\[
                 0\le k\le 2C_a rT
\]
including both signs. These have \(k\le C_a' T^{1/100}\) by \eqref{eq:39}. The remaining modes
are called high in this section. On the retained modes use coefficients \(D,A\) in
\(D p_s+A p_{1-s}\). Join the high modes across the actual waist,
leaving the retained modes unmatched. Take \(Y\) so the limiting lifted
horoballs are disjoint with positive gap. Write \(c_*\) for the least
nonperipheral tip label, including transmissions, and
\(d_*=2\log(c_*Y)>0\).

For every \(N>0\) and every sufficiently large \(N'>N\) there exist
a fixed cutoff radius \(D_0>d_*+1\)
and a fixed extension depth \(H_0>D_0+3\) such that for all sufficiently
large \(X,T\) as above the exterior relation is holomorphic,
\(A=\mathcal A(s)D\). Let \(G\) be the retained trace of the auxiliary
inverse with separate ends of depth \(H_0\), as constructed below, and
\(G_{\mathrm{per}}\) the direct sum of the two corresponding periodic cylinder
traces with the \emph{same deformed metric} in each end. Use weak
sources and real orthonormal harmonics with pairing \(dx\).
Let \(G_{\mathrm{ret}}\) be the retained compression of the sum over
nonperipheral lifts of the local kernel \eqref{eq:42} at the deformed
distance, with a smooth cutoff in limiting distance equal to one up to
\(D_0\) and zero beyond \(D_0+1\). On the retained space with its
Euclidean norm, writing \(p_v,p'_v\) for the diagonal values and
derivatives at the cuts, we have
\[
 \begin{aligned}
 G_{\mathrm{per}}&=\frac{p_s p_{1-s}}{2s-1}+O(e^{-N'T}),\\
 G-G_{\mathrm{per}}&=G_{\mathrm{ret}}+O(e^{-N'T}),\\
 \mathcal A&=p_{1-s}^{-1}G_{\mathrm{ret}}\,(2s-1)p_{1-s}^{-1}
                       +O(e^{-NT}).
 \end{aligned}
\]
All errors are uniform in operator norm
throughout the disk. The reduction preserves characteristic orders.
\end{lemma}

\begin{proof}
The two diagonal normalizations satisfy \(|2s-1|\|p_{1-s}^{-1}\|^2\le e^{C_Y T}\) by the fixed-cut
estimate \eqref{eq:41} below, independently of the depth of the extension. We may increase \(N\) so
that \(N>2\sup(\Re s/T)\log c_*+1\), with the supremum over the indicated large disks. We choose
\(N'>N+C_Y+1\) and reserve one further unit of exponential decay for polynomial losses in obtaining
\(N'\). We first fix the radius \(D_0\) large enough for the kernel estimate in the cutoff shell,
then the depth \(H_0\) large enough for the slope estimates and the finitely many peripheral
homotopies. Only then do we let \(X,T\) become large. The constants need not be uniform as the
depths increase or \(a\) decreases.

The auxiliary surface agrees with the exterior core. Each new tip extends separately with metric
\eqref{eq:30} to depth \(H_0\) beyond the cut, followed by a radial interpolation to a standard
cusp. In the coordinate \(u=|\rho|\) we use \(H=u^2+\ell^2\) down to \(u_0=e^{-H_0}/Y\) and replace
\(\ell^2\) by zero with a smooth cutoff between \(u_0\) and \(u_0/2\). The perturbation of the
metric is \(O_{u_0}(r^2)\) in smooth relative norms of any fixed order. At the old ends the full
square-integrable condition is equivalent here to \eqref{eq:2}. The imaginary part of
\(e^{ia/2}(Q-\lambda M)\) is coercive since \(\arg\lambda\le-1.95a\) throughout the disk. With mass
weight \(T^2\) the inverse is bounded independently of \(T\) for sufficiently large \(X\) at fixed
depth. We first express the exterior response in terms of the auxiliary trace by proving
\begin{equation}
           \mathcal A=p_{1-s}^{-1}
              \big[G\, (2s-1)p_{1-s}^{-1}-p_s\big]+O(e^{-NT}).
 \tag{40}\label{eq:40}
\end{equation}
This requires two comparisons of boundary data, one for the retained modes and one for the high
modes.

For the retained modes, on any fixed range of \(y_{\mathrm{cusp}}\) from the cut to a fixed depth,
the two Frobenius solutions satisfy
\begin{equation}
        p_v(y_{\mathrm{cusp}})=y_{\mathrm{cusp}}^v
        \big(1+O(k^2/T+Tr^2)\big),\qquad v=s,1-s,
 \tag{41}\label{eq:41}
\end{equation}
with the analogous differentiated estimate. The logarithmic derivative of the correction factor
satisfies the same absolute error bound. The coordinate in \eqref{eq:5} is continued by
\(y_{\mathrm{cusp}}=\ell^{-1}\arctan(\ell/u)\) from the positive half. The divisors of
\S~\ref{sec:13.4} still have the lower bound \(c j(T+j)\), now by \(\Im s\asymp T\) for
\(j\lesssim T\). Including \(k^2\) in the recursion bounds the coefficients by
\([C(k^2/T+Tr^2)]^j\). At the cut \(y_c=\ell^{-1}\arctan(\ell Y)=Y+O(r^2)\), so we may use \(Y^v\)
in \eqref{eq:41} with the same error. Thus the ratio of \(p_{1-s}\) to its cut value decays like
\(e^{-(\Re s-1)\log(1/(Yu))}\) up to bounded factors at fixed depths. Cutting off these normalized
solutions in the last fixed band and correcting by the auxiliary coercive Dirichlet inverse changes
the slope by \(O(e^{-N'T})\) for any prescribed \(N'\) once the depth is sufficiently large. The
extra unit of decay absorbs polynomial factors in \(T\). Testing against a trace lift supported in
the first unit band bounds the flux error.

For the high modes the true and auxiliary Dirichlet-to-Neumann maps at the two cuts differ by
\(O(e^{-N'T})\) in operator norm from \(H^{1/2}\) to \(H^{-1/2}\) for the same sufficiently large
depth. In the auxiliary ends the Dirichlet data admit a lift supported in the first unit band. Its
\(H^1\) norm is at most \(C\) times the \(H^{1/2}\) norm of the data, and its weighted norm is
\(O(T)\) times the data norm. The zero-boundary correction is bounded by a polynomial times the data
norm even after multiplication by \(e^{c_a' T d}\). Here \(d\) is real depth from the cut, taken to
be zero on the first band and truncated at any fixed depth, with Lipschitz constant at most one.
Conjugation by the weight changes each gradient by a term bounded by \(C c_a'T\) times the function.
In the norm with weighted mass the form error is \(O(c_a'+(c_a')^2)\), which coercivity absorbs.
Thus the solution is exponentially small in a distant band, with decay rate independent of the
chosen depth.

After cutting off in that band we correct the error with the true Dirichlet inverse of \eqref{eq:38}
and test against the lift in the first band to estimate the flux. The lift on the two halves and the
cutoff commute with Fourier projections. This gives the trace estimate for all high modes at once.

The metrics are uniformly regular near the cuts, so all trace and lifting norms in these comparisons
grow at most polynomially. After elimination of the two Dirichlet ends the auxiliary operator has
polynomially bounded inverse by restriction, as in \S~\ref{sec:13.4}. We can therefore replace the
high-mode maps by the true maps and the auxiliary slopes on the retained modes by
\(p'_{1-s}/p_{1-s}\). These substitutions preserve invertibility and change the boundary trace of
the inverse by \(O(e^{-N'T})\) with arbitrarily prescribed exponent once the depth is sufficiently
large. For the retained modes the incident term in the weak equation is
\(p_s'-p_s p'_{1-s}/p_{1-s}=(2s-1)/p_{1-s}\). Solving for the output gives \eqref{eq:40}, since the
remaining diagonal factors have size at most \(e^{C_Y T}\). All these eliminations are holomorphic
and invertible throughout the spectral disk, so they preserve characteristic orders. In particular
the high modes carry no additional roots.

We next localize the auxiliary inverse near the cuts. On the limiting surface the local kernel lifts
to the hyperbolic plane, where we use a radial cutoff of the fundamental solution
\begin{equation}
     g_s(d)=\frac1{2\pi\sqrt2}
             \int_d^\infty
           \frac{e^{-(s-1/2)t}}{\sqrt{\cosh t-\cosh d}}\,dt.
 \tag{42}\label{eq:42}
\end{equation}
To verify the normalization we substitute \(v=\cosh t\). The transform
\(f\mapsto \int_0^\infty f(x+h)h^{-1/2}dh\) intertwines \((x^2-1)\partial_x^2+2x\partial_x\) with
\((v^2-1)\partial_v^2+3v\partial_v+3/4\), by integration by parts in the terms containing \(h,h^2\).
For \(f(v)=e^{-(s-1/2)t}/\sinh t\) the resulting eigenvalue is \((s-1/2)^2-1/4=-\lambda\). The
singularity at zero is \(-\log d/(2\pi)\) by the integral, giving unit source. For \(d\) in a fixed
compact subinterval of \(d>0\),
\begin{equation}
         g_s(d)=\frac{\sqrt\pi}{2\pi\sqrt{2\sinh d}}\,
                 (s-1/2)^{-1/2}e^{-(s-1/2)d}\big(1+O_a(T^{-1})\big).
 \tag{43}\label{eq:43}
\end{equation}
After the substitution \(t=d+h\) we expand the smooth factor at \(h=0\). The first moment of
\(e^{-c_a T h} h^{-1/2}\) bounds the remainder. For \(O(r^2)\) complex perturbations of \(d\) the
same integral along \(h\ge0\) gives this asymptotic and polynomial derivative bounds.

For each point on a cut circle we use the lifted balls of fixed radius \(D_0+1\), with a smooth
radial cutoff equal to one up to \(D_0\). The cutoff is a function of the \emph{limiting} distance.
Since the extension depth exceeds \(D_0+3\), the balls lie in the region of constant curvature
before the auxiliary interpolation. We develop the nearby metric on each ball into the plane for
real \(\ell^2\) and continue the distance kernel analytically for complex \(\ell^2\). Analyticity of
the hyperbolic cosine of the developed distance follows from the frame equations along bounded paths
and the hyperboloid inner product. For pairs at limiting distance bounded away from zero the
distance and its derivatives of fixed order change by \(O_{D_0}(r^2)\).

Near the diagonal, Taylor expansion in local coordinates shows that the squared distance is a small
relative perturbation of the positive real squared distance. Thus the logarithmic singularity and
its first derivatives are locally integrable uniformly on each sufficiently small parameter disk for
fixed \(T\). This also follows by expanding \eqref{eq:42} near \(d=0\), where the radial equation
gives the coefficients of the logarithm as convergent power series in \(d^2\). With the deformed
area pairing the fundamental solution identity follows by local isometry for real deformations and
then by analytic continuation against smooth test functions for complex deformations. For real
deformations the developing map stays close to the original one on a slightly larger ball, so no
extra diagonal occurs. Using the same lift and path class on overlaps gives the kernel on the
bounded part of the universal cover of the limiting surface before summation over deck translates.

The sum of the localized kernels over lifts gives a unit source and a smooth error supported on the
distance shell \(D_0\le d\le D_0+1\). Its norm is at most \(C_{D_0} T^{C}e^{-c_a T D_0}\), after
decreasing \(c_a>0\) if necessary. For fixed \(D_0\) only finitely many lifts occur when both points
range over compact sets, and the shell projects to a compact set. We first integrate against circle
sources in \(dx\) and then apply the coercive auxiliary inverse to the error. The resulting trace
kernel has error \(O(e^{-N'T})\) for any prescribed \(N'\) once \(D_0\) is large, uniformly on the
retained modes.

For a smooth circle source the local potential belongs to the energy space on a compact set. Near
the curve the first derivatives of the logarithmic kernel have absolute integral along the curve at
most \(C(1+|\log\operatorname{dist}|)\). The continuous trace is the integral of the kernel on the
curve, which justifies the use of weak sources.

It remains to cancel the peripheral translations at each tip \emph{before} taking the asymptotic.
Their local kernels coincide with those of a single periodic cylinder with the same end metric. To
see this, we develop along the horocycle arc in the end. The arc and the bounded path in its
relative class are homotopic in a fixed compact part of the limiting cylinder or surface. Constant
curvature gives the same development along the two paths. By compactness we can place the
interpolation beyond the finitely many homotopies needed for the cutoff. For variable endpoints we
continue the paths along bounded horocycle segments.

On the comparison cylinder the metric extends from the cut to \(y_{\mathrm{cusp}}=0\) by
\eqref{eq:5}, with the same auxiliary end on the tip side. It is uniformly close in relative norm to
the complete real parabolic cylinder, including near 0, so the same localization argument applies to
its inverse. On the side of zero the square-integrable solution for each retained mode is exactly
\(p_s\). On the other side the slope is \(p'_{1-s}/p_{1-s}\) up to the arbitrary exponential error
proved above. The Green multiplier on the cut is the reciprocal of the jump in the logarithmic
slopes. The unperturbed jump \((2s-1)/(p_s p_{1-s})\) has modulus comparable to \(T/Y\) by
\eqref{eq:41}. Inversion gives the asserted estimate for \(G_{\mathrm{per}}\).

The peripheral terms in the two localized sums agree, including their cutoffs. The difference of the
sums therefore gives \(G_{\mathrm{ret}}\) up to the shell errors. Substitution in \eqref{eq:40}
cancels \(p_s\) exactly, and the loss \(e^{C_YT}\) leaves the required \(O(e^{-NT})\).
\end{proof}

\subsection{The first returning arcs}\label{sec:15.2}

With the exponential rate chosen in the proof of Lemma~\ref{lem:cylinder}, the first term of the
exterior response comes from the shortest nonperipheral arcs. For an oriented class of minimum
limiting perpendicular length \(d_*\), we write \(x_i,x_j\) for the limiting circle coordinates at
the receiving and sending ends. On a block of common magnitude \(k>0\) at both ends we use the
vector
\[
 v_k(x)=(\cos(kx),\sin(kx))^{\mathsf{T}}.
\]
There is a scalar \(L(s)\), common to all these classes and both signs, such that
\begin{equation}
 \begin{aligned}
 \mathcal A_{i k,j k}
    &= L(s)\left[\sum_{\text{shortest }j\to i}
          v_k(x_i)v_k(x_j)^{\mathsf{T}}+O(T^{-1/4})\right],\\
 |L(s)|&\asymp_a T^{-1/2} c_*^{-2\Re s},\qquad
                   \|\mathcal A\|\le e^{C_a T}.
 \end{aligned}
 \tag{44}\label{eq:44}
\end{equation}
The sum is empty for pairs that do not attain the overall minimum. The norm bound also follows
directly from \eqref{eq:40}.

Freeze the retained space on the entire disk of Lemma~\ref{lem:cylinder}, and put \(\sigma=\Re
s\asymp_a T\). At zero length the localized nonperipheral trace with the same cutoff differs from the
complete trace minus the periodic trace by \(O(e^{-N'T})\). Indeed the shell construction after
\eqref{eq:43} applies with \(\ell=0\) and the same \(D_0,H_0\), using the complete cusp inverses. Hence
\eqref{eq:19} computes the complete nonperipheral trace by continuation in \(\Re s>1\).

On the nonperipheral support \(d\ge d_*>0,\ d_\ell-d=O_{D_0}(r^2)\). Putting \(t=d+h\) in
\eqref{eq:42}, differentiation in \(d\) multiplies the integrand by \(-(s-1/2)-\tfrac12\coth(d+h/2)\).
Along the displacement its absolute value before differentiation is bounded by \(C e^{CTr^2}\) times
the integrand for real \(\sigma,d\). Thus
\[
 |g_s(d_\ell)-g_s(d)|\le C_a Tr^2 g_\sigma(d).
\]
The two harmonics are uniformly bounded. Dropping the cutoff in this positive majorant, the
mean-to-mean case of \eqref{eq:19} gives for each pair of tips
\[
 \frac{J(\sigma)Y^{2(1-\sigma)}}{2\sigma-1}
       \sum_\gamma |c_\gamma|^{-2\sigma}
 \le C T^{-3/2}Y^{2(1-\sigma)}c_*^{-2\sigma}
\]
by summability at one fixed exponent. The normalization in \eqref{eq:40}--\eqref{eq:41} costs
\(O(TY^{2\sigma-2})\). Thus the displacement error is \(O_a(Tr^2 T^{-1/2}c_*^{-2\sigma})\) even on
blocks without a shortest class.

For \(|u|\le k^2/c_*^2\), \(|\Psi_s(u)-1|\le e^{|u|/(2\sigma)}-1=O_a(k^2/T)\). In the base transform of
\S~\ref{sec:8.3}, scale by \(Y\) and use evenness to obtain
\[
 \frac{d_k(Y)}{Y^{1-s}}-1
 =\frac{1}{J(s)}\int_{\mathbb R}\frac{\cos(kYv)-1}{(1+v^2)^s}\,dv
 =O_{a,Y}(k^2/T).
\]
Indeed \(|1-\cos t|\le t^2/2\) for real \(t\), the absolute second moment is \(O(\sigma^{-3/2})\) by
the beta integral and \(|J(s)|\asymp_a T^{-1/2}\) by Stirling. Thus the factor \(2s-1\) cancels in
\eqref{eq:19} after normalization and the remaining ratio
\(d_k(Y)^2/p_{1-s}(y_c)^2=1+O_{a,Y}(k^2/T+Tr^2)\) by \eqref{eq:41}. The label gap and absolute
summability give a relative \(O(e^{-c_aT})\) tail on the shortest scale. The sending and receiving feet
are \(x_j=a_\gamma/c_\gamma\) and \(x_i=-d_\gamma/c_\gamma\) modulo one, by the images of infinity
under \(\gamma,\gamma^{-1}\). Thus the phase in \eqref{eq:19} is \(e^{i\kappa x_j-i\eta x_i}\). In the
normalized real basis it contributes \(2v_k(x_i)v_k(x_j)^{\mathsf T}\). Taking \(L(s)=2J(s)c_*^{-2s}\),
holomorphic and nonzero throughout the disk, the error after division by \(L\) is
\(O_a(k^2/T+Tr^2+e^{-c_aT})\), including the shell and subtraction errors by the choice of \(N,N'\).
Since \(k\le C_a'T^{1/100}\) and \(Tr^2\le T^{-99/101}\), this proves \eqref{eq:44}.

\subsection{The two remaining signs}\label{sec:15.3}

\begin{proof}[Proof of the edge lemma]
\emph{Localization at one lattice point.}
Use the disk of Lemma~\ref{lem:cylinder} centered at a putative multiple root
\(s^\circ\), keeping its retained space fixed.

By \eqref{eq:6} the waist condition on the retained modes in the two interchange sectors \(j=0,1\)
is \(D=b_j A\). This relation continues analytically to the complex collar, with the line understood
projectively at a pole. Transport from the waist in \eqref{eq:30} is holomorphic for nonzero length
in the strip, and \eqref{eq:6} gives the line for positive real length. The harmonic bases use the
same fixed turn coordinate. The only possible poles in the disk lie on the lattice
\begin{equation}
                 s_c=ik/\ell-j-2d,\qquad k>0,\quad d=0,1,2,\ldots .
 \tag{45}\label{eq:45}
\end{equation}
The other numerator gamma argument has imaginary part \(\gtrsim T\), and the prefactor has no poles
here. For distinct \(k\)'s the imaginary parts in \eqref{eq:45} differ by at least
\(2\pi\cos(a)/r\), while distinct real shifts are spaced by one. No nearby lattice arises from
\(k=0\). For each \(j\) we denote by \(\Lambda_j\) the set of centers \eqref{eq:45} of that
interchange index over all retained positive magnitudes.

We need bounds uniform in shifts \(d\) that grow with \(T\). For \(|v|\le C T\), Stirling's formula
and reflection give
\[
 \begin{aligned}
 |\Gamma(v)|&\le T^{\Re v}e^{C'T}
       \max(1,\operatorname{dist}(v,\mathbb Z_{\le0})^{-1}),\\
 |1/\Gamma(v)|&\le T^{-\Re v}e^{C'T}.
 \end{aligned}
\]
In the right half-plane away from zero these bounds follow from the boundedness of \(u\log u\) for
bounded nonnegative \(u\). In the left half-plane we use reflection and the elementary bounds on the
sine. The same argument gives the reverse estimates with \(e^{-C'T}\) at a fixed positive distance
from the poles.

In \eqref{eq:6} the exponents involving \(\Re s\) cancel when we collect the powers of \(T\). We
write \(\sigma=\Re s\) and
\[
 u_\pm=\frac{s+j\pm ik/\ell}{2},\qquad
 v_\pm=\frac{1-s+j\pm ik/\ell}{2}.
\]
The retained range gives \(k/r\le2C_aT\), so the gamma bounds apply also when the shift \(d\)
in \eqref{eq:45} grows. The total exponent of \(T\) is exactly
\[
 \underbrace{(3/2-\sigma)-(\sigma+1/2)}_{1-2\sigma}
  +\underbrace{\Re(u_{+}+u_{-}-v_{+}-v_{-})}_{2\sigma-1}=0 .
\]
The terms \(ik/\ell\) cancel between signs in these sums. The modulus of \(\ell^{2s-1}\) is
\(\exp(-(2\sigma-1)X-2a\Im s)\). Thus the gamma factors entail no loss of order \(e^{C T\log T}\),
and the estimate, including the inverse distance to the lattice near a pole, is
\begin{equation}
        |b_j|\le \exp\big(-(2\Re s-1)X+C T\big)
                         \max(1,\operatorname{dist}(s,\Lambda_j)^{-1}).
 \tag{46}\label{eq:46}
\end{equation}
For a center \eqref{eq:45} near the disk we have, on \(|s-s_c|\le1/4\),
\[
               b_j^{-1}=(s-s_c)h(s),\qquad
               |h(s)|\ge\exp\big((2\Re s-1)X-C T\big).
\]
The pole is simple and genuine. At the center the denominator argument that might have small
imaginary part is \(d+j+1/2>0\), and the other has large imaginary part. Thus \(h\) is holomorphic
and nonvanishing on the disk of radius \(1/4\), with the indicated lower bound by \eqref{eq:46}. We
use this larger disk only for the gamma factors. If \(|s_c-s^\circ|\le1/32\), the disk
\(|s-s_c|\le1/8\) for the final reduction is contained in \(|s-s^\circ|\le1/5\), since
\(1/8+1/32<1/5\). Hence \S\S~\ref{sec:15.1}--\ref{sec:15.2} apply throughout the smaller disk.

By \eqref{eq:44} and \eqref{eq:46}, in the absence of a lattice point within \(1/32\) the equation
\(D=b\mathcal A D\) has only the zero solution. Near a lattice point the same contraction eliminates
all other retained sectors. On the exceptional two-dimensional sector the equation becomes
\begin{equation}
 \begin{gathered}
  \big((s-s_c)h(s)I-\mathcal B(s)\big)D_c=0,\\
  \mathcal B=\Pi\mathcal A\Pi\big|_{\Pi}+O(e^{-c_a TX}),
 \end{gathered}
 \tag{47}\label{eq:47}
\end{equation}
where \(\Pi\) is the orthogonal projection onto the given interchange sign at magnitude \(k\). The
Neumann series gives the error term since two factors bounded by \(e^{CT}\) still leave the
exponential gain in \eqref{eq:46}. All eliminations are holomorphic and invertible. In particular
the reciprocal form of the exceptional matching equation in \eqref{eq:47} uses a regular defining
row for the waist line at the pole. The characteristic order is therefore the order of the
determinant in \eqref{eq:47}.

\emph{Splitting and zero counts.}
In normalized real cosine and sine coordinates the sector is the image of
\(v\mapsto (v,\pm J_\theta v)/\sqrt2\), where \(J_\theta\) represents the reflection
\(x\mapsto\theta-x\). For a fixed sign \(\varepsilon=\pm1\) the reflection and the isometric
inclusion have matrices
\[
 J_\theta=\begin{pmatrix}\cos(k\theta)&\sin(k\theta)\\
                         \sin(k\theta)&-\cos(k\theta)\end{pmatrix},
 \qquad U_\varepsilon=2^{-1/2}\begin{pmatrix}I\\ \varepsilon J_\theta\end{pmatrix}.
\]
The leading compression in \eqref{eq:47} is obtained by applying \(U_\varepsilon^{\mathsf{T}}\) and
\(U_\varepsilon\) on either side of the four-dimensional return in \eqref{eq:44}. Its eigenvalue gap
depends on which pairs of tips realize the shortest distance.

\emph{Connected cut, including \(P_3\).} The shortest oriented classes are the unique transmission
and its reverse. After division by \(L(s)\) the leading compressed matrix is
\[
                \pm (v w^{\mathsf{T}}+w v^{\mathsf{T}})/2
\]
with \(v,w\) real unit vectors, the latter obtained by applying \(J_\theta\) to the second
endpoint vector. Its eigenvalues are \(\pm(v^{\mathsf{T}} w+1)/2,\ \pm(v^{\mathsf{T}} w-1)/2\)
with common choice of sign. Their distance is one.

\emph{Separating cut with unequal components.} The shorter side is the pant \(P_3\). Its two
oriented shortest classes have endpoints \(1/4,-1/4\) in seam coordinates modulo one by the matrices
in \S~\ref{sec:8.3}. A simultaneous half-period shift is immaterial. At \(k=2\pi m\) the two
evaluation vectors differ by the factor \((-1)^m\). The leading compression is therefore a signed
rank-one orthogonal projection. Indeed the two orientations contribute \(2(-1)^m vv^{\mathsf{T}}\)
on this side, and compression divides by two. The gap is again one.

\emph{Two identical pants, \(S_{0,4}\).} With consistent origins the compressed matrix is the same
sign times the sum of the projections onto \(v\) and \(J_\theta v\). The eigenvalue gap is
\(2|v^{\mathsf{T}}J_\theta v|=2|\cos(k\theta)|\), since twice the angle of \(v\) is \(m\pi\) modulo
\(2\pi\). A fixed change of seam origin simply translates the choice of twist in \eqref{eq:27}.

In all three cases the gap is at least \(c(1+m)^{-2}\). By \eqref{eq:39} this dominates the matrix
error \(O(T^{-1/4})\) in \eqref{eq:44}, including the error in \eqref{eq:47} divided by \(L(s)\).

Divide \(\mathcal B(s)\) by \(L(s)=2J(s)c_*^{-2s}\) from \S~\ref{sec:15.2}. It has two distinct
holomorphic eigenvalues on the disk of radius \(1/8\). Indeed, the estimates \eqref{eq:41} and
\eqref{eq:44} are uniform on this disk, since the angle and size bounds used in their proofs hold
there with a fixed margin (\(k\le C_a' T^{1/100}\) and \(\Re s\ge c_aT\)). By the resolvent estimate
for the real symmetric leading matrix, the two circles centered at its eigenvalues with radii one
third of the gap separate the perturbed eigenvalues throughout the disk.

Before division both eigenvalues have modulus at most \(e^{CT}\). On the boundary the scalar
\((s-s_c)h(s)\) dominates them. Each scalar equation in \eqref{eq:47} has exactly one zero counted
with multiplicity by Rouch\'e's theorem. The zeros are distinct, proving the edge lemma.
\end{proof}

\section{A positive trace on a strip excludes escape}\label{sec:16}

We sum over \(\mathcal D_{2,\xi}\), reducing \emph{after} restriction to the ray. Each repeated factor
enters once, with the spectral orders of its roots in the reduced factor even at crossings. By
\S~\ref{sec:14.1} we can work in a half-strip where all marks are large. For an integer \(p>2\) use the
branch of \S~\ref{sec:14.2} and set
\[
          F_p(\xi)=\sum_{\Re z>0\ \text{marked}}
                              (\sqrt\lambda)^{-p}.
\]
The finite sums inside separating circles are locally holomorphic by \S~\ref{sec:2} applied to the
reduced factors. For the tail above modulus \(R\ge2\) we obtain the bound
\begin{equation}
          C_p(1+X)\log(2R) R^{2-p}
 \tag{48}\label{eq:48}
\end{equation}
by \eqref{eq:29} and dyadic summation. Separating circles with radii tending to infinity give
continuity, since the tail estimate is uniform on compact parameter sets. The parameter
neighborhoods on which the circles separate the roots may shrink with increasing radius. For
holomorphy we therefore use smooth truncations.

We multiply the summands by a smooth radial cutoff in \(z\), equal to one up to \(R\) and zero
beyond \(2R\), with gradient \(O(1/R)\). Only terms in this shell contribute to the \(\bar\partial\)
derivative of the truncated sum. Away from branch points its modulus is bounded by
\(C_p R^{-p-1}\sum|z'|\). This formula holds in distributions as well. On a compact parameter disk
and a bounded spectral set the one-variable discriminant test for reduced germs gives only isolated
branch or crossing parameters locally. Continuity allows integration by parts outside small disks
about them provided we have local integrability. On a smaller fixed parameter disk we claim that
\begin{equation}
             \int\sum_{R\le |z|\le 2R}|z'|^2\,dA_\xi
                       \le C R^2\, R^2\log(2R).
 \tag{49}\label{eq:49}
\end{equation}
Use a compactly supported radial potential with a compensating negative mass at zero, which the marks
avoid. For smooth \(\chi\ge0\) supported in \((1/2,3)\) with \(\chi\ge1\) on \([1,2]\), put for
\(z\ne0\)
\[
 U_R(z)=\int_{|z|/R}^\infty\frac{1}{u}
             \left(\int_u^\infty t\chi(t)\,dt\right)du .
\]
With \(\Delta_{\mathrm{eucl}}=\partial_x^2+\partial_y^2\) for this subharmonic calculation and
\(A_\chi=\int_0^\infty t\chi(t)\,dt\), one has
\[
 \Delta_{\mathrm{eucl}} U_R
      =R^{-2}\chi(|z|/R)-2\pi A_\chi\delta_0 .
\]
Indeed the radial derivative times the radius is \(-\int_{|z|/R}^\infty t\chi(t)\,dt\). The singular
mass disappears on composition with any branch in the chosen sector.

The locally finite sum of these potentials is subharmonic, also at branch points by continuity. On
ordinary branches its Laplacian is at least \(R^{-2}\) times the integrand in the preceding
estimate. The sum itself is \(O(R^2\log(2R))\), since each term is \(O(1+\log^+(R/|z|))\) for
\(|z|\le3R\) and we can sum \eqref{eq:29} over decreasing dyadic shells. Thus for a smooth
nonnegative test function \(\omega\) supported in the larger parameter disk and equal to one on the
smaller disk,
\[
 \begin{aligned}
 R^{-2}\int\omega\sum_{R\le |z|\le2R}|z'|^2\,dA_\xi
 &\le \int (\Delta_{\mathrm{eucl}}\omega)\sum U_R(z)\,dA_\xi\\
 &\le C_\omega R^2\log(2R).
 \end{aligned}
\]
Any mass of \(\Delta_{\mathrm{eucl}}\sum U_R(z)\) at a branch point is nonnegative and may be
discarded. This proves \eqref{eq:49}. Cauchy--Schwarz and \eqref{eq:29} now bound the distributional
error by \(O_p(R^{2-p}\log(2R))\). Passage to the limit proves holomorphy for \(p>2\).

\paragraph{Two integrations across the strip.}
Fix the constants of \eqref{eq:34}, \eqref{eq:36} and an absolute Harnack comparison \(C_H\) along
\([-a,0]\) in the vertical coordinate inside \(|y|<2a\), available by scaling disks away from the left
boundary. Set \(c_0=0.001/C_H\). Choose \(d>0\) sufficiently small, then one large integer \(p\) with
\(2(1+\epsilon_0)-p\epsilon_0<0,\ c_0p>8\), and \(a=d/p\) in the range of the edge lemma. All depths
and lower thresholds may now depend on \(p\). Only \(X\) tends to infinity. Write
\[
 h(\xi)=\xi-Ke^{-2\xi},\quad G=e^{ph}F_p,\quad
 H_W(X)=\int_{-a}^0\Re W(X+iy)\,dy,\quad W=G,F_p .
\]
Here \(K>0\) is fixed sufficiently large in terms of \eqref{eq:36}. For both traces each summand has
argument in \((-\pi/4,\pi/4)\) on \(|y|\le2a\), since \(p(|\beta|+|\Im h|)=O(d)+o(1)\) by \eqref{eq:34}
and escape on fixed disks. The real parts are positive somewhere by the choice of ray and conjugation,
hence everywhere by the minimum principle. For either endpoint \(y_*\) Harnack gives \(C_H^{-1}a\Re
W(X+iy_*)\le H_W\le C_H a\Re W(X+iy_*)\). The Cauchy--Riemann equations give \(H_W'=\Im W(X)-\Im
W(X-ia)\). Put \(H=H_G,\ H_0=H_{F_p}\).

\emph{First integration.} For our choice of \(K\), \(\Im h=y+Kr^2\sin(2y)\le y-Cr^2|y|\) on \(-a\le
y\le0\) with the constant from \eqref{eq:36}. Hence \(\Im h\le\beta\) there and each summand of \(G\)
has nonpositive imaginary part. On the
real edge \(\Im z\) is bounded by \S~\ref{sec:11.3}, while \(\Re z\ge e^{bX}\) by \eqref{eq:33}. Thus
\[
                 |\Im G(X)|\le C_p e^{-bX}\Re G(X).
\]
The sign on the lower edge and the comparison with \(H\) give
\begin{equation}
               H'(X)=\Im G(X)-\Im G(X-ia)
                     \ge -C_p e^{-bX} H(X).
 \tag{50}\label{eq:50}
\end{equation}
The coefficient is integrable, so \(H\) stays bounded away from zero. More precisely,
\(H(X)\ge H(X_0)\exp(-C_p e^{-bX_0}/b)\) for all \(X\ge X_0\) once the initial point is sufficiently
far out.

On the lower edge the terms with \(|z|>e^{(1+\epsilon_0)X}\) contribute \(o(1)\) to \(G\) by
\eqref{eq:48} and the first inequality on \(p\). Every mark is multiple, so the edge lemma gives
\(\beta>-0.99a\) for all remaining terms. Their arguments after rescaling are at
most \(-0.01pa\). Consequently \eqref{eq:50} improves for large \(X\) to
\begin{equation}
                            H'(X)\ge c_0 p H(X)
 \tag{51}\label{eq:51}
\end{equation}
with the fixed \(c_0\) above. Indeed the main sum
on the lower edge accounts for at least half the real part there. The negative of its imaginary part
is at least \(0.01pa\) times its real part, and the tail has nonpositive imaginary part. The Harnack
comparison gives \(H(X)\le C_H a\Re G(X-ia)\), whence
\[
 H'(X)\ge
    \left(\frac{0.005}{C_H}p-C_p e^{-bX}\right)H(X).
\]
Absorbing the real-edge error gives \eqref{eq:51} with the indicated constant. Integration yields
\(H(X)\ge H(X_0)e^{c_0p(X-X_0)}\).

\emph{Second integration.} Put \(\delta=\min(c_0/4,1/4)\).
The lower-edge contribution to \(G\) from \(|z|>e^{(1-\delta)X}\) is bounded by
\[
                  C_p(1+X)^2 e^{[2+(p-2)\delta]X}=o(H(X))
\]
by \eqref{eq:48} and \eqref{eq:51}. For the remaining terms \eqref{eq:37} gives \(\beta\ge-o(1)\)
uniformly, since \(r|z|\le e^{-\delta X}\) and the minimum modulus tends to infinity.

Now apply the same integration identity to \(F_p\). On the lower edge
\(\Re G\asymp e^{p\Re h}\Re F_p\) by the
argument bounds. Thus on undoing the rescaling the discarded tail has modulus \(o(\Re F_p)\). Each
remaining term has argument \(-p\beta\le o(1)\), since \(p\) is fixed. This gives
\(\Im F_p\le o(1)\Re F_p\) on the lower edge, while the relative error on the real edge is still
\(O_p(e^{-bX})\). Integration across the band and Harnack's inequality therefore give
\[
                   H_0'(X)\ge-o(1)H_0(X),\qquad
                   \liminf_{X\to\infty} X^{-1}\log H_0(X)\ge0 .
\]
On the other hand, Harnack's inequality for \(F_p\) and the estimates \eqref{eq:33} and
\eqref{eq:48} on the real edge give
\[
 H_0(X)\le C_p(1+X)^2 e^{-b(p-2)X},\qquad
 \limsup_{X\to\infty} X^{-1}\log H_0(X)\le-b(p-2)<0 .
\]
This contradicts the lower bound.

The contradiction rules out a first failing signature. Thus the projection of \(\mathcal D_2\) in
\S~\ref{sec:12} is empty for every signature of the theorem. The countable discriminant and
reflected-resultant tests and the fixed exclusions used above hold simultaneously off one meagre
null set for the Gaussian law of \S~\ref{sec:1}. For a prescribed countable \(D\) in
assertion~\ref{item:fixed} we may enlarge this exceptional set by the corresponding countable union,
which depends on \(D\). On the original generic set we combine \eqref{eq:1} with \S\S~\ref{sec:2}
and \ref{sec:10}, using the separation proved in \S~\ref{sec:12.1}. All genuine scattering poles and
their reflected zeros are simple, as are all discrete eigenvalues, including those in the odd sector
of the punctured torus. We also obtain the separation asserted in \S~\ref{sec:1}, counting an
eigenvalue and its own residual pole only once. Section~\ref{sec:17} gives the comparison with the
uncompleted zeta function.\hfill\(\square\)

\section{Divisor conventions, counterexamples and symmetries}\label{sec:17}

\subsection{The outgoing and scattering divisors}\label{sec:17.1}

\begin{itemize}
\item By \eqref{eq:1} a nonreal left resonance has the pole order of \(\varphi\), even when the matrix
has a simple Laurent pole with residue of higher rank. A residual state supplies its own pole. For
instance the constant gives a rank-one pole at 1, a simple determinant pole when \(m_X(0)=0\).
\item On \emph{every} surface in the theorem the ordinary, uncompleted Selberg zeta function has
multiple zeros on the left. For every integer \(j\ge1\),
\[
 \operatorname{ord}_{-j} Z_X=(2g-2+n)(2j+1)+m_X(-j)\ \ge 3 .
\]
The first term is topological. By \S~\ref{sec:9} the second vanishes generically for all these
integers simultaneously. The topological multiplicity alone says nothing about the orders of genuine
scattering poles.
\end{itemize}

A single collision or an identity on a symmetry locus need not give a full-parameter
square as in \S~\ref{sec:12.2}. At an individual metric the discriminant, the
resultant with a real common root in \((1/2,1]\), and the threshold kernel detect
the separate failures. At a physical eigenvalue above \(s=1/2\) the deficiency of
the residue rank relative to the eigenspace dimension is exactly the cuspidal
dimension by \S~\ref{sec:2}. No classification of exceptional metrics or separate
transversality assumption for residual states with several amplitudes is needed.

\subsection{The topological term in the uncompleted Selberg zeta function}\label{sec:17.2}

The decomposition of the zeta divisor into spectral and topological parts is classical.
Borthwick--Judge--Perry~\cite[Theorem~1.1]{BJP} give the formula for geometrically finite hyperbolic
surfaces, including the cusp poles at half-integers. Doll--Pohl~\cite{DP} treat the twisted case for
infinite-area orbisurfaces. We give the finite-area calculation to determine the signs and the
orders in the outgoing convention of \eqref{eq:2}.

In the half-plane of convergence the uncompleted zeta function is
\[
 Z_X(s)=\prod_{[P]\ \mathrm{primitive}}\ \prod_{\nu=0}^\infty
       \left(1-e^{-(s+\nu)\ell(P)}\right),
\]
where the outer product runs over the primitive hyperbolic conjugacy classes of the cofinite trace
formula. We use the torsion-free cofinite formula of
Hejhal~\cite[vol.~2, versions B and C, pp.~267--428]{Hejhal} in the explicit form of Le
Masson--Sahlsten~\cite[Lemma~6.3]{LMS}. In their notation the cusp count is \(n\) and the continuous
term on the spectral side is \(-(4\pi)^{-1}\int h(t)(\varphi'/\varphi)(1/2+it)\,dt\), with incident
power \(y^s\). Their positive Fourier sign gives the same transform
\(g(u)=(2\pi)^{-1}\int h(t)e^{-itu}\,dt\) for our even test function
\(h(t)=1/(t^2+a^2)-1/(t^2+b^2)\), where \(a=s-1/2,\ b>1\) and initially \(a>1\). The difference
decays as \(O(|t|^{-4})\) on a closed strip slightly wider than \(|\Im t|\le1/2\). Unfolding the
hyperbolic kernel gives the sum of \(\ell(P)g(k\ell(P))/(2\sinh(k\ell(P)/2))\) over the primitive
classes and \(k\ge1\). By \(g_a(u)=e^{-a|u|}/(2a)\) and the Euler product the sum equals
\[
   \frac{1}{2a}\frac{Z_X'}{Z_X}(1/2+a)
     -\frac{1}{2b}\frac{Z_X'}{Z_X}(1/2+b).
\]
The discrete and threshold terms are even in \(a\). On solving for the hyperbolic term we obtain the
scattering and identity densities
\[
 -\frac1{4\pi}\frac{\varphi'}{\varphi}(1/2+it)
       -\frac{\operatorname{area}(X)}{4\pi}t\tanh(\pi t).
\]
The geometric side also contains
\[
 \tfrac14 h(0)\operatorname{tr}(I-\Phi(1/2))-n g(0)\log 2
 -\frac{n}{2\pi}\int_{\mathbb R} h(t)\psi(1+it)\,dt,
 \qquad \psi=\Gamma'/\Gamma .
\]
Moving these terms to the other side reverses the sign of the threshold term. Symmetrizing the
integral gives the coefficient \(n/(4\pi)\) of \(\psi(1+it)+\psi(1-it)\), and the constant density
is \(n\log 2/(2\pi)\).

For each even density \(d(t)\) the continued integral at \(a\) differs from its value at \(-a\) by
\((2\pi/a)d(ia)\). Near \(a=0\) this follows by isolating the residues of the two resolvent poles,
or by subtracting \(d(ia)\) on a finite symmetric interval about zero. The identity then extends
meromorphically. The fixed subtraction at \(b\) cancels, giving
\[
 \begin{aligned}
 \frac{Z'_X}{Z_X}(s)+\frac{Z'_X}{Z_X}(1-s)
   &=-\frac{\varphi'}{\varphi}(s)+\operatorname{area}(X)a\tan(\pi a)\\
   &\quad+\text{terms regular at }s=-1,-2,\ldots .
 \end{aligned}
\]
At these points the digamma arguments \(1\pm a\) are nonintegral half-integers. The logarithmic
derivative of \(\varphi\) is symmetric by the functional equation. At \(s=-j\) the reflected zeta
function is regular and nonzero. The residue of the tangent is \(-1/\pi\). Multiplication by
\(a=-j-1/2\) and \(\operatorname{area}=2\pi(2g-2+n)\) gives the topological contribution above. The
scattering term contributes \(m_X(-j)\) since \(m_X(1+j)=0\).

The same calculation identifies the spectral zeros. In \(\Re s>1/2\) the original subtracted trace
identity gives the discrete multiplicity as the order of the zero. The continuous integrals are
holomorphic there, and each discrete resolvent term contributes its multiplicity to the residue of
the logarithmic derivative. For nonreal \(s\) on the left and for \(0<s<1/2\) the tangent and
parabolic terms are regular. Taking residues in the functional identity gives
\[
       \operatorname{ord}_s Z_X-\operatorname{ord}_{1-s} Z_X
                              =m_X(s)-m_X(1-s).
\]
Thus the order there is \(m_X(s)\). At \(s=0\) the topological term adds \(2g-2+n\) to this order.
At \(s=-1/2,-3/2,\ldots\) the residue of the digamma function at the nonpositive integers
contributes \(-n\) to the order. In particular,
\[
 \operatorname{ord}_{0} Z_X=m_X(0)+2g-2+n,\qquad
 \operatorname{ord}_{-j-1/2} Z_X=m_X(-j-1/2)-n\quad(j\ge0).
\]
At threshold the order is
\[
 \operatorname{ord}_{1/2} Z_X
   =2\dim\ker_{L^2}(\Delta-1/4)
      -\tfrac12\operatorname{tr}(I-\Phi(1/2))=m_X(1/2)-n,
\]
as follows by multiplying the subtracted trace identity by \(2a\) and taking the residue at \(a=0\).
Before multiplication the smooth densities contribute at most \(O(1/a)\). The last equality uses
\S~\ref{sec:2} and holds at every metric.

In the notation of~\cite[\S3]{BJP}, \(m_{1/2}=2a_{1/2}+b_{1/2}\). Section~\ref{sec:2} identifies the
double and simple ranks as \(a_{1/2}=\dim E_0,\ b_{1/2}=\dim BE\). Sources supported inside the cut
detect both ranks by independence of the restricted solutions, and the cut can enclose any compact
support. Generically the threshold zeta order is \(-n\) by \S~\ref{sec:9}.

At a nonthreshold point on the critical line the scattering logarithmic derivative is regular.
Deforming the integration paths near the two simple resolvent poles shows that the continued
integral is regular there as well. The order of the zeta function is then the embedded multiplicity,
even though the scattering determinant is regular.

\subsection{Symmetry on the punctured torus and the punctured spheres}\label{sec:17.3}

On the torus the half-period involution has real one-dimensional characters. It forces invisibility of
the odd states but imposes no multiplicities. Even states are possible on the exceptional set. On
\(S_{0,4}\) the equal pant spectra split by \eqref{eq:25} away from exact cosine zeros. For growing
heights the compression in \eqref{eq:47} requires the quantitative bound \eqref{eq:27}.

On the rigid three-punctured sphere, excluded by hypothesis, the channels carry a two-dimensional
standard representation. Here symmetry can force a genuine multiple pole. For example, at
\(s_*=i\pi/\log 2\) we have \(2^{2s_*}=1\). The function \(r\) of \eqref{eq:18} has a pole there and
\(A\) cannot vanish. Indeed \(\zeta(2s_*-1)\ne0\) by the classical zeta functional equation and the
Euler product on the reflected side~\cite[Chapter~25]{NIST}, while \(\zeta(2s_*)\) has no pole. The
gamma factors are finite and nonzero. Thus the eigenvalue \(Ar\) of the scattering matrix has a pole
on a two-dimensional space. The remaining eigenvalue \(A\) produces no cancellation. Since
\(m_{P_3}(1-s_*)=0\), identity \eqref{eq:1} gives \(m_{P_3}(s_*)\ge2\). This obstruction belongs to
the genuine divisor.

\subsection{A proposed lower bound for the discrete count}\label{sec:17.4}

Popov~\cite[\S3, Theorem and Corollary~1]{Popov} proposes a positive linear lower bound
for the discrete count through \(T^2+1/4\) when \(b_1>4\), also locally in
Teichm\"uller space. In his (2.5), \(b_1\) is the least base with nonzero coefficient
in \(\varphi(w)/J(w)^n=\sum_b a_b b^{-2w}\). In width-one coordinates this is
\(b_0\) of \S~\ref{sec:11.3}. On \(S_{0,4}\) the two transpositions give four
labels tending to 2 with no cancellation, hence \(b_1\to16\). On an open family
with \(b_1>4\), \S~\ref{sec:10} generically excludes eigenvalues at and above
\(1/4\) since square integrability forces zero means. Section~\ref{sec:8.1}
leaves at most one positive eigenvalue below it. The implication thus fails
outside a meagre null set in this family.

The discrepancy can also be seen by comparing Popov's two printed formulas. Earlier
comparisons appear in \cite[\S17.1]{Scalar} and \cite[Appendix~A]{PengWu2026Cusped}. We write
\(V=\operatorname{area}(X)\). In the notation of~\cite[(2.4), (2.8)]{Popov}, we count discrete
eigenvalues once per dimension and scattering poles of positive ordinate with their orders.
Equation~(3.8) there would give
\[
 \begin{aligned}
 F(T)&=N_\Gamma(T^2+1/4)+N_R(T)\\
 &=\frac{V}{4\pi}T^2-\frac n\pi T\log T
   +\frac{n(1-\log 2)-\log b_1}{\pi}T+o(T).
 \end{aligned}
\]
On integrating \(F(T)\) against \(2tT e^{-tT^2}\,dT\) on the positive half-line, a jump at \(R\)
contributes its size times \(e^{-tR^2}\). The finitely many low terms contribute \(O(1)\), as does
shifting the discrete squared frequencies by a constant as in (2.12) there, since the Gaussian sum
is \(O(t^{-1})\). Integration by parts in the main terms cancels \(n/\pi\) against the constant
in the derivative of \(nT\log T/\pi\). Scaling \(T=u/\sqrt t\) in the remainder therefore gives,
as \(t\downarrow0\),
\[
 \frac{V}{2\pi}\int_0^\infty u e^{-tu^2}\,du
 -\frac n\pi\int_0^\infty (\log u)e^{-tu^2}\,du
 -\frac{n\log 2+\log b_1}{2\sqrt{\pi t}}+o(t^{-1/2}).
\]
Popov's (3.5) has \((n+2)\log 2\) in the last numerator. The coefficients agree only for \(b_1=4\),
outside the proposed strict range. This comparison is conditional on (3.8). Neither formula nor
the criterion enters our proof.

\subsection{Variation and finite pencils with persistent multiplicity}\label{sec:17.5}

\paragraph{Variation of a cluster.}
At arbitrary multiplicity, including a defective pole, split
\(P=\left(\begin{smallmatrix}A&D\\ E&H\end{smallmatrix}\right)\) as in \S~\ref{sec:2}.
Along an analytic length or twist arc, equating coefficients in \(HK=I,\ F=A-DKE\) gives
\[
 K_0=H_0^{-1},\quad K_j=-K_0\sum_{a=1}^j H_aK_{j-a},\quad
 F_j=A_j-\sum_{a+b+c=j}D_aK_bE_c .
\]
Multilinearity sums the determinants with column orders totalling \(j\) for \(f_j\),
where \(f=\det F\). Thus \(f_1=\operatorname{tr}(\operatorname{adj}F_0\,F_1)\).
Differentiation and integration by parts give
\(\dot p_b=-b(2\pi i)^{-1}\int_\gamma s^{b-1}\dot f/f\,ds\).
Series division on the circle gives all orders. At a regular point use the inverse
recursion on \(P\) for \(S_Y\) and the column rule for its determinant. For fixed ends,
\(\dot S_Y=-(2s-1)BP^{-1}(\dot Q-\lambda\dot M)P^{-1}B^*\).
At poles use the meromorphic quotient of the finite determinants in \S~\ref{sec:2}.
No independent variation of entries is assumed.

\paragraph{Radiation along an arc.}
By \eqref{eq:3a}, if the first nonzero Taylor coefficient of the trace map \(BU G^{-1/2}\) occurs at degree
\(j\), then half its squared norm is the coefficient of total width at degree \(2j\). In a single
cluster the first variation is \(2k\dot Z=U_0^*(\dot Q-\lambda\dot M)U_0\). Choosing the Eisenstein
solution at \(k\) mass-orthogonal to the cusp space, we obtain from the differentiated column equation
\[
 2ik\,\langle B\dot u,S_Y a\rangle=-(\dot Q-\lambda\dot M)(u,E_a).
\]
Indeed, the term containing the derivative of \(Z\) pairs to zero, and interchanging the two slots
of \(P\) contributes \(2ik C\). Unitarity now gives the usual sum of squared radiation couplings.
At each higher order the same invertible differential of \S~\ref{sec:3} occurs.

\paragraph{A defective square.}

A single channel already allows a persistent defective double root in a passive reciprocal pencil.
In frequency coordinates one example has \(M=I\), \(t>0\), and
\[
 \begin{gathered}
 B=t(2,1),\qquad A=t^4\operatorname{diag}(100/9,25/36),\\
 Q=A+I/4+B^*B/2 .
 \end{gathered}
\]
Then
\[
 \det(A-z^2 I+iz B^*B)
       =\big(z^2-\tfrac52 i t^2 z-\tfrac{25}{9}t^4\big)^2 .
\]
The inner quadratic has two distinct roots with positive imaginary parts. At each root the
off-diagonal entry is nonzero, so the kernel has dimension one and the characteristic order is two.
The incoming determinant is nonzero there. A common rescaling by congruence can keep \(B\) fixed
while the mass varies. Two equal scalar blocks with two channels give a semisimple repetition. In
both examples the real-root resultant and the discriminant detect different phenomena.

The escaping pair in \S~\ref{sec:12.3} is a second finite obstruction. Neither model asserts
realization by a surface.

\section{Exact finite checks and their scope}\label{sec:18}

Even with a fixed channel, the first nonzero term in the total width can be quartic. In the
corresponding example in \texttt{verify.py} the mass is the identity and the three-by-three array of
two-dimensional blocks is
\[
        A(t)=\begin{pmatrix}I&tI&0\\ tI&2I&tL^*\\ 0&tL&2I\end{pmatrix},
                 \qquad B=(0,0,I).
\]
For a frame with blocks \(I,Y,D\) and frequency matrix \(Z\) near \(I\), the equation of
\S~\ref{sec:3} becomes
\[
 \begin{aligned}
 I-Z^2+tY&=0,\\
 tI+Y(2I-Z^2)+tL^*D&=0,\\
 tLY+D(2I-Z^2+iZ)&=0 .
 \end{aligned}
\]
Uniqueness of the analytic frame under \(t\mapsto-t,\ Y\mapsto-Y\) makes \(Z,D\)
even and \(Y\) odd. Equating coefficients gives \(Y=-tI+O(t^3)\),
\(D=t^2 L/(1+i)+O(t^4)\), and
\[
         Z=I-\tfrac12 t^2 I+
                  t^4\big(\tfrac38 I-L^*L/(2(1+i))\big)+O(t^6).
\]
The quartic coefficient of the total width is \(\|L\|_{\mathrm{HS}}^2/4\). For \(L=0\) the first two
blocks decouple from the channel and the width vanishes identically. For an example of each of the
three possible ranks the script checks the block equations through degree four and the radiation
identity at that degree.

The calculations in \texttt{verify.py} use exact Gaussian rationals and the Python standard library.
The determinant quotient for one to three channels, inverse variation, threshold orders, cancellation
and the defective square are checked in finite pencils. The radiation examples test the Sylvester
equation and invertibility, a Jordan block, the observation resultant and the quartic recurrence. The
divided differences use degrees 1 through 9 on three rational scales. The collar checks cover the phase
resultant, the logarithm of \eqref{eq:16} through degree 15 at formal phase 2, signed transmission,
\eqref{eq:20} and the two-copy discriminant. The reflected quadratic and its resultant, and all three
compressions in \eqref{eq:47} for both signs, are tested on finite matrices. It also checks the
rational margins of the two cutoffs and, at \(L=0\), the order-six residual in \((1-Z^2)(2-Z^2)=t^2\)
for the quartic truncation. The geometric, continuation and unbounded-frequency arguments, in
particular the trace in \S~\ref{sec:16}, lie outside these calculations.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\phantomsection

\end{document}